\pdftrailerid{}
\newif\ifsubmission

\submissionfalse

\ifsubmission
\documentclass[usenames, dvipsnames, envcountsame, envcountsect]{llncs}
\usepackage{float}
\else
\documentclass[11pt,letterpaper]{article}
\usepackage{amsthm,float}
\fi

\usepackage{xcolor}
\usepackage[colorlinks=true,citecolor=blue,anchorcolor=red]{hyperref}
\usepackage{amsfonts,amsmath,amssymb,bm,booktabs,url,xspace}

\ifsubmission\else
\usepackage[margin=1in]{geometry}
\fi

\hypersetup{pdfauthor={},pdftitle={},pdfsubject={},pdfkeywords={}}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,multirow,array,enumitem,pifont,colortbl}
\definecolor{hlyellow}{RGB}{254,250,194}
\definecolor{hlblue}{RGB}{229,229,255}

\usepackage{algorithm}
\usepackage[noend]{algpseudocode}
\makeatletter
\renewcommand{\theHALG@line}{\arabic{algorithm}.\arabic{ALG@line}}
\makeatother
\usepackage{tikz}
\usetikzlibrary{positioning,calc,arrows.meta}
\definecolor{leanbg}{RGB}{232,245,233}
\definecolor{leanborder}{RGB}{165,214,167}
\definecolor{leanvarbg}{RGB}{254,250,194}
\definecolor{leanvarborder}{RGB}{224,208,128}
\usepackage[capitalize]{cleveref}

\ifsubmission
\spnewtheorem{assumption}[theorem]{Assumption}{\bfseries}{\rmfamily}
\spnewtheorem{informalthm}{Informal Theorem}{\bfseries}{\itshape}
\else
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{informalthm}{Informal Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\fi

\newcommand{\csp}{\ensuremath{\lambda}\xspace}
\newcommand{\onesec}{\ensuremath{1^{\lambda}}\xspace}
\newcommand{\poly}{\ensuremath{\mathsf{poly}}}
\newcommand{\negl}{\ensuremath{\mathsf{negl}}\xspace}
\newcommand{\eps}{\ensuremath{\epsilon}}
\newcommand{\Adv}{\ensuremath{\mathcal{A}}\xspace}
\newcommand{\indcpa}{\textsf{IND-CPA}\xspace}

\newcommand{\EE}{\ensuremath{\mathbb{E}}\xspace}
\newcommand{\FF}{\ensuremath{\mathbb{F}}\xspace}
\newcommand{\ZZ}{\ensuremath{\mathbb{Z}}\xspace}
\newcommand{\AAA}{\ensuremath{\mathcal{A}}\xspace}
\newcommand{\BBB}{\ensuremath{\mathcal{B}}\xspace}
\newcommand{\EEE}{\ensuremath{\mathcal{E}}\xspace}
\newcommand{\SSS}{\ensuremath{\mathcal{S}}\xspace}
\newcommand{\XXX}{\ensuremath{\mathcal{X}}\xspace}

\newcommand{\xor}{\ensuremath{\oplus}}
\newcommand{\Xor}{\ensuremath{\bigoplus}}
\newcommand{\ceil}[1]{\ensuremath{\lceil{#1}\rceil}}
\newcommand{\floor}[1]{\ensuremath{\lfloor{#1}\rfloor}}
\newcommand{\pair}[2]{\ensuremath{\langle{#1,#2}\rangle}}

\newcommand{\sample}{\stackrel{{\scriptscriptstyle \mkern4mu _\$}}{\gets}}

\newcommand{\etal}{et al.\@\xspace}

\newcommand{\RM}{\mathrm{RM}}
\newcommand{\Maj}{\mathrm{Maj}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\rk}{\mathrm{rk}}
\newcommand{\Ber}{\mathrm{Ber}}

\newcommand{\Ind}{\mathrm{Ind}}
\newcommand{\Coeff}{\mathsf{Coeff}}
\newcommand{\XOF}{\mathsf{XOF}}

\newcommand{\veca}{{\ensuremath{\bm{a}}\xspace}}
\newcommand{\vecb}{{\ensuremath{\bm{b}}\xspace}}
\newcommand{\vece}{{\ensuremath{\bm{e}}\xspace}}
\newcommand{\veci}{{\ensuremath{\bm{i}}\xspace}}
\newcommand{\vecm}{{\ensuremath{\bm{m}}\xspace}}
\newcommand{\vecr}{{\ensuremath{\bm{r}}\xspace}}
\newcommand{\vecs}{{\ensuremath{\bm{s}}\xspace}}
\newcommand{\vecu}{{\ensuremath{\bm{u}}\xspace}}
\newcommand{\vecv}{{\ensuremath{\bm{v}}\xspace}}
\newcommand{\vecw}{{\ensuremath{\bm{w}}\xspace}}
\newcommand{\vecx}{{\ensuremath{\bm{x}}\xspace}}
\newcommand{\vecy}{{\ensuremath{\bm{y}}\xspace}}
\newcommand{\vecz}{{\ensuremath{\bm{z}}\xspace}}
\newcommand{\vecrho}{{\ensuremath{\bm{\rho}}\xspace}}
\newcommand{\vecxi}{{\ensuremath{\bm{\xi}}\xspace}}
\newcommand{\vecalpha}{{\ensuremath{\bm{\alpha}}\xspace}}
\newcommand{\vecchi}{{\ensuremath{\bm{\chi}}\xspace}}
\newcommand{\veclambda}{{\ensuremath{\bm{\lambda}}\xspace}}
\newcommand{\vecone}{{\ensuremath{\mathbf{1}}\xspace}}
\newcommand{\veczero}{{\ensuremath{\mathbf{0}}\xspace}}

\newcommand{\matI}{{\ensuremath{\mathbf{I}}\xspace}}
\newcommand{\matK}{{\ensuremath{\mathbf{K}}\xspace}}

\newcommand{\matA}{{\ensuremath{\mathbf{A}}\xspace}}
\newcommand{\matB}{{\ensuremath{\mathbf{B}}\xspace}}
\newcommand{\matE}{{\ensuremath{\mathbf{E}}\xspace}}
\newcommand{\matF}{{\ensuremath{\mathbf{F}}\xspace}}
\newcommand{\matG}{{\ensuremath{\mathbf{G}}\xspace}}

\newcommand{\matL}{{\ensuremath{\mathbf{L}}\xspace}}
\newcommand{\matM}{{\ensuremath{\mathbf{M}}\xspace}}
\newcommand{\matP}{{\ensuremath{\mathbf{P}}\xspace}}
\newcommand{\matR}{{\ensuremath{\mathbf{R}}\xspace}}
\newcommand{\matS}{{\ensuremath{\mathbf{S}}\xspace}}
\newcommand{\matT}{{\ensuremath{\mathbf{T}}\xspace}}
\newcommand{\matU}{{\ensuremath{\mathbf{U}}\xspace}}

\newcommand{\matY}{{\ensuremath{\mathbf{Y}}\xspace}}

\newcommand{\KeyGen}{{\ensuremath{\mathsf{KeyGen}}}\xspace}
\newcommand{\Enc}{{\ensuremath{\mathsf{Enc}}}\xspace}
\newcommand{\Dec}{{\ensuremath{\mathsf{Dec}}}\xspace}
\newcommand{\Eval}{{\ensuremath{\mathsf{Eval}}}\xspace}
\newcommand{\pk}{{\ensuremath{\mathsf{pk}}}\xspace}
\newcommand{\sk}{{\ensuremath{\mathsf{sk}}}\xspace}
\newcommand{\evk}{{\ensuremath{\mathsf{evk}}}\xspace}
\newcommand{\bk}{{\ensuremath{\mathsf{bk}}}\xspace}
\newcommand{\ct}{{\ensuremath{\mathsf{ct}}}\xspace}
\newcommand{\Kin}{{\ensuremath{\mathsf{K}_{\mathrm{in}}}}\xspace}
\newcommand{\Kref}{{\ensuremath{\mathsf{K}_{\mathrm{ref}}}}\xspace}
\newcommand{\Kxor}{{\ensuremath{\mathsf{K}_{\mathrm{xor}}}}\xspace}
\newcommand{\Knand}{{\ensuremath{\mathsf{K}_{\mathrm{nand}}}}\xspace}
\newcommand{\Kop}{{\ensuremath{\mathsf{K}_{\mathsf{op}}}}\xspace}
\newcommand{\Unif}{\mathcal{U}}
\newcommand{\SLPN}{{\ensuremath{\mathsf{LPN}}}\xspace}
\newcommand{\DLPN}{{\ensuremath{\mathsf{DLPN}}}\xspace}
\newcommand{\SPRMLPN}{{\ensuremath{\mathsf{PRM\text{-}}\allowbreak\mathsf{LPN}}}\xspace}
\newcommand{\DPRMLPN}{{\ensuremath{\mathsf{DPRM\text{-}}\allowbreak\mathsf{LPN}}}\xspace}

\ifsubmission
  \newcommand{\proofof}[1]{of #1}
  \let\doendproof\endproof\renewcommand\endproof{~\hfill\qed\doendproof}
\else
  \newcommand{\proofof}[1]{Proof of #1}
  \AtBeginDocument{%
    \providecommand{\keywords}[1]{}%
    \renewcommand{\keywords}[1]{\par\medskip\noindent\textbf{Keywords:} {\def\and{\unskip\ $\cdot$\ \ignorespaces}#1}}%
  }
\fi

\newcommand{\SchemeLevel}{{\ensuremath{\mathsf{RM\text{-}LevelHE}}}\xspace}
\newcommand{\SchemeLevelTwoB}{{\ensuremath{\mathsf{RM\text{-}LevelHE\text{-}2B}}}\xspace}
\newcommand{\SchemeLHE}{{\ensuremath{\mathsf{RM\text{-}LHE}}}\xspace}
\newcommand{\SchemeFHE}{{\ensuremath{\mathsf{RM\text{-}FHE}}}\xspace}
\newcommand{\SchemeBoot}{{\ensuremath{\mathsf{RM\text{-}BootFHE}}}\xspace}

\newcommand{\leanrepo}{https://github.com/XBW509/FHE-PRM-LPN/blob/9da87953a87e9669b822948850be8c6ee917e3b7/lean}
\newcommand{\LeanLocation}[3]{%
  \expandafter\def\csname leanloc:\detokenize{#1}\endcsname{RMCompactHE/#2.lean\#L#3}}
\LeanLocation{CircPRMAssumption1}{Construction}{3162}
\LeanLocation{CircPRMAssumption2}{WallaceBoot}{2287}
\LeanLocation{DLPNReal}{Prelim}{369}
\LeanLocation{DPRMLPNReal}{SchemeDefs}{507}
\LeanLocation{ERM}{SchemeDefs}{133}
\LeanLocation{LeveledHESpec}{Prelim}{1530}
\LeanLocation{MultiColDLPNReal}{Prelim}{385}
\LeanLocation{MultiHopFHESpec}{Prelim}{1701}
\LeanLocation{NormalFormDLPNReal}{Prelim}{380}
\LeanLocation{QuasiPolyPRMLPNAssumption}{SchemeDefs}{549}
\LeanLocation{RelaxedLeveledHESpec}{Prelim}{1628}
\LeanLocation{SLPN}{Prelim}{363}
\LeanLocation{SPRMLPN}{SchemeDefs}{493}
\LeanLocation{SubexpLowNoiseLPNAssumption}{Prelim}{1482}
\LeanLocation{cor\_fhe\_cpa}{Security}{8193}
\LeanLocation{cor\_low\_deg\_lpn}{HardnessDefs}{2701}
\LeanLocation{cyclicEvalHop}{Construction}{3073}
\LeanLocation{dyadic\_enc\_law}{Sampling}{123}
\LeanLocation{dyadic\_pk\_law}{Sampling}{116}
\LeanLocation{erm\_marginal\_ber}{SchemeDefs}{184}
\LeanLocation{evalNAND}{Construction}{2722}
\LeanLocation{evalRef}{Construction}{2707}
\LeanLocation{evalXOR}{Construction}{2714}
\LeanLocation{ithm\_cryptanalysis}{Cryptanalysis}{41}
\LeanLocation{ithm\_fhe}{Security}{8454}
\LeanLocation{ithm\_lhe}{Security}{8384}
\LeanLocation{ithm\_lhe\_joint}{LeveledReuse}{187}
\LeanLocation{ithm\_reductions}{Hardness}{24}
\LeanLocation{lem\_column}{HardnessDefs}{970}
\LeanLocation{lem\_lucas\_maj}{Prelim}{113}
\LeanLocation{lem\_pigeonhole\_deg}{Construction}{1424}
\LeanLocation{lem\_triangular\_lattice}{HardnessDefs}{534}
\LeanLocation{lem\_vandermonde}{Prelim}{244}
\LeanLocation{leveledEval}{Construction}{2910}
\LeanLocation{observedBranches}{Observed}{147}
\LeanLocation{paperDec}{PaperAlgorithm}{29}
\LeanLocation{paperEnc}{PaperAlgorithm}{18}
\LeanLocation{paperKeyGen}{PaperAlgorithm}{14}
\LeanLocation{prop\_key\_cascade}{KeyCascade}{1325}
\LeanLocation{prop\_maj\_deg\_lb\_paper}{PaperTables}{10}
\LeanLocation{prop\_two\_block}{Construction}{2443}
\LeanLocation{prop\_two\_block\_tables}{PaperTables}{148}
\LeanLocation{prop\_wallace\_boot}{WallaceBoot}{1817}
\LeanLocation{prop\_xor\_deg}{Construction}{850}
\LeanLocation{prop\_zero\_slice}{LinearTests}{4324}
\LeanLocation{rem\_brakerski}{IndCpa}{4005}
\LeanLocation{thm\_correctness\_trace}{Correctness}{3194}
\LeanLocation{thm\_eval\_query}{HardnessDefs}{1233}
\LeanLocation{thm\_eval\_query\_rand}{HardnessDefs}{2667}
\LeanLocation{thm\_flattening}{AlgebraicAttacks}{2077}
\LeanLocation{thm\_ind\_cpa}{IndCpa}{3939}
\LeanLocation{thm\_pfaffian\_lpn}{AlgebraicAttacks}{4041}
\LeanLocation{thm\_search\_to\_decision}{SearchToDecision}{1834}
\LeanLocation{thm\_top\_linear\_bound}{LinearTests}{2039}
\LeanLocation{thm\_univ\_closure\_observed}{Correctness}{6114}
\newcommand{\leanproof}[2]{%
  \ifsubmission
    #2%
  \else
    \ifcsname leanloc:\detokenize{#1}\endcsname
      \href{\leanrepo/\csname leanloc:\detokenize{#1}\endcsname}{#2}%
    \else
      \PackageError{lean}{Missing Lean source location for \detokenize{#1}}{Regenerate the Lean source map.}%
    \fi
  \fi}
\newcommand{\leansource}[2]{\leanproof{#1}{\textcolor{black}{#2}}}
\newcommand{\leanconventions}{%
  \ifsubmission declared conventions\else
    \href{\leanrepo/CORRESPONDENCE.md}{declared conventions}%
  \fi}
\newcommand{\leanboxinline}[3]{%
  \tikz[baseline=(leanbox.base)]\node[
    inner xsep=3.0pt, inner ysep=1.2pt, rounded corners=1.8pt,
    fill=#1, draw=#2, text=black, line width=0.35pt, font=\scriptsize\normalfont
  ] (leanbox) {#3};}
\ExplSyntaxOn
\seq_new:N \l__rm_lean_names_seq
\NewDocumentCommand{\leanbadge}{mmmm}
  {
    \leavevmode\hbox{}\hspace{0pt~plus~1fill}\penalty 50\hspace{0pt~plus~-1fill}
    \group_begin:
    \seq_set_from_clist:Nn \l__rm_lean_names_seq {#4}
    \int_compare:nNnTF {\seq_count:N \l__rm_lean_names_seq} = {1}
      {\leansource{#4}{\leanboxinline{#1}{#2}{\textsf{#3:}~\texttt{#4}}}}
      {
        \leanboxinline{#1}{#2}{
          \seq_map_indexed_inline:Nn \l__rm_lean_names_seq
            {
              \int_compare:nNnTF {##1} = {1}
                {\leansource{##2}{\textsf{#3:}~\texttt{##2}}}
                {,~\leansource{##2}{\texttt{##2}}}
            }
        }
      }
    \group_end:\xspace
  }
\ExplSyntaxOff
\newcommand{\lean}[1]{\leanbadge{leanbg}{leanborder}{Lean}{#1}}
\newcommand{\leanvariant}[1]{\leanbadge{leanvarbg}{leanvarborder}{Lean~(variant)}{#1}}
\newcommand{\leanpartial}[1]{\leanbadge{leanvarbg}{leanvarborder}{Lean~(partial)}{#1}}

\newcommand{\ResGtRadius}{240}
\newcommand{\ResFheDeepLSum}{250}
\newcommand{\ResFheDeepHMask}{11}
\newcommand{\ResFheDeepLayers}{4{,}096}
\newcommand{\ResFheDeepNandGates}{2{,}731}
\newcommand{\ResFheDeepXorGates}{1{,}365}
\newcommand{\ResFheDeepRefCalls}{5{,}462}
\newcommand{\ResFheDeepTotalCalls}{9{,}558}
\newcommand{\ResFheDeepMeanErr}{115.11}
\newcommand{\ResFheDeepMaxErr}{153}
\newcommand{\ResFheDeepWrong}{0}
\newcommand{\ResBootDepthSixtyFour}{32}
\newcommand{\ResBootDepthTwoFiftySix}{44}
\newcommand{\ResBootDepthTen}{55}
\newcommand{\ResBootDepthEleven}{59}
\newcommand{\ResBenchCpu}{AMD Ryzen 7 9800X3D 8-Core Processor}
\newcommand{\ResBenchRamGib}{31.2}
\newcommand{\ResBenchOs}{Windows 11}
\newcommand{\ResBenchPython}{3.12.14}
\newcommand{\ResBenchNumpy}{2.5.3}

\newcommand{\ResClTierPkMib}{32.0}
\newcommand{\ResClTierSkKib}{512}
\newcommand{\ResClTierCtBytes}{512}
\newcommand{\ResClTierFreshCtKib}{16.25}
\newcommand{\ResClTierKgSec}{6.78}
\newcommand{\ResClTierKgIqrSec}{0.06}
\newcommand{\ResClTierEncMs}{2.24}
\newcommand{\ResClTierEncIqrMs}{0.32}
\newcommand{\ResClTierDecMs}{0.031}
\newcommand{\ResClTierDecIqrMs}{0.0006}

\newcommand{\ResPqTierPkMib}{256.0}
\newcommand{\ResPqTierSkMib}{2.0}
\newcommand{\ResPqTierCtKib}{1.0}
\newcommand{\ResPqTierFreshCtKib}{64.5}
\newcommand{\ResPqTierKgSec}{126.73}
\newcommand{\ResPqTierKgIqrSec}{4.51}
\newcommand{\ResPqTierEncMs}{16.16}
\newcommand{\ResPqTierEncIqrMs}{1.84}
\newcommand{\ResPqTierDecMs}{0.17}
\newcommand{\ResPqTierDecIqrMs}{0.09}

\newcommand{\ResTElevenLSum}{333}
\newcommand{\ResTElevenHMask}{12}

\newcommand{\ResTElevenDStar}{8}

\newcommand{\ResTElevenLZeroCl}{136.6}
\newcommand{\ResTElevenLZeroPq}{75.8}

\newcommand{\ResTElevenPqIsd}{108.6}
\newcommand{\ResTElevenPqBkw}{120.9}

\newcommand{\ResTElevenDpBits}{1308.7}
\newcommand{\ResTElevenEvkBin}{911.0}

\newcommand{\ResTElevenMulBin}{913.7}
\newcommand{\ResTElevenEvkTwoBAcyc}{837.8}

\newcommand{\ResTElevenMulTwoBAcyc}{841.8}
\newcommand{\ResTElevenEvkTwoBUniv}{1574.2}

\newcommand{\ResTElevenMulTwoBUniv}{1578.1}

\newcommand{\ResTTwelveLSum}{432}
\newcommand{\ResTTwelveHMask}{12}

\newcommand{\ResTTwelveDStar}{10}

\newcommand{\ResTTwelveLZeroCl}{268.2}
\newcommand{\ResTTwelveLZeroPq}{140.6}

\newcommand{\ResTTwelvePqIsd}{285.8}
\newcommand{\ResTTwelvePqBkw}{212.5}

\newcommand{\ResTTwelveDpBits}{1988.5}
\newcommand{\ResTTwelveEvkBin}{1220.0}

\newcommand{\ResTTwelveMulBin}{1222.8}
\newcommand{\ResTTwelveEvkTwoBAcyc}{906.7}

\newcommand{\ResTTwelveMulTwoBAcyc}{910.7}
\newcommand{\ResTTwelveEvkTwoBUniv}{1711.0}

\newcommand{\ResTTwelveMulTwoBUniv}{1714.9}

\newcommand{\ResTTwelveUMulBin}{115.8}

\newcommand{\ResTTwelveUMulTwoB}{120.0}

\newcommand{\ResTFifteenLSum}{844}
\newcommand{\ResTFifteenHMask}{13}

\newcommand{\ResTFifteenDStar}{10}

\newcommand{\ResTFifteenLZeroPq}{1485.8}

\newcommand{\ResTFifteenPqBkw}{1269.7}

\newcommand{\ResTFifteenEvkBin}{1698.9}

\newcommand{\ResTFifteenMulBin}{1701.8}
\newcommand{\ResTFifteenEvkTwoBAcyc}{1217.0}
\newcommand{\ResTFifteenKinTwoBAcyc}{1238.8}

\newcommand{\ResTFifteenMulTwoBAcyc}{1221.0}
\newcommand{\ResTFifteenEvkTwoBUniv}{2320.7}

\newcommand{\ResTFifteenMulTwoBUniv}{2324.7}

\newcommand{\ResTSixteenLSum}{1{,}024}
\newcommand{\ResTSixteenHMask}{13}

\newcommand{\ResTSixteenDStar}{10}

\newcommand{\ResTSixteenLZeroPq}{2963.2}

\newcommand{\ResTSixteenPqBkw}{2530.5}

\newcommand{\ResTSixteenEvkBin}{1829.9}

\newcommand{\ResTSixteenMulBin}{1832.9}
\newcommand{\ResTSixteenEvkTwoBAcyc}{1291.6}

\newcommand{\ResTSixteenMulTwoBAcyc}{1295.6}
\newcommand{\ResTSixteenEvkTwoBUniv}{2468.9}

\newcommand{\ResTSixteenMulTwoBUniv}{2472.9}

\newcommand{\ResTSeventeenLSum}{1{,}229}
\newcommand{\ResTSeventeenHMask}{14}

\newcommand{\ResTSeventeenDStar}{10}

\newcommand{\ResTSeventeenLZeroPq}{5917.4}

\newcommand{\ResTSeventeenPqBkw}{4379.5}

\newcommand{\ResTSeventeenEvkBin}{2095.9}
\newcommand{\ResTSeventeenKinBin}{3413.2}

\newcommand{\ResTSeventeenMulBin}{2098.9}
\newcommand{\ResTSeventeenEvkTwoBAcyc}{1473.9}

\newcommand{\ResTSeventeenMulTwoBAcyc}{1477.9}
\newcommand{\ResTSeventeenEvkTwoBUniv}{2824.6}

\newcommand{\ResTSeventeenMulTwoBUniv}{2828.5}

\newcommand{\ResTSeventeenPkTib}{16.0}
\newcommand{\ResTSeventeenCtKib}{32.0}

\newcommand{\ResProtoMXor}{110{,}056}

\newcommand{\ResProtoMMulTot}{44{,}132}
\newcommand{\ResProtoPkBytes}{64}
\newcommand{\ResProtoEvkKib}{72.22}
\newcommand{\ResProtoEvkTwoLvlKib}{90.67}

\newcommand{\ResProtoKgMs}{1623.5}
\newcommand{\ResProtoKgIqrMs}{16.5}
\newcommand{\ResProtoEncMs}{0.0063}
\newcommand{\ResProtoEncIqrMs}{0.0002}

\newcommand{\ResProtoDecMs}{0.0031}
\newcommand{\ResProtoDecIqrMs}{0.0001}

\newcommand{\ResProtoAddMs}{0.204}
\newcommand{\ResProtoAddIqrMs}{0.065}
\newcommand{\ResProtoMulMs}{0.138}
\newcommand{\ResProtoMulIqrMs}{0.031}
\newcommand{\ResProtoCktMs}{0.551}
\newcommand{\ResProtoCktIqrMs}{0.121}
\newcommand{\ResProtoTrials}{101}
\newcommand{\ResProtoEncCorrect}{101}
\newcommand{\ResProtoDecCorrect}{101}
\newcommand{\ResProtoAddCorrect}{100}
\newcommand{\ResProtoMulCorrect}{98}
\newcommand{\ResProtoCktCorrect}{98}

\setlist[itemize]{leftmargin=*}
\setlist[enumerate]{leftmargin=*}

\newcommand{\mytitle}{Fully Homomorphic Encryption from Product Reed--Muller LPN}

\ifsubmission
\author{}
\authorrunning{}
\institute{}
\title{\mytitle}
\titlerunning{\mytitle}
\else
\author{%
  Binwu Xiang$^{1}$ \quad
  Sihang Pu$^{1}$ \quad
  Hongrui Cui$^{1}$ \quad
  Songyu Wu$^{2}$\\[4pt]
  {\small $^{1}$School of Cryptology, East China Normal University}\\
  {\small $^{2}$Institute of Information Engineering, Chinese Academy of Sciences}\\
  {\footnotesize \texttt{\{bwxiang,sxpu,hrcui\}@sc.ecnu.edu.cn}, \quad \texttt{wusongyu@iie.ac.cn}}%
}
\title{\Large\textbf{\mytitle}}
\date{}
\fi

\begin{document}
\maketitle
\pagestyle{plain}
\vspace{0pt}

\begin{abstract}

In this paper, we formalize a structured-noise binary learning assumption on public coefficient tables called Product Reed--Muller LPN (PRM-LPN). We show that in restricted views, namely bounded evaluation queries and low-degree polynomial components, PRM-LPN is equivalent to standard binary LPN. When the full Reed--Muller coefficient matrices are public, we do not know how to base PRM-LPN on standard binary LPN. Instead, we provide
\begin{enumerate}[label=(\roman*)]
  \item polynomial-time algebraic attacks on PRM-LPN for odd factor degrees and for a bounded number of noise summands,  and
  \item evidence for the quasi-polynomial hardness of PRM-LPN for even factor degrees and a polylogarithmic number of summands via a worst-case search to average-case decision reduction and cryptanalysis of standard attacks.
\end{enumerate}

Using low-noise binary LPN for fresh encryption and quasi-polynomial PRM-LPN for key switching, we construct public-key homomorphic encryption with a classical evaluator over $\FF_2$. Specifically, we have:
\begin{enumerate}[label=(\roman*)]
  \item one-hop leveled homomorphic encryption for arbitrary polynomial depth without circular security, achieving polynomial-time algorithms and sub-polynomial ciphertexts via complexity leveraging, or relaxed efficiency without complexity leveraging where key generation and per-gate evaluation take quasi-polynomial time while encryption, decryption, and ciphertexts remain polynomial, and
  \item multi-hop FHE for arbitrary Boolean circuits, achieving polynomial-time algorithms and sub-polynomial ciphertexts via complexity leveraging, either directly by alternating between two primary level keys or via Gentry's bootstrapping, each under circular / key-dependent message (KDM) security of the respective joint PRM-LPN evaluation-key distribution.
\end{enumerate}
Our constructions are primarily of theoretical interest, as the concrete parameters required by our current analysis are galactic in scale.

\end{abstract}
\ifsubmission\clearpage\fi

\section{Introduction}
\label{sec:intro}

Fully homomorphic encryption (FHE) allows an untrusted party to evaluate an arbitrary Boolean circuit $C$ on encrypted inputs while keeping ciphertext length and decryption work bounded by a fixed polynomial in the security parameter $\csp$, independent of $C$~\cite{Gentry09}. Nearly all known constructions follow Gentry's blueprint over integer or polynomial rings modulo $q$ under lattice assumptions such as learning with errors~\cite{Gentry09,BV11,BGV12,GSW13,DM15,CGGI16} or lattice isomorphism~\cite{BMM25,BLSD26}, achieving leveled homomorphic encryption without circularity and unbounded-depth FHE under circular security (or key-dependent message, KDM) assumptions. Subset-sum constructions likewise operate at densities that heuristically reduce to lattice problems~\cite{MM26}, and FHE without circularity is known from sub-exponentially secure indistinguishability obfuscation and one-way functions~\cite{CLTV15,JLS21,JLS22}.
Prior to Gupte, Ragavan, and Vaikuntanathan~\cite{GRV26}, several classical-evaluator schemes outside lattices and obfuscation relaxed compactness or decryption accuracy, or restricted the circuit class, including ciphertexts growing linearly in branching-program length~\cite{IP07} or circuit depth over composite groups~\cite{MMHS25}, constant-depth threshold evaluation with high decryption error~\cite{JJ25}, range-relative arithmetic error whose output bound can grow exponentially in depth on Boolean circuits~\cite{LLWZ26}, and secret-key degree-$O(\log \csp / \log\log \csp)$ polynomials from sparse learning parity with noise (LPN) over odd prime fields $\FF_p$ ($p \ge 3$) and linearly homomorphic encryption~\cite{CGHKV25}. Gupte, Ragavan, and Vaikuntanathan~\cite{GRV26} use complexity leveraging to construct compact public-key one-hop leveled homomorphic encryption for exact Boolean circuits, meaning Boolean outputs without numerical approximation error up to negligible decryption failure, without circular security, and multi-hop FHE under circular security assumptions,
along two routes: classically from decisional composite residuosity and odd-prime-field LPN, or from short-exponent decisional Diffie--Hellman over $\ZZ_{N^2}^*$ alone in an ElGamal-type variant, both of which are broken quantumly by Shor's algorithm~\cite{Shor94}, and from group-action Diffie--Hellman, which is plausibly post-quantum but requires a \emph{quantum} evaluator.
Code-based candidates have either been restricted to symmetric-key bounded-degree evaluation over $\FF_2$ without noise reduction~\cite{AAPS11}, fallen to algebraic cryptanalysis over larger fields~\cite{BoL11,GOT12}, or run into learnability barriers against linear decryption~\cite{Brakerski13}.

Gupte \etal explicitly ask whether leveled key switching can be instantiated post-quantumly with a classical evaluator~\cite{GRV26}. Over $\FF_2$, a natural approach encrypts each bit as a noisy repetition codeword under an LPN secret and publishes, at each circuit level, a masked Reed--Muller coefficient table of the Boolean polynomial that decodes the input ciphertexts, applies a gate, and re-encrypts under the next level's key~\cite{Gentry09,BV11,GRV26}. Three obstacles stand in the way. Publishing polynomial coefficients exposes the mask in the monomial basis: uniform or sparse coefficient noise yields nearly uniform point evaluations and destroys decryption, whereas noise of degree strictly below the table degree leaves the top-degree coefficients noiseless. Majority decoding across $n$ coordinates also carries nontrivial algebraic degree, inflating the number of public monomials. Most critically, algebraic structure introduced to keep point evaluations biased exposes the public coefficient table to exterior-algebra and syzygy attacks, echoing the cryptanalysis of Reed--Muller public-key schemes~\cite{Sid94,MS07,CB14}. We therefore ask:
\begin{quote}
\emph{Beyond lattices and obfuscation, can LPN-type assumptions support fully homomorphic encryption with a classical evaluator?}
\end{quote}

\subsection{Our Results}
\label{subsec:contributions}

We give a conditional affirmative answer in two parts. We first formulate and analyze a structured-noise binary learning problem on public coefficient tables, \emph{Product Reed--Muller LPN}, proving worst-case to average-case reductions, restricted-model equivalences to standard binary LPN, an unconditional exponential bias bound against top-degree linear tests, and algebraic attacks that determine the admissible parameter regime (Sections~\ref{sec:hardness} and~\ref{sec:cryptanalysis}). Using low-noise binary LPN~\cite{Alekhnovich03,ACPS09} for fresh encryption and Product Reed--Muller LPN for key switching, we then instantiate leveled key switching over $\FF_2$: unlike the one-hop leveled schemes of Gupte \etal~\cite{GRV26}, which rest on established assumptions, even our leveled schemes rely on our new decisional Product Reed--Muller LPN assumption, trading established assumptions for a classical evaluator and plausible post-quantum security purely over $\FF_2$ (Sections~\ref{sec:construction} and~\ref{sec:security}). Without circular security, complexity leveraging yields standard polynomial-time one-hop leveled homomorphic encryption, while omitting complexity leveraging yields a relaxed-efficiency variant with polynomial-time client operations and quasi-polynomial key generation and per-gate evaluation. Adding an explicit circular (KDM) assumption on the respective joint evaluation-key distribution yields two multi-hop FHE routes.

\subsubsection{Product Reed--Muller LPN}

Recall that the binary Reed--Muller code $\RM(D, m)$ consists of all $m$-variable Boolean polynomials in $\BBB_m = \FF_2[x_1, \dots, x_m]/(x_1^2 - x_1, \dots, x_m^2 - x_m)$ of algebraic degree at most $D$, represented in the algebraic normal form (ANF) monomial basis by $M(D, m) = \sum_{j=0}^D \binom{m}{j}$ bits~\cite{MS77}. Fix a secret dimension $n = 2^a$, an even factor degree $d^* \ge 4$, a summand count $L_{\mathrm{sum}} \ge 1$, and a product arity $h_{\mathrm{mask}} \ge 2$, and set $D^* = h_{\mathrm{mask}} d^* \le m$. A noise polynomial $E$ from the product Reed--Muller distribution $\EEE_{\RM}(d^*, m, h_{\mathrm{mask}}, L_{\mathrm{sum}})$ is generated by drawing $h_{\mathrm{mask}} L_{\mathrm{sum}}$ independent codewords $Q_{\nu,\tau} \sample \RM(d^*, m)$ and setting
\[
  E(\vecx) \;=\; \sum_{\nu=1}^{L_{\mathrm{sum}}} \prod_{\tau=1}^{h_{\mathrm{mask}}} Q_{\nu,\tau}(\vecx) \;\in\; \RM(D^*, m).
\]
At any point $\vecx \in \FF_2^m$, each $h_{\mathrm{mask}}$-fold product equals $1$ independently with probability $2^{-h_{\mathrm{mask}}}$, so $E(\vecx)$ is distributed as $\Ber(p)$ with $p = \frac{1}{2}\bigl(1 - (1 - 2^{1 - h_{\mathrm{mask}}})^{L_{\mathrm{sum}}}\bigr) < 1/4$ once $2^{h_{\mathrm{mask}}} \ge 8 L_{\mathrm{sum}}$, while the coefficient vector $\Coeff(E) \in \FF_2^{M(D^*, m)}$ spans full degree $D^*$.

In the spirit of structured-noise LPN~\cite{AG11,BCGI18}, the search problem $\SPRMLPN$ gives an adversary $c$ independent pairs $(\Coeff(\matU_\iota), \Coeff(Y_\iota))_{\iota \in [c]}$ with $\matU_\iota \sample \RM(D^*, m_\iota)^n$, $E_\iota \leftarrow \EEE_{\RM}$, and $Y_\iota = \matU_\iota^{\top}\vecs + E_\iota \bmod 2$, and asks for $\vecs \in \FF_2^n$. The $k$-column decisional problem $\DPRMLPN$ asks to distinguish $(\Coeff(\matU_\iota), \Coeff(\matU_\iota)\matS' + \Coeff(\matE_\iota) \bmod 2)_{\iota \in [c]}$, for $\matS' \sample \FF_2^{n \times k}$ and $\matE_\iota \leftarrow \EEE_{\RM}^k$, from uniform coefficient matrices (Definition~\ref{def:prm}). Our first two results establish reductions and cryptanalytic bounds for this problem.

\begin{informalthm}[Search-to-decision and restricted-model reductions; Section~\ref{sec:hardness}]
\label{ithm:reductions}
\leanpartial{ithm\_reductions}
Suppose $p \in (0, 1/2)$ is bounded away from $1/2$ and $M(d^*, m_1) \ge \frac{16}{(1 - 2p)^2} n$, and set $M = \max_{\iota \in [c]} M(D^*, m_\iota)$.
\begin{enumerate}[label=(\roman*)]
  \item \emph{Worst-case search to average-case decision:} Any time-$T$ quantum or classical distinguisher for single-column $\DPRMLPN$ with advantage $\varepsilon$ yields a time-$O\bigl(\frac{n^2}{\varepsilon^2}(T + \poly(c, n, M))\bigr)$ learner that recovers any fixed worst-case secret $\vecs \in \FF_2^n$ from a single $\SPRMLPN$ instance with probability at least $\frac{3}{8}\varepsilon - 2^{-n}$, without losing a factor of $M$ in advantage. A column hybrid reduces $k$-column $\DPRMLPN$ to single-column $\DPRMLPN$ with advantage loss $k$.
  \item \emph{Equivalence to standard LPN in restricted views:} Both the low-degree polynomial component of degree at most $d^*$ and adaptive access to at most $2^{d^* + 1} - 1$ point evaluations per table are information-theoretically equivalent to standard binary LPN at noise rate $p$.
\end{enumerate}
\end{informalthm}

\begin{informalthm}[Linear-test bias bound and algebraic attacks; Section~\ref{sec:cryptanalysis}]
\label{ithm:cryptanalysis}
\leanpartial{ithm\_cryptanalysis}
Let $E \leftarrow \EEE_{\RM}(d^*, m, h_{\mathrm{mask}}, L_{\mathrm{sum}})$ with $h_{\mathrm{mask}} \ge 2$ and $D^* = h_{\mathrm{mask}} d^* \le m$, and denote by $\pi_{D^*}(E)$ its homogeneous degree-$D^*$ part.
\begin{enumerate}[label=(\roman*)]
  \item \emph{Top-degree linear tests:} Every non-zero $\FF_2$-linear functional on $\pi_{D^*}(E)$ has bias at most $\bigl((h_{\mathrm{mask}} - 1)\, 2^{-\binom{2d^*}{d^*}}\bigr)^{L_{\mathrm{sum}}}$. Whenever $h_{\mathrm{mask}} \le 2^{\binom{2d^*}{d^*} - 1}$, $L_{\mathrm{sum}}\bigl(\binom{2d^*}{d^*} - \log h_{\mathrm{mask}}\bigr) = \omega(1)$, and $\log(c k) = o\bigl(L_{\mathrm{sum}}(\binom{2d^*}{d^*} - \log h_{\mathrm{mask}})\bigr)$, this rules out any distinguisher that applies unbounded preprocessing to $\Coeff(\matU_\iota)$ and makes at most $\theta L_{\mathrm{sum}}\bigl(\binom{2d^*}{d^*} - \log h_{\mathrm{mask}}\bigr)$ adaptive top-degree linear queries per column for any constant $\theta \in (0, 1)$.
  \item \emph{Annihilator syzygies:} Product-codeword annihilators of $E$ have degree $L_{\mathrm{sum}} d^*$, and distinguishing real from uniform tables via the kernel dimension of the degree-$L_{\mathrm{sum}} d^*$ syzygy map requires linear systems of dimension at least $2^{L_{\mathrm{sum}} d^*}$ whenever $L_{\mathrm{sum}} d^* \le n/2$.
  \item \emph{Polynomial-time attacks outside our parameter regime:} When $d^*$ is odd, on a single table $Y = \matU^{\top}\vecs + E \bmod 2$, projecting partial-derivative matrices of $\pi_{D^*}(Y)$ onto the common right kernel of the public matrices recovers $\vecs$ in time $\poly(M(D^*, m))$ for $m = \Omega(n)$ when either $h_{\mathrm{mask}} = \Theta(\log\log n)$, $D^* = O(\log n)$, and $L_{\mathrm{sum}} = \mathrm{polylog}(n)$, or $h_{\mathrm{mask}} \ge 4$, $D^* = O(1)$, and $L_{\mathrm{sum}} = n^{o(1)}$, as well as for $h_{\mathrm{mask}} = 3$, $D^* = O(1)$, $L_{\mathrm{sum}} = n^{o(1)}$, and $m \ge (\frac{3d^* + 1}{2} + \epsilon)n$ with constant $\epsilon > 0$. Even when $d^*$ is even, the $(L_{\mathrm{sum}} + 1)$-st exterior divided-power operator $\gamma_{L_{\mathrm{sum}} + 1}$ vanishes identically on $\pi_{D^*}(E)$, distinguishing $\DPRMLPN$ in time $\poly(M(D^*, m))$ whenever $L_{\mathrm{sum}} \le \min(D^*/3, c_0 \log(m / D^*))$ for any constant $c_0 > 0$, $m = \Omega(n)$, and $D^* = n^{o(1)}$, whereas no non-zero multilinear polynomial of degree at most $L_{\mathrm{sum}}$ in all $M(D^*, m)$ coefficients vanishes identically on the noise support.
\end{enumerate}
\end{informalthm}

Informal Theorem~\ref{ithm:cryptanalysis} pins down our parameter choices: we restrict to even $d^* \ge 4$ to defeat partial-derivative kernel attacks and set $L_{\mathrm{sum}} = \ceil{a^3 / 4} = \Theta(\log^3 n)$ with $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3 = \Theta(\log\log n)$ so that $p \in (0.058, 0.125] \subset (0, 1/4)$ while divided-power linearization over $\binom{n}{L_{\mathrm{sum}} + 1}$ variables has complexity $2^{\Theta(L_{\mathrm{sum}}(\log n + D^*))} = 2^{\Theta(\log^4 n)}$. On these parameters, BKW on point evaluations~\cite{BKW03} runs in time $2^{O(n / \log n)}$ and annihilator-syzygy distinguishing solves linear systems of dimension at least $2^{L_{\mathrm{sum}} d^*}$ (with heuristic cost $2^{\Theta(\log^4 n / \log\log n)}$ at $d^* = \Theta(\log n / \log\log n)$). Assumption~\ref{asm:prm} therefore posits quantum hardness $2^{\Omega(\Lambda(n, d^*))}$ for $c \in \{1, 2\}$ tables with exponent $\Lambda(n, d^*) = \min(L_{\mathrm{sum}} d^*, n / \log n)$, which is quasi-polynomial $2^{\Omega(\mathrm{polylog}\,n)}$ in internal dimension $n$.

\subsubsection{Leveled and Fully Homomorphic Encryption}

To encrypt fresh plaintexts without placing any Reed--Muller polynomial in the public key, we use low-noise binary LPN public-key encryption~\cite{Alekhnovich03} in the primal normal form of Applebaum \etal~\cite{ACPS09}. In dimension $n_0$ with $N \le 3 n_0$ samples at noise rate $p_0 = 1/(4\sqrt{n_0})$, the best known classical and quantum decoding attacks run in time $2^{\Theta(\sqrt{n_0})}$~\cite{Stern89,KT17,YS16,YZW19}, and Assumption~\ref{asm:lpn} posits sub-exponential quantum hardness $2^{\Omega(n_0^{\epsilon_0})}$ for some constant $\epsilon_0 \in (0, 1/2]$. Combining low-noise binary LPN with $\DPRMLPN$-masked key-switching keys yields our main leveled construction.

\begin{informalthm}[One-hop leveled homomorphic encryption; Corollary~\ref{cor:fhe-cpa}(b)]
\label{ithm:lhe}
\leanvariant{ithm\_lhe}
Assume sub-exponential hardness of low-noise binary LPN in dimension $n_0$ at noise rate $1/(4\sqrt{n_0})$ with exponent $\epsilon_0 \in (0, 1/2]$, and quasi-polynomial hardness $2^{\Omega(\Lambda(n, d^*))}$ of decisional Product Reed--Muller LPN in internal dimension $n$ with $\Lambda(n, d^*) = \min(L_{\mathrm{sum}} d^*, n / \log n)$. Then there exists a public-key one-hop leveled homomorphic encryption scheme $(\KeyGen,\allowbreak \Enc,\allowbreak \Eval,\allowbreak \Dec)$ over $\FF_2$ with classical algorithms satisfying, for every polynomial depth bound $L = L(\csp)$ and every polynomial-size Boolean circuit $C$ of depth at most $L$:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Correctness:} Fresh ciphertexts decrypt to $b$ with probability $1 - \negl(\csp)$, and evaluated ciphertexts decrypt to $C(\vecb)$ with probability $1 - \negl(\csp)$, including when fixed evaluation keys are reused across honestly encrypted fresh ciphertexts for adaptively chosen plaintexts and valid internal ciphertexts.
  \item \emph{Security:} \indcpa security holds against polynomial-time quantum adversaries without any circular security assumption.
  \item \emph{Compactness:} Evaluated ciphertexts have sub-polynomial length $2^{\Theta(\sqrt{\log \csp})} = \csp^{o(1)}$ bits under binary index encoding, or $2^{\Theta(\log \csp / \log\log \csp)} = \csp^{o(1)}$ bits under two-block one-hot index encoding, independent of $L$ and $|C|$.
  \item \emph{Efficiency:} $\KeyGen(\onesec, 1^L)$ runs in time $\poly(\csp, L)$, $\Enc(\pk, b)$ and $\Dec(\sk, \ct)$ run in time $\poly(\csp)$ independent of $L$ with $|\sk| = \poly(\csp)$ independent of $L$, and $\Eval(\evk, C, \ct_1, \dots, \ct_\mu)$ runs in time $\poly(\csp, L, \mu, |C|)$.
\end{enumerate}
\end{informalthm}

Complexity leveraging enters Informal Theorem~\ref{ithm:lhe} because an explicit degree-$D^*$ Reed--Muller key-switching table in internal dimension $n = 2^a$ has monomial count $M = 2^{\Theta(\log^2 n)}$ under binary index encoding (\SchemeLevel), matching an $\Omega(\log n)$ gate-degree lower bound for per-input majority decoding under uniform full-cube randomness, whereas two-block one-hot index encoding lowers the per-table monomial count at fixed $n$ to $M = 2^{\Theta(\log n \log\log n)}$ while keeping $(n_0 + n)$-bit fresh ciphertexts and $2n$-bit evaluated ciphertexts identical in length (\SchemeLevelTwoB, Section~\ref{sec:construction}). At fixed security parameter $\csp$, choosing $a = \Theta(\sqrt{\log \csp})$ in \SchemeLevel or $a = \Theta(\log \csp / \log\log \csp)$ in \SchemeLevelTwoB (with $n_0 = n^2$) keeps $M = \poly(\csp)$ while ensuring $\Lambda(n, d^*) = \omega(\log \csp)$ and $n_0^{\epsilon_0} = \omega(\log \csp)$. Two-block encoding thus saves table size at fixed $n$, whereas under the parameter selection of Corollary~\ref{cor:fhe-cpa}(b) it produces asymptotically longer, though still sub-polynomial, evaluated ciphertexts of $2^{\Theta(\log \csp / \log\log \csp)}$ vs.\ $2^{\Theta(\sqrt{\log \csp})}$ bits. Without complexity leveraging, setting $n = \Theta(\csp \log \csp)$ and $n_0 = \Theta(\csp^2)$ satisfies our \emph{relaxed-efficiency} leveled homomorphic encryption notion (Section~\ref{subsec:prelim-defs}): for any fixed circuit, encryption, decryption, public keys, and $\Theta(\csp \log \csp)$-bit evaluated ciphertexts remain $\poly(\csp)$, while $\KeyGen$ and per-gate $\Eval$ run in quasi-polynomial time $2^{\Theta(\log^2 \csp)}$ or $2^{\Theta(\log \csp \log\log \csp)}$ against $\poly(\csp, |\evk|)$-time quantum adversaries (Corollary~\ref{cor:fhe-cpa}(a)). The linearly homomorphic specialization \SchemeLHE retains only the input-conversion table $\Kin$ and the level XOR tables. As in Gupte \etal~\cite{GRV26}, complexity leveraging incurs galactic concrete parameters: Section~\ref{sec:eval} evaluates explicit key sizes, analytical attack costs, and client timings, showing that known quantum attacks exceed per-level evaluation-key size only at galactic dimensions.

With fresh evaluation coins and a good key transcript, each gate preserves its target repetition-code error bound below $n/4$ except with the failure probability bounded in Section~\ref{sec:security}, so distinct level keys in \SchemeLevel and \SchemeLevelTwoB serve solely to avoid circularity in the security reduction. To obtain unbounded-depth multi-hop FHE, we formulate an explicit circular (key-dependent message, KDM) security assumption on $\DPRMLPN$ (Assumption~\ref{def:circ-prm}), which posits pseudorandomness either of the joint evaluation-key distribution alternating between two primary level keys $\matS_1, \matS_2$ via intermediate NAND keys $\matS_{\mathrm{mid},1}, \matS_{\mathrm{mid},2}$ together with the entry sample $(\Coeff(\matU_{\mathrm{in}}), \Coeff(\matY_{\mathrm{in}}))$ (\SchemeFHE, Assumption~\ref{def:circ-prm}(1)), or of an $O(\log n)$-level evaluation key together with $(\Coeff(\matU_{\mathrm{in}}), \Coeff(\matY_{\mathrm{in}}))$ and an encrypted bootstrapping key (\SchemeBoot, Assumption~\ref{def:circ-prm}(2)), from which the security reduction forms $\Kin$ by adding $\Coeff(\matF^{\mathrm{ref}}_{\matS_{\mathrm{init}}})$, with \SchemeBoot providing an explicit homomorphic decryption circuit and an alternative circular key arrangement. As in FHE schemes from learning with errors~\cite{Gentry09,BV11,BGV12} and Gupte \etal~\cite{GRV26}, assuming circular security of the evaluation key is close to assuming security of the resulting FHE scheme. Removing the bootstrapping key in \SchemeBoot or omitting the back-edge tables from $\matS_2$ to $\matS_1$ in \SchemeFHE restores an acyclic key chain whose security reduces to plain $\DPRMLPN$ and low-noise binary LPN.

\begin{informalthm}[Multi-hop fully homomorphic encryption; Corollary~\ref{cor:fhe-cpa}(b)]
\label{ithm:fhe}
\leanvariant{ithm\_fhe}
Assume sub-exponential hardness of low-noise binary LPN in dimension $n_0$ and quasi-polynomial circular (KDM) security of Product Reed--Muller LPN in internal dimension $n$, namely Assumption~\ref{def:circ-prm}(1) for \SchemeFHE or Assumption~\ref{def:circ-prm}(2) for \SchemeBoot. Then there exists a public-key multi-hop fully homomorphic encryption scheme over $\FF_2$, instantiated either directly by alternating between two primary level keys with a constant number of key-switching tables (\SchemeFHE) or via Gentry's bootstrapping over an $O(\log n)$-depth decryption circuit (\SchemeBoot), such that $\KeyGen(\onesec)$, $\Enc(\pk, b)$, and $\Dec(\sk, \ct)$ run in time $\poly(\csp)$ with $\csp^{o(1)}$-bit evaluated ciphertexts independent of circuit size and cumulative depth, and $\Eval(\evk, C, \ct_1, \dots, \ct_\mu)$ runs in time $\poly(\csp, \mu, |C|)$ per call. For any polynomial bounds on the number of fresh inputs $\mu$, the number of hops $t$, and the deterministic cumulative circuit-size budget $S$ satisfied along every execution path, all outputs across an adaptive multi-hop evaluation decrypt correctly except with joint probability $\negl(\csp)$.
\end{informalthm}

Table~\ref{tab:asymptotic} compares our asymptotic results against prior homomorphic encryption constructions beyond quadratic polynomials, writing $L$ for circuit depth, $\ell_{\mathrm{BP}}$ for branching-program length, $w$ for circuit width, $\FF_p$ ($p \ge 3$) for odd prime fields, and $\varepsilon\eta_C$ for range-relative error against output bound $\eta_C$. Unless noted otherwise in the Model column, schemes are public-key with a classical evaluator, negligible decryption error, and $\poly(\csp, L)$-time $\KeyGen$ and per-gate $\Eval$. In our rows, paired costs are listed in binary and two-block order, key generation builds the entry and level tables, a leveled XOR or NAND gate makes one or three lookups, respectively, and \SchemeBoot additionally evaluates the decryption circuit after each outer gate. The relaxed-efficiency key-size entries assume $L \ge 1$, while $L = 0$ retains $\Kin$ alone.

\newcommand{\tcell}[1]{{\renewcommand{\arraystretch}{1.06}\begin{tabular}{@{}c@{}}\rule{0pt}{2.2ex}#1\rule[-0.85ex]{0pt}{0pt}\end{tabular}}}
\newcommand{\tcelll}[1]{{\renewcommand{\arraystretch}{1.06}\begin{tabular}{@{}l@{}}\rule{0pt}{2.2ex}#1\rule[-0.85ex]{0pt}{0pt}\end{tabular}}}
\newlength{\tabusable}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}m{#1\tabusable}}
\newcolumntype{C}[1]{>{\centering\arraybackslash}m{#1\tabusable}}
\begin{table}[!ht]
\centering
\caption{Comparison of homomorphic encryption constructions beyond quadratic polynomials.}
\label{tab:asymptotic}
\footnotesize
\setlength{\aboverulesep}{0pt}
\setlength{\belowrulesep}{0pt}
\setlength{\tabcolsep}{3.4pt}
\setlength{\tabusable}{\dimexpr\textwidth-12\tabcolsep\relax}
\renewcommand{\arraystretch}{1.34}
\begin{tabular}{L{0.174}L{0.241}C{0.167}C{0.138}C{0.120}C{0.160}}
\toprule
\rule{0pt}{2.4ex}\textbf{Scheme}\rule[-1.0ex]{0pt}{0pt} & \textbf{Assumption} & \textbf{Circuits} & \textbf{Model} & \textbf{$|\ct_{\mathrm{eval}}|$} & \textbf{$|\evk|$} \\
\midrule
\multicolumn{6}{l}{\rule{0pt}{2.4ex}\textbf{Bounded-depth and leveled constructions} \emph{(without circular security)}\rule[-0.85ex]{0pt}{0pt}} \\
\midrule
\tcelll{BGV, GSW\\{\scriptsize\cite{BGV12,GSW13}}}
  & LWE / Ring-LWE & Depth-$L$ Boolean & Multi-hop & $\poly(\csp)$ & $\poly(\csp, L)$ \\
MM~\cite{MM26}
  & Subset sum & Depth-$L$ Boolean & Multi-hop & $\poly(\csp)$ & $\poly(\csp, L)$ \\
IP~\cite{IP07}
  & DCR & Branching program & One-hop & $\ell_{\mathrm{BP}}\,\poly(\csp)$ & None \\
JJ~\cite{JJ25}
  & Subexponential DDH & Depth-$O(1)$ threshold & \tcell{One-hop,\\high error} & $\poly(\csp)$ & $\poly(\csp, w)$ \\
MMHS~\cite{MMHS25}
  & \tcelll{Composite-group\\decisional} & Depth-$L$ arithmetic & Multi-hop & $L\,\poly(\csp)$ & None \\
LLWZ~\cite{LLWZ26}
  & Any compact $\ZZ_2$-AHE & Depth-$L$ arithmetic & \tcell{One-hop,\\error $\varepsilon\eta_C$} & \tcell{$\varepsilon^{-2}\poly(\csp)$\\{\scriptsize ($2^{\Omega(L)}$ Bool.)}} & Base AHE \\
\tcelll{CGHKV\\{\scriptsize\cite{CGHKV25}}}
  & \tcelll{Sparse $\FF_p$-LPN\\+ any LHE} & \tcell{Deg.\ $O(\frac{\log\csp}{\log\log\csp})$,\\$\poly(\csp)$ terms} & \tcell{One-hop,\\secret-key} & $\poly(\csp)$ & $\poly(\csp)$ \\
\tcelll{GRV-I~{\scriptsize\cite{GRV26}}\\{\scriptsize (leveraged)}}
  & \tcelll{Subexp.\ DCR + $\FF_p$-LPN\\or short-exp.\ DDH\\over $\ZZ_{N^2}^*$} & Depth-$L$ Boolean & One-hop & $\mathrm{polylog}(\csp)$ & $\poly(\csp, L)$ \\
\tcelll{GRV-II~{\scriptsize\cite{GRV26}}\\{\scriptsize (leveraged)}}
  & \tcelll{Subexponential\\group-action DDH} & Depth-$L$ Boolean & \tcell{One-hop,\\quantum eval.} & $\csp^{o(1)}$ & $\poly(\csp, L)$ \\
\rowcolor{hlblue}
\tcelll{\SchemeLevel, $\mathsf{\text{-}2B}$\\{\scriptsize (relaxed eff.)}}
  & \tcelll{Quasi-poly.\ PRM-LPN\\+ subexp.\ $\FF_2$-LPN} & Depth-$L$ Boolean & \tcell{One-hop,\\relaxed eff.} & $\Theta(\csp\log\csp)$ & \tcell{$L\,2^{\Theta(\log^2\csp)}$,\\$L\,2^{\Theta(\log\csp\log\log\csp)}$} \\
\rowcolor{hlyellow}
\tcelll{\SchemeLevel, $\mathsf{\text{-}2B}$\\{\scriptsize (leveraged)}}
  & \tcelll{Quasi-poly.\ PRM-LPN\\+ subexp.\ $\FF_2$-LPN} & Depth-$L$ Boolean & One-hop & \tcell{$2^{\Theta(\sqrt{\log\csp})}$,\\$2^{\Theta(\frac{\log\csp}{\log\log\csp})}$} & $\poly(\csp, L)$ \\
\midrule
\multicolumn{6}{l}{\rule{0pt}{2.4ex}\textbf{Unbounded-depth FHE constructions}\rule[-0.85ex]{0pt}{0pt}} \\
\midrule
\tcelll{BGV, GSW\\{\scriptsize\cite{BGV12,GSW13}}}
  & \tcelll{LWE +\\circular security} & Arbitrary Boolean & Multi-hop & $\poly(\csp)$ & $\poly(\csp)$ \\
MM~\cite{MM26}
  & \tcelll{Subset sum +\\circular security} & Arbitrary Boolean & Multi-hop & $\poly(\csp)$ & $\poly(\csp)$ \\
\tcelll{CLTV, JLS\\{\scriptsize\cite{CLTV15,JLS22}}}
  & \tcelll{Subexponential iO\\+ one-way functions} & Arbitrary Boolean & Multi-hop & $\poly(\csp)$ & $\poly(\csp)$ \\
\tcelll{GRV-I~{\scriptsize\cite{GRV26}}\\{\scriptsize (leveraged)}}
  & \tcelll{Subexp.\ DCR+$\FF_p$-LPN /\\short-exp.\ DDH ($\ZZ_{N^2}^*$)\\+ circular security} & Arbitrary Boolean & Multi-hop & $\mathrm{polylog}(\csp)$ & $\poly(\csp)$ \\
\tcelll{GRV-II~{\scriptsize\cite{GRV26}}\\{\scriptsize (leveraged)}}
  & \tcelll{Subexp.\ group-action\\DDH + circular security} & Arbitrary Boolean & \tcell{Multi-hop,\\quantum eval.} & $\csp^{o(1)}$ & $\poly(\csp)$ \\
\rowcolor{hlyellow}
\tcelll{\SchemeFHE,\\\SchemeBoot\\{\scriptsize (leveraged)}}
  & \tcelll{Quasi-poly.\ PRM-LPN\\+ subexp.\ $\FF_2$-LPN\\+ circular security} & Arbitrary Boolean & Multi-hop & $\csp^{o(1)}$ & $\poly(\csp)$ \\
\bottomrule
\end{tabular}
\vspace{3pt}
\raggedright\scriptsize\emph{Note:} Pairs: binary, 2B. $\KeyGen$ builds $\Kin$, level tables. XOR/NAND: $1$/$3$ lookups. \SchemeBoot adds decryption per gate.
\end{table}

\subsection{Related Work}
\label{subsec:related}

\paragraph{Homomorphic Encryption from Lattices, Subset Sum, and Obfuscation.}
Schemes based on learning with errors, ring-LWE, and lattice isomorphism~\cite{Gentry09,BV11,BGV12,GSW13,DM15,CGGI16,BMM25,BLSD26} achieve polynomial-size evaluation keys and practical concrete performance. Malavolta and Maradni~\cite{MM26} construct FHE from low-density and high-density subset sum in parameter regimes that heuristically reduce to lattice problems. Canetti \etal~\cite{CLTV15} and Jain, Lin, and Sahai~\cite{JLS21,JLS22} construct FHE without circular security from sub-exponentially secure indistinguishability obfuscation and rerandomizable encryption or one-way functions, with~\cite{JLS22} avoiding LWE via large-field LPN, DLIN on pairings, and $\mathsf{NC}^0$ pseudorandom generators, while Rothblum~\cite{Rothblum11} builds public-key encryption from weakly linearly homomorphic private-key bit encryption.

\paragraph{Non-Lattice Homomorphic Encryption, LPN, and Group Actions.}
Several classical-evaluator constructions evaluate beyond quadratic polynomials without lattices by relaxing compactness or exact Boolean correctness: Ishai and Paskin~\cite{IP07} evaluate branching programs under DCR with ciphertexts linear in program length, Jain and Jin~\cite{JJ25} evaluate constant-depth threshold circuits from sub-exponential DDH with high decryption error, Mahdavi \etal~\cite{MMHS25} evaluate arithmetic circuits under a new composite-group decisional assumption with ciphertexts growing linearly in depth, and Liu, Lu, Wang, and Zhang~\cite{LLWZ26} evaluate polynomial-depth arithmetic circuits from any compact $\ZZ_2$-additively homomorphic scheme with range-relative error $\varepsilon \eta_C$, where $\eta_C$ can grow exponentially with depth on Boolean circuits. For exact evaluation with compact ciphertexts, Corrigan-Gibbs \etal~\cite{CGHKV25} combine sparse LPN over odd prime fields ($p \ge 3$) with linearly homomorphic encryption to evaluate $\poly(\csp)$-monomial polynomials of degree $O(\log \csp / \log\log \csp)$ in the secret-key model.

Gupte \etal~\cite{GRV26} construct complexity-leveraged leveled key-switching sequences in the public-key model from decisional composite residuosity and odd-prime-field LPN, or from short-exponent decisional Diffie--Hellman over $\ZZ_{N^2}^*$ alone in an ElGamal-type variant, with a classical evaluator, and from group-action Diffie--Hellman with classical ciphertexts and a quantum evaluator, obtaining multi-hop FHE under circular security assumptions and concrete parameters at galactic thresholds in all cases. We follow the same leveled key-switching blueprint over $\FF_2$, replacing composite residuosity, short-exponent Diffie--Hellman, and group actions by $\DPRMLPN$-masked Reed--Muller key-switching keys: this trades established leveled assumptions for a classical evaluator over $\FF_2$ and lowers the pre-leveraging evaluation-key size in the internal dimension from sub-exponential $2^{n^{\Omega(1)}}$ in their DCR--LPN construction, or $2^{2^{O(\sqrt{\log b \log\log b})}}$ in their group-action construction, to quasi-polynomial $2^{\Theta(\log^2 n)}$ or $2^{\Theta(\log n \log\log n)}$.

\paragraph{Structured-Noise LPN, Reed--Muller Codes, and Circular Security.}
Public-key encryption from low-noise binary LPN originates with Alekhnovich~\cite{Alekhnovich03} and Applebaum \etal~\cite{ACPS09}, with sub-exponential security analyzed by Yu and Steinberger~\cite{YS16} and Yu \etal~\cite{YZW19}. Algebraic attacks on LPN and LWE with structured noise begin with Arora and Ge~\cite{AG11} and were developed for regular, sparse, and composite-modulus noise by Briaud and {\O}ygarden~\cite{BO23}, Steiner~\cite{Ste24}, Cueto Noval \etal~\cite{NMSU25}, and Chen, Ji, and Li~\cite{CJL26}, while Boyle \etal~\cite{BCGI18} use structured-noise LPN for pseudorandom correlation generators. Armknecht \etal~\cite{AAPS11} construct symmetric-key bounded-degree homomorphic encryption from Reed--Muller codes. Public-key cryptosystems that disguise a secret Reed--Muller or algebraic code inside a scrambled generator matrix~\cite{Sid94,KY01,BoL11} were broken by code-structure distinguishers~\cite{Cor04,MS07,GOT12,CB14}. Section~\ref{sec:cryptanalysis} explains why keeping $\RM(D^*, m)$ public and placing algebraic structure solely in the additive noise avoids hidden-code attacks while opening syzygy and divided-power channels that we bound explicitly. Known separations between \indcpa security and circular/KDM security~\cite{ABBC10,CGH12,KRW15,GKW17} motivate stating Assumption~\ref{def:circ-prm} explicitly, and Brakerski's learnability barrier~\cite{Brakerski13} alongside Bogdanov and Lee's black-box limits~\cite{BL13} are respected by our majority-of-parities decryption function (Remark~\ref{rem:brakerski}).

\subsection{Organization}
\label{subsec:org}

Section~\ref{sec-overview} gives a technical overview of our assumptions, cryptanalysis, and homomorphic constructions. Section~\ref{sec:prelim} fixes notation and preliminaries. Section~\ref{sec:hardness} defines $\SPRMLPN$ and $\DPRMLPN$, states Assumption~\ref{asm:prm}, and proves our search-to-decision, multi-column, and restricted-model LPN reductions, while Section~\ref{sec:cryptanalysis} proves the top-degree linear-test bias bound and analyzes algebraic attacks. Section~\ref{sec:construction} presents our leveled and FHE schemes, Section~\ref{sec:security} proves correctness, \indcpa security, and asymptotic parameter regimes, Section~\ref{sec:eval} evaluates concrete parameters, client timings, and small-scale full-ANF verification, and Section~\ref{sec:conclusion} concludes with open problems.

\section{Technical Overview}
\label{sec-overview}

We now outline the ideas behind Product Reed--Muller LPN, its algebraic cryptanalysis, and our leveled and fully homomorphic encryption schemes over $\FF_2$.

\subsection{Key Switching over Binary Fields}
\label{subsec:ov-ks}

Let $n = 2^a$, write $\vecone_n \in \FF_2^n$ for the all-ones vector, and write $\wt(\vece)$ for the Hamming weight of $\vece \in \FF_2^n$. Under a secret key matrix $\matS \in \FF_2^{n \times n}$, an evaluated ciphertext encrypting $b \in \FF_2$ is a pair $\ct = (\vecu, \vecv) \in \FF_2^n \times \FF_2^n$ whose noisy codeword encodes $b$ via the $n$-bit repetition code with bounded error weight:
\[
  \vecy_{\matS}(\ct) \;=\; \vecv + \matS^{\top}\vecu \;=\; b\vecone_n + \vece \pmod 2, \qquad \wt(\vece) \;\le\; \delta n < n/2.
\]
Decryption outputs the majority bit $\Maj_n(\vecy_{\matS}(\ct)) = \mathbf{1}\{\wt(\vecy_{\matS}(\ct)) > n/2\}$. Following the leveled key-switching blueprint~\cite{Gentry09,BV11,BGV12,GRV26}, a homomorphic gate switching from input key $\matS_{\mathrm{in}}$ to output key $\matS_{\mathrm{out}}$ is specified by an $m$-variable Boolean polynomial vector $\matF_{\matS_{\mathrm{in}}}(\vecx)$ in the input ciphertext bits and evaluation randomness $\vecrho$ that decodes the inputs, applies the gate, and writes the output bit across $n$ coordinates. Publishing the ANF coefficient matrices in $\BBB_m = \FF_2[x_1,\dots,x_m]/(x_1^2 - x_1, \dots, x_m^2 - x_m)$ of a uniform degree-$D^*$ polynomial vector $\matU$ together with
\[
  \matP \;=\; \matS_{\mathrm{out}}^{\top}\matU + \matF_{\matS_{\mathrm{in}}} + \matE \pmod 2
\]
allows a classical evaluator to compute $\ct' = (\matU(\vecx), \matP(\vecx)) \in \FF_2^{2n}$, whose noisy codeword under $\matS_{\mathrm{out}}$ is $\matF_{\matS_{\mathrm{in}}}(\vecx) + \matE(\vecx) \bmod 2$.

To keep the public key free of Reed--Muller tables and avoid circular encryption of the initial key, fresh plaintexts are encrypted under a sparse-secret primal normal-form LPN public-key scheme with initial secret key $\matS_{\mathrm{init}}$~\cite{Alekhnovich03,ACPS09}. An initial key-switching key $\Kin : \matS_{\mathrm{init}} \to \matS_0$ converts fresh ciphertexts once into $2n$-bit ciphertexts under $\matS_0$ and initiates the acyclic sequence of level keys $\matS_{\mathrm{init}} \to \matS_0 \to \dots \to \matS_L$ shown in Figure~\ref{fig:arch}. Each circuit level $\tau$ provides both a direct addition key $\mathsf{K}_{\mathrm{xor},\tau} : \matS_{\tau-1} \to \matS_\tau$ ($1$ lookup) and a two-step multiplication path where each NAND gate refreshes both inputs using $\mathsf{K}_{\mathrm{ref},\tau} : \matS_{\tau-1} \to \matS_{\mathrm{mid},\tau}$ with fresh coins before querying $\mathsf{K}_{\mathrm{nand},\tau} : \matS_{\mathrm{mid},\tau} \to \matS_\tau$ once ($3$ lookups total).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
    font=\scriptsize,
    >=Latex,
    key/.style={draw, circle, semithick, minimum size=0.92cm, inner sep=1pt, fill=white},
    lab/.style={midway, above, inner sep=1.5pt}
]
  \node[key] (si) at (0, 0) {$\matS_{\mathrm{init}}$};
  \node[key] (s0) at (2.5, 0) {$\matS_0$};
  \node[key] (m1) at (5.0, -0.92) {$\matS_{\mathrm{mid},1}$};
  \node[key] (s1) at (7.5, 0) {$\matS_1$};
  \node (dots) at (9.1, 0) {$\cdots$};
  \node[key] (sL) at (10.7, 0) {$\matS_L$};
  \draw[->, semithick] (si) -- node[lab] {$\Kin$} node[midway, below, inner sep=1.5pt] {$n_0{+}n \to 2n$} (s0);
  \draw[->, semithick] (s0) -- node[lab] {$\mathsf{K}_{\mathrm{xor},1}$ ($1$ lookup)} (s1);
  \draw[->, semithick] (s0) -- node[pos=0.58, below left, inner sep=3pt] {$2\times\mathsf{K}_{\mathrm{ref},1}$} (m1);
  \draw[->, semithick] (m1) -- node[midway, below right, inner sep=2.5pt] {$1\times\mathsf{K}_{\mathrm{nand},1}$} (s1);
  \draw[->, semithick] (s1) -- (dots);
  \draw[->, semithick] (dots) -- (sL);
  \node[align=center] at (5.5, 0.84) {security proof replaces keys from right to left};
  \draw[<-, semithick, dashed] (0.6, 0.62) -- (10.1, 0.62);
\end{tikzpicture}
\caption{Key graph of \SchemeLevel: $1$ XOR lookup, or $2$ refresh and $1$ NAND lookup.}
\label{fig:arch}
\end{figure}

When the input ciphertext bits are set to zero, $\matF_{\matS_{\mathrm{in}}}$ collapses to a known constant on the randomness variables, exposing $\Coeff(\matY) = \Coeff(\matU)\matS_{\mathrm{out}} + \Coeff(\matE) \bmod 2$ (Proposition~\ref{prop:key-cascade}(1)). The core tension is now immediate: \emph{decryption correctness requires every point evaluation $E_j(\vecx)$ to be biased toward $0$, whereas key-hiding security requires the public ANF coefficients $\Coeff(E_j)$ to mask $\matS_{\mathrm{out}}$ up to full degree $D^*$.} Naive distributions fail one requirement or the other: independent Bernoulli or sparse ANF coefficients evaluate to nearly uniform bits $\Ber(1/2)$, whereas sampling $E_j$ of degree strictly below $D^*$ leaves the homogeneous top-degree equation $\pi_{D^*}(Y_j) = \pi_{D^*}(\matU)^{\top}\vecs_{\mathrm{out},j}$ noiseless and solvable by Gaussian elimination (Theorem~\ref{thm:flattening}(1)).

\subsection{Product Reed--Muller Noise and Reductions}
\label{subsec:ov-prm}

To achieve biased point evaluations alongside full-degree pseudorandom coefficients, we sample each noise coordinate as a sum of products of random low-degree Reed--Muller codewords:
\[
  E(\vecx) \;=\; \sum_{\nu=1}^{L_{\mathrm{sum}}} \prod_{\tau=1}^{h_{\mathrm{mask}}} Q_{\nu,\tau}(\vecx) \;\in\; \RM(D^*, m), \qquad Q_{\nu,\tau} \sample \RM(d^*, m), \quad D^* = h_{\mathrm{mask}} d^*.
\]
Because $1 \in \RM(d^*, m)$ makes point evaluation $Q \mapsto Q(\vecx)$ a non-zero $\FF_2$-linear functional, each $Q_{\nu,\tau}(\vecx)$ is uniform over $\FF_2$, and independence across the $h_{\mathrm{mask}} L_{\mathrm{sum}}$ factors ensures that every product equals $1$ at $\vecx \in \FF_2^m$ with probability $2^{-h_{\mathrm{mask}}}$. Hence $E(\vecx) \sim \Ber(p)$ satisfies $p < 1/4$ as soon as $2^{h_{\mathrm{mask}}} \ge 8 L_{\mathrm{sum}}$, while $\Coeff(E)$ spans all monomial degrees up to $D^*$.

Two structural properties of $\RM(d^*, m)$ underpin our reductions in Section~\ref{sec:hardness}. On the radius-$d^*$ Hamming ball $\XXX_{\le d^*} \subseteq \FF_2^m$, the monomial evaluation matrix is unit upper-triangular, so $\XXX_{\le d^*}$ is an information set of $\RM(d^*, m)$ on which $(E(\vecx))_{\vecx \in \XXX_{\le d^*}}$ consists of mutually independent $\Ber(p)$ bits; this yields statistical injectivity of $\vecs \mapsto (\Coeff(\matU), \Coeff(Y))$ (Lemma~\ref{thm:triangular-lattice}) and a linear isomorphism between the low-degree component $\pi_{\le d^*}$ and standard binary LPN (Corollary~\ref{cor:low-deg-lpn}). In the evaluation view, dual Reed--Muller minimum distance $2^{d^* + 1}$ implies that up to $2^{d^* + 1} - 1$ adaptive evaluation queries per table are likewise distributed identically to standard LPN (Theorem~\ref{thm:eval-query}). At the full-table level, $\FF_2$-linearity of $\RM(D^*, m)$ lets us transform any worst-case $\SPRMLPN$ instance and linear query $\pair{\vecv}{\vecs}$ across all $c$ tables simultaneously via an invertible $2 \times 2$ codeword mix over $\FF_2$, feeding Goldreich--Levin list decoding~\cite{GL89} to obtain a worst-case search to average-case decision reduction with \emph{zero} $1/M(D^*, m)$ loss in advantage (Theorem~\ref{thm:search-to-decision}).

\subsection{Algebraic Cryptanalysis and Parameter Calibration}
\label{subsec:ov-alg}

Publishing all $M(D^*, m)$ ANF coefficients exposes the homogeneous degree-$D^*$ part $\pi_{D^*}(E) = \sum_{\nu=1}^{L_{\mathrm{sum}}} \alpha_{\nu,1} \wedge \cdots \wedge \alpha_{\nu, h_{\mathrm{mask}}}$ in the exterior algebra $\Lambda^*(\FF_2^m)$, where overlap terms drop below degree $D^*$ via $x_i^2 = x_i$. Against linear tests on $\pi_{D^*}$, conditioning on the first $h_{\mathrm{mask}} - 1$ exterior factors exposes a $\binom{2d^*}{d^*} \times \binom{2d^*}{d^*}$ unit-triangular system in the remaining factor, proving an unconditional bias upper bound $\bigl((h_{\mathrm{mask}} - 1)\, 2^{-\binom{2d^*}{d^*}}\bigr)^{L_{\mathrm{sum}}}$ for every non-zero top-degree linear functional (Theorem~\ref{thm:top-linear-bound}).

Non-linear exterior invariants, by contrast, yield polynomial-time attacks outside our parameter regime and dictate every parameter constraint in Section~\ref{sec:cryptanalysis}. When $d^* = 2r_0 + 1$ is odd, iterating the Leibniz rule shows that each factor contributes derivatives of order at most $r_0$, forcing the partial-derivative matrix $\matM_t(\pi_{D^*}(E))$ to be rank-deficient; projecting $\matM_t(\pi_{D^*}(Y))$ onto the common right kernel of $\{\matM_t(\pi_{D^*}(U_i))\}_{i=1}^n$ isolates a left-kernel vector of $\matM_t(\pi_{D^*}(E))$ and recovers $\vecs$ in polynomial time (Theorem~\ref{thm:flattening}(2)), so we restrict to \emph{even} $d^* \ge 4$. Even for even $d^*$, every decomposable exterior product is annihilated by characteristic-two divided powers $\gamma_u$ for $u \ge 2$~\cite{Cartan54,Roby65}, yielding $\gamma_{L_{\mathrm{sum}} + 1}(\pi_{D^*}(E)) = 0$ and noiseless degree-$(L_{\mathrm{sum}} + 1)$ equations in $\vecs$ that break bounded $L_{\mathrm{sum}} = O(1)$ in polynomial time, whereas realizing the radius-$L_{\mathrm{sum}}$ Hamming ball inside $\mathrm{supp}(\Coeff(\EEE_{\RM}))$ proves that no non-zero multilinear polynomial of degree at most $L_{\mathrm{sum}}$ vanishes identically on the noise coefficients (Theorem~\ref{thm:pfaffian-lpn}). Taking $L_{\mathrm{sum}} = \Theta(\log^3 n)$ and $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$ raises divided-power linearization to $2^{\Theta(L_{\mathrm{sum}}(\log n + D^*))}$, while product-codeword annihilators $\prod_{\nu=1}^{L_{\mathrm{sum}}}(1 + Q_{\nu,\tau_\nu})$ have degree $L_{\mathrm{sum}} d^*$ and require syzygy systems of dimension at least $2^{L_{\mathrm{sum}} d^*}$ (Proposition~\ref{prop:zero-slice}(3)), motivating our quasi-polynomial hardness exponent $\Lambda(n, d^*) = \min(L_{\mathrm{sum}} d^*, n / \log n)$ (Assumption~\ref{asm:prm}).

\subsection{Low-Degree Gate Polynomials and Index Encodings}
\label{subsec:ov-gates}

To keep the table degree $D^*$ small, Section~\ref{sec:construction} exploits two algebraic mechanisms in characteristic two. By Lucas's theorem, majority on $\ell = 2^r - 1$ bits coincides with the elementary symmetric polynomial $\sigma_{2^{r-1}}$ of constant degree $h_{\mathrm{maj}} = 2^{r-1}$ (Lemma~\ref{lem:lucas-maj}), so sampling $\ell = O(1)$ coordinates reduces the error rate at constant degree, and smaller arity $\ell' = 2 h' - 1$ ($h' = 2^{r'-1} \le h_{\mathrm{maj}}/2$) suffices on refreshed inputs to NAND. Evaluating degree-$(k-1)$ polynomials over $\FF_{2^a}$ produces $k$-wise independent coordinate indices $w_{t,j}(\vecrho) \in \FF_2^a$ from $\Theta(n)$ randomness bits $\vecrho$ while keeping every index bit $\FF_2$-linear in $\vecrho$ (Lemma~\ref{lem:vandermonde}). Even on a single input in $\matF^{\mathrm{ref}}$, and likewise when both inputs of $\matF^{\mathrm{xor}}$ share $w_{t,j}(\vecrho)$, repeated secret-dependent linear factors collapse via $x^2 = x$, with disjoint seed blocks certifying exact degree $h_{\mathrm{maj}} a + 1$ (Proposition~\ref{prop:xor-deg}). In two-input $\matF^{\mathrm{nand}}$, sharing the sampled indices $w_{t,j}(\vecrho)$ across both refreshed ciphertexts additionally saves a degree-$a$ factor on intersecting subsets by pigeonhole overlap (Lemma~\ref{lem:pigeonhole-deg}), yielding
\[
  \deg\bigl(F^{\mathrm{ref}}_{\matS,j}\bigr) \;=\; \deg\bigl(F^{\mathrm{xor}}_{\matS,j}\bigr) \;=\; h_{\mathrm{maj}} a + 1, \qquad
  \deg\bigl(F^{\mathrm{nand}}_{\matS_{\mathrm{mid}},j}\bigr) \;\le\; (2h' - 1) a + 2h'.
\]
Since $h_{\mathrm{maj}}, h' = O(1)$ and $h_{\mathrm{mask}} = \Theta(\log\log n)$ cancels in $D^* = h_{\mathrm{mask}} d^* = \Theta(\log n)$, binary index encoding yields $\log M(D^*, m) = \Theta(\log^2 n)$. Fix any constant $\delta \in (0, 1/4)$: any sampled-majority gate that succeeds with probability greater than $1/2$ on every ciphertext of error weight at most $\delta n$ requires degree $\Omega(\log n)$ when its random input is uniform on the full Boolean cube $\FF_2^{r_{\mathrm{rand}}}$ (Proposition~\ref{prop:maj-deg-lb}). In \SchemeLevelTwoB, we instead express each coordinate index via a pair of $\Theta(\sqrt{n})$-dimensional one-hot selector vectors sampled uniformly from a proper subset of that cube using $\Theta(n^{3/2})$ selector variables. Internal tables then have $\Theta(n^{3/2})$ variables in total while the entry table $\Kin$ also includes the $n_0 + n$ fresh ciphertext bits, lowering each coordinate indicator to degree $2$, the gate degree to $O(1)$, and $\log M$ at fixed $n$ (for $n_0 = n^{O(1)}$) from $\Theta(\log^2 n)$ to $\Theta(\log n \log\log n)$ (Proposition~\ref{prop:two-block}).

\subsection{Key Reuse, IND-CPA Security, and Circular Security}
\label{subsec:ov-sec}

All gates at level $\tau$ share the three tables of $\evk_\tau$, so the number of tables scales with depth $L$ whereas the number of table lookups scales with circuit size $|C|$, including pass-through wires after one $\Kin$ conversion per fresh input. When evaluation keys are reused across adaptively chosen valid ciphertexts, grouping $(2^{d^* + 1} - 1)$-tuples by distinct randomness points and applying Minkowski's inequality across coordinate subsets exploits the dual distance of $\RM(d^*, m)$ to union-bound the bad-randomness probability over at most $2^{d_{\mathsf{op}} n}$ valid internal inputs simultaneously for $d_{\mathsf{op}} \in \{2, 4\}$ (Theorem~\ref{thm:univ-closure}). For \indcpa security, walking backwards from $\matS_L$ down to $\matS_0$ replaces each level's key-switching tables by uniform polynomials under $c \le 2$ $\DPRMLPN$ while all higher-level tables using that level's key as an input key are already uniform, after which normal-form $\DLPN$ hybrids replace $\pk$ and the challenge ciphertext (Theorem~\ref{thm:ind-cpa}).

Without complexity leveraging, setting $n = \Theta(\csp \log \csp)$ yields our relaxed-efficiency regime with polynomial-time client operations and quasi-polynomial key generation and per-gate evaluation; under complexity leveraging, Corollary~\ref{cor:fhe-cpa}(b) sets $n = 2^{\Theta(\sqrt{\log \csp})}$ in \SchemeLevel or $n = 2^{\Theta(\log \csp / \log\log \csp)}$ in \SchemeLevelTwoB so that all algorithms run in strict polynomial time, trading smaller tables at fixed $n$ for asymptotically longer sub-polynomial ciphertexts at fixed $\csp$. Under circular / KDM security on the respective joint evaluation-key distribution (Assumption~\ref{def:circ-prm}(1) or~(2)), either alternating between two primary level keys with a constant number of tables (\SchemeFHE) or applying Gentry's bootstrapping over an $O(\log n)$-depth carry-save decryption circuit (\SchemeBoot, Proposition~\ref{prop:wallace-boot}) yields multi-hop FHE.

\section{Preliminaries}
\label{sec:prelim}

In this section, we fix notation, recall binary Reed--Muller codes and a modulo-$2$ identity for majority, describe $k$-wise independent coordinate sampling over $\FF_{2^a}$, and state standard definitions of binary learning parity with noise and homomorphic encryption.

\subsection{Notation}
\label{sec:notation}

We write $\csp$ for the security parameter and $\log$ for the base-$2$ logarithm. For integers $a \le b$, $[a, b] = \{a, \dots, b\}$ and $[n] = \{1, \dots, n\}$. For any finite set $S$, $\binom{S}{k}$ denotes the family of $k$-element subsets of $S$, $\Unif(S)$ denotes the uniform distribution over $S$, and $x \sample S$ (or $x \leftarrow \Unif(S)$) denotes sampling $x$ uniformly from $S$; for a distribution $\mathcal{D}$, $x \leftarrow \mathcal{D}$ denotes sampling $x$ from $\mathcal{D}$. Arithmetic is over $\FF_2 = \{0, 1\}$ unless stated otherwise.

Bold lowercase letters such as $\vecu, \vecv, \vece$ denote column vectors, while bold uppercase letters denote matrices such as $\matA, \matS$ or column vectors of polynomials such as $\matU, \matP$. For $\vecu \in \FF_2^n$, $u_i$ is its $i$-th entry, $\wt(\vecu)$ its Hamming weight, $\pair{\vecu}{\vecv} = \vecu^{\top}\vecv \bmod 2$, and for an index tuple $(w_1, \dots, w_\ell) \in [n]^\ell$ we write $\vecu[w_{\cdot}] = (u_{w_1}, \dots, u_{w_\ell}) \in \FF_2^\ell$. For $\matS \in \FF_2^{n_{\mathrm{in}} \times n}$, $\vecs_j$ denotes its $j$-th column, so $(\matS^{\top}\vecu)_j = \pair{\vecu}{\vecs_j}$. We write $\vecone_n$ and $\veczero_n$ for the $n$-dimensional all-ones and all-zeros vectors, $\vecone_J \in \FF_2^n$ for the indicator vector of $J \subseteq [n]$ with standard basis vectors $\vecone_{\{i\}}$, $\matI_n$ for the $n \times n$ identity matrix, and $\Ber(p)$ for the Bernoulli distribution with $\Pr[1] = p \in [0, 1/2]$.

\subsection{Binary Reed--Muller Codes and Modulo-Two Majority}
\label{subsec:prelim-rm}

Every Boolean function $f : \FF_2^m \to \FF_2$ admits a unique algebraic normal form (ANF) in the multilinear quotient ring $\BBB_m = \FF_2[x_1,\dots,x_m] / (x_1^2 - x_1, \dots, x_m^2 - x_m)$:
\[
  f(\vecx) \;=\; \sum_{I \subseteq [m]} c_I \vecx^I, \qquad \vecx^I \;=\; \prod_{i \in I} x_i, \quad c_I \in \FF_2,
\]
with algebraic degree $\deg(f) = \max\{|I| : c_I = 1\}$ for $f \neq 0$ (and $\deg(0) = -\infty$). For $0 \le D \le m$, the binary Reed--Muller code $\RM(D, m)$ consists of all $f \in \BBB_m$ with $\deg(f) \le D$, identified with their truth tables in $\FF_2^{2^m}$~\cite{MS77,ASY21}; for $D > m$, we set $\RM(D, m) = \BBB_m$ and $M(D, m) = 2^m$. For $0 \le D \le m$, $\RM(D, m)$ has block length $2^m$, dimension $M(D, m) = \sum_{j=0}^D \binom{m}{j}$, and minimum distance $2^{m-D}$, so every non-zero $f \in \RM(D, m)$ satisfies $\Pr_{\vecx \sample \FF_2^m}[f(\vecx) = 1] \ge 2^{-D}$. For $0 \le D < m$, the dual code is $\RM(D, m)^{\perp} = \RM(m - D - 1, m)$, of minimum distance $2^{D+1}$, so the evaluations of $Q \sample \RM(D, m)$ at any at most $2^{D+1} - 1$ distinct points are mutually independent uniform bits~\cite{MS77}. We represent a polynomial vector $\matP = (P_1, \dots, P_n)^{\top} \in \RM(D, m)^n$ by its ANF coefficient matrix, or \emph{coefficient table}, $\Coeff(\matP) = [\Coeff(P_1) \mid \dots \mid \Coeff(P_n)] \in \FF_2^{M(D, m) \times n}$, so $\Coeff(\matS^{\top}\matU) = \Coeff(\matU)\matS$, and evaluate $\matP(\vecx)$ in $O(n M(D, m))$ bit operations. We call $M(D, m)$ the \emph{size} of the table. For $g \in \BBB_m$ and $\AAA \subseteq [m]$, $g|_{\AAA} \in \BBB_{|\AAA|}$ denotes the restriction of $g$ obtained by setting $x_i = 0$ for all $i \notin \AAA$, and $\pi_D(g)$ denotes its homogeneous degree-$D$ part, identified with $\sum_{|I|=D} c_I e_I$ in the exterior degree-$D$ space $\Lambda^D(\FF_2^m)$ with basis elements $e_I = \bigwedge_{i \in I} e_i$ for $I \in \binom{[m]}{D}$.

For $\vecy \in \FF_2^k$ let $\Maj_k(\vecy) = \mathbf{1}\{\wt(\vecy) > k/2\}$, and let $\sigma_d(\vecy) = \sum_{A \subseteq [k],\, |A| = d} \prod_{t \in A} y_t$ denote the elementary symmetric polynomial of degree $d$.

\begin{lemma}[Majority as a Symmetric Polynomial]
\label{lem:lucas-maj}
\lean{lem\_lucas\_maj}
For any integer $r \ge 1$ with $\ell = 2^r - 1$ and $h_{\mathrm{maj}} = 2^{r-1}$, every $\vecy \in \FF_2^\ell$ satisfies $\Maj_\ell(\vecy) = \sigma_{h_{\mathrm{maj}}}(\vecy)$. In particular, $\deg(\Maj_\ell) = 2^{r-1}$.
\end{lemma}

\begin{proof}[\proofof{Lemma~\ref{lem:lucas-maj}}]
For $w = \wt(\vecy) < 2^r$ we have $\sigma_{2^{r-1}}(\vecy) = \binom{w}{2^{r-1}} \bmod 2$. By Lucas's theorem this equals bit $r - 1$ of the binary expansion of $w$, which is $1$ if and only if $w \ge 2^{r-1} = (\ell + 1)/2$.
\end{proof}

\subsection{Bounded-Independence Coordinate Sampling}
\label{subsec:prelim-hash}

We sample $k$-wise independent coordinates of $[n]$ using $O(n)$ random bits so that every bit of every sampled index is $\FF_2$-linear in the random bits. Let $n = 2^a$ with $a \ge 1$, fix an $\FF_2$-basis identifying $\FF_{2^a}$ with $\FF_2^a$, and enumerate $\FF_{2^a} = \{\theta_1, \dots, \theta_n\}$. For $k \ge 1$ and $\vecalpha = (\alpha_0, \dots, \alpha_{k-1}) \in (\FF_{2^a})^k \cong \FF_2^{k a}$, define
\begin{equation}
\label{eq:vandermonde}
  w_j(\vecalpha) \;=\; \sum_{\iota=0}^{k-1} \alpha_\iota \theta_j^\iota \;\in\; \FF_{2^a} \cong \FF_2^a \qquad \text{for each } j \in [n].
\end{equation}

\begin{lemma}[Linear Index Bits and $k$-Wise Independence]
\label{lem:vandermonde}
\lean{lem\_vandermonde}
For every $j \in [n]$ and bit position $\beta \in [a]$, the map $\vecalpha \mapsto w_{j,\beta}(\vecalpha)$ is a homogeneous linear form over $\FF_2^{k a}$. Hence, for every $\veci \in \FF_2^a$, the indicator $\Ind_{\veci}(w_j(\vecalpha)) = \prod_{\beta=1}^a (w_{j,\beta}(\vecalpha) + 1 + i_\beta)$ of the event $w_j(\vecalpha) = \veci$ has degree at most $a$ in $\vecalpha$. For $\vecalpha \sample \FF_2^{k a}$, the indices $(w_1(\vecalpha), \dots, w_n(\vecalpha))$ are uniform and $\min(k, n)$-wise independent.
\end{lemma}

\begin{proof}[\proofof{Lemma~\ref{lem:vandermonde}}]
In $\FF_{2^a}$, field addition coincides with bitwise XOR over $\FF_2^a$, and multiplication of each seed coefficient $\alpha_\iota \in \FF_{2^a}$ by the public constant $\theta_j^\iota \in \FF_{2^a}$ is an $\FF_2$-linear endomorphism of $\FF_2^a$ with zero constant term. Consequently, every bit coordinate $w_{j,\beta}(\vecalpha)$ in~\eqref{eq:vandermonde} for $\beta \in [a]$ is a homogeneous linear form of degree $1$ in the $k a$ binary variables of $\vecalpha$, implying $\deg(\Ind_{\veci}(w_j(\vecalpha))) \le a$. Finally, for any $k' = \min(k, n)$ distinct coordinates $j_1, \dots, j_{k'} \in [n]$, the $k' \times k$ Vandermonde matrix $(\theta_{j_u}^\iota)_{u \in [k'],\, 0 \le \iota < k}$ has full row rank $k'$ over $\FF_{2^a}$, so $(w_{j_1}(\vecalpha), \dots, w_{j_{k'}}(\vecalpha))$ is uniform over $(\FF_{2^a})^{k'}$ as $\vecalpha \sample \FF_2^{k a}$.
\end{proof}

\subsection{Learning Parity with Noise and Homomorphic Encryption}
\label{subsec:prelim-defs}

We recall search and decisional binary learning parity with noise~\cite{Alekhnovich03,ACPS09} and define public-key leveled and fully homomorphic encryption. Throughout, quantum algorithms may be uniform or non-uniform polynomial-size quantum circuit families with classical advice; our single-invocation reductions in Lemma~\ref{lem:column} and Theorem~\ref{thm:ind-cpa} also hold against a single copy of quantum advice.

\begin{definition}[Binary Learning Parity with Noise]
\label{def:lpn}
\lean{SLPN, DLPNReal, NormalFormDLPNReal, MultiColDLPNReal}
Let $n, N \ge 1$ be positive integers and let $p \in (0, 1/2)$ be a noise rate. Let $\vecs \in \FF_2^n$ be a secret vector. The \emph{search binary LPN problem} $\SLPN_{n, N, p}$ requires an adversary to recover $\vecs$ given $(\matA, \vecy) \in \FF_2^{N \times n} \times \FF_2^N$ where $\matA \leftarrow \Unif(\FF_2^{N \times n})$, $\vece \leftarrow \Ber(p)^N$, and $\vecy = \matA\vecs + \vece \bmod 2$.

The \emph{decisional binary LPN problem} $\DLPN_{n, N, p}$ requires an adversary to distinguish whether $(\matA, \vecy) \in \FF_2^{N \times n} \times \FF_2^N$ is drawn from the LPN distribution $(\matA, \matA\vecs + \vece \bmod 2)$ with independent $\matA \leftarrow \Unif(\FF_2^{N \times n})$, $\vecs \leftarrow \Unif(\FF_2^n)$, and $\vece \leftarrow \Ber(p)^N$, or from the uniform distribution $\Unif(\FF_2^{N \times n}) \times \Unif(\FF_2^N)$. In the \emph{normal-form} variant, $\vecs$ is drawn from $\Ber(p)^n$ instead of $\Unif(\FF_2^n)$~\cite{ACPS09}. In the \emph{$k$-column} variant ($k \ge 1$), $(\matA, \matY) \in \FF_2^{N \times n} \times \FF_2^{N \times k}$ is drawn either from $(\matA, \matA\matS + \matE \bmod 2)$ with independent $\matA \leftarrow \Unif(\FF_2^{N \times n})$, $\matS \leftarrow \Unif(\FF_2^{n \times k})$, and $\matE \leftarrow \Ber(p)^{N \times k}$, or from $\Unif(\FF_2^{N \times n}) \times \Unif(\FF_2^{N \times k})$.
\end{definition}

\begin{assumption}[Sub-Exponential Low-Noise Binary LPN]
\label{asm:lpn}
\leanvariant{SubexpLowNoiseLPNAssumption}
There exist constants $\epsilon_0 \in (0, 1/2]$ and $\eta_0 > 0$ such that for all integers $n_0 \ge 1$ and $N \le 3 n_0$ at noise rate $p_0 = 1/(4\sqrt{n_0})$, every quantum algorithm running in time $T$ solves $\DLPN_{n_0, N, p_0}$ with advantage at most $(T + 1) \cdot 2^{-\eta_0 n_0^{\epsilon_0}}$.
\end{assumption}

Assumption~\ref{asm:lpn} is the low-noise binary LPN assumption introduced for public-key encryption by Alekhnovich~\cite{Alekhnovich03} and studied in the sub-exponential regime by Yu and Steinberger~\cite{YS16} and Yu \etal~\cite{YZW19}. Because $n_0$ random samples are noise-free with probability $(1 - p_0)^{n_0} = 2^{-\Theta(\sqrt{n_0})}$, the exponent satisfies $\epsilon_0 \le 1/2$. At $\epsilon_0 = 1/2$, Grover search over low-weight subsets of $N \le 3 n_0$ samples bounds $\eta_0 \le (3 - \sqrt{6})/(4\ln 2) \approx 0.199$ (and $\le (2 - \sqrt{2})/(4\ln 2) \approx 0.211$ for $N \le 2 n_0 + o(n_0)$).

\begin{definition}[Leveled and Fully Homomorphic Encryption]
\label{def:lhe}
\leanvariant{LeveledHESpec, RelaxedLeveledHESpec, MultiHopFHESpec}
A public-key leveled homomorphic encryption scheme over $\FF_2$ consists of four algorithms $\KeyGen(\onesec, 1^L) \to (\pk, \evk, \sk)$, $\Enc(\pk, b) \to \ct$ for $b \in \FF_2$, $\Eval(\evk, C, \ct_1, \dots, \ct_\mu) \to \ct_C$, and $\Dec(\sk, \ct) \to \hat{b} \in \FF_2$, satisfying the following properties for every polynomial depth bound $L = L(\csp)$ and every polynomial circuit-size bound $S = S(\csp)$:
\begin{itemize}
  \item \emph{Correctness:} for all Boolean circuits $C : \FF_2^\mu \to \FF_2$ of depth at most $L(\csp)$ and size $|C| \le S(\csp)$ and all $\vecb = (b_1, \dots, b_\mu) \in \FF_2^\mu$, over $(\pk, \evk, \sk) \leftarrow \KeyGen(\onesec, 1^L)$, $\ct_\iota \leftarrow \Enc(\pk, b_\iota)$ for $\iota \in [\mu]$, and $\ct_C \leftarrow \Eval(\evk, C, \ct_1, \dots, \ct_\mu)$, both $\Pr[\Dec(\sk, \ct_1) \neq b_1]$ and $\Pr[\Dec(\sk, \ct_C) \neq C(\vecb)]$ are $\negl(\csp)$.
  \item \emph{Compactness:} there exists a fixed polynomial $p_{\mathrm{ct}}$, independent of $L$ and $S$, such that $|\ct_C| \le p_{\mathrm{ct}}(\csp)$ and $\Dec(\sk, \ct_C)$ runs in time at most $p_{\mathrm{ct}}(\csp)$.
  \item \emph{Efficiency:} $\KeyGen(\onesec, 1^L)$ runs in time $\poly(\csp, L)$, $\Enc(\pk, b)$ runs in time $\poly(\csp)$, and circuit evaluation $\Eval(\evk,\allowbreak C,\allowbreak \ct_1, \dots, \ct_\mu)$ runs in time $\poly(\csp, L, \mu, |C|)$.
  \item \emph{Security:} \indcpa security holds against every quantum adversary running in time $\poly(\csp)$ given $(\pk, \evk)$.
\end{itemize}
A \emph{fully homomorphic encryption} (FHE) scheme omits $1^L$ from $\KeyGen(\onesec) \to (\pk, \evk, \sk)$ and evaluates Boolean circuits $C$ of every polynomial size and depth; it is \emph{multi-hop} if outputs of $\Eval$ may be fed back into subsequent $\Eval$ calls across unbounded cumulative depth.
\end{definition}

When $n$ is chosen polynomial in $\csp$ without complexity leveraging (Corollary~\ref{cor:fhe-cpa}(a)), we refer to the resulting guarantee as \emph{relaxed-efficiency} leveled homomorphic encryption: it retains the correctness and compactness properties of Definition~\ref{def:lhe} with $|\pk|$, $\Enc$, $|\ct_C|$, and $\Dec$ running in time $\poly(\csp)$, while replacing polynomial-time server efficiency by quasi-polynomial $\KeyGen$ running in time $(L + 1) \cdot 2^{\Theta(\log^2 \csp)}$ or $(L + 1) \cdot 2^{\Theta(\log \csp \log\log \csp)}$ and per-gate $\Eval$ at level $\tau$ running in time $2^{\Theta(\log^2 \csp)}$ or $2^{\Theta(\log \csp \log\log \csp)}$, and requiring \indcpa security against quantum adversaries running in time $\poly(\csp, |\evk|)$.

\section{Hardness of Product Reed--Muller LPN}
\label{sec:hardness}

In this section, we formalize the search and decisional Product Reed--Muller LPN problems and state our quasi-polynomial hardness assumption in Section~\ref{subsec:prm-def}. Section~\ref{subsec:prm-s2d} proves statistical injectivity on the radius-$d^*$ Hamming ball, establishes a worst-case search to average-case decision reduction without sample-size loss, and reduces multi-column instances to a single secret column. Section~\ref{subsec:prm-lpn} proves that bounded evaluation queries and low-degree polynomial components reduce unconditionally to standard binary LPN.

\subsection{Problem Formalization and Hardness Assumption}
\label{subsec:prm-def}

We define the structured product Reed--Muller noise distribution and formalize both the search and decisional learning problems in the coefficient basis of $\RM(D^*, m)$.

\begin{definition}[Product Reed--Muller LPN]
\label{def:prm}
\lean{ERM, erm\_marginal\_ber, SPRMLPN, DPRMLPNReal}
Let $n, k, c, d^*, L_{\mathrm{sum}} \ge 1$ and $h_{\mathrm{mask}} \ge 2$ be integers, set $D^* := h_{\mathrm{mask}} d^*$, and let $\vecm = (m_1, \dots, m_c)$ be integers satisfying $m_\iota \ge D^*$ for all $\iota \in [c]$.
\begin{enumerate}
  \item \emph{Noise distribution:} For $m \ge D^*$, the product Reed--Muller noise distribution $\EEE_{\RM}(d^*,\allowbreak m,\allowbreak h_{\mathrm{mask}},\allowbreak L_{\mathrm{sum}})$ samples $h_{\mathrm{mask}} L_{\mathrm{sum}}$ independent codewords $Q_{\nu,\tau} \leftarrow \Unif(\RM(d^*, m))$ for $\nu \in [L_{\mathrm{sum}}]$ and $\tau \in [h_{\mathrm{mask}}]$, and outputs $E(\vecx) = \sum_{\nu=1}^{L_{\mathrm{sum}}} \prod_{\tau=1}^{h_{\mathrm{mask}}} Q_{\nu,\tau}(\vecx) \in \RM(D^*, m)$, whose marginal evaluation $E(\vecx)$ at every point $\vecx \in \FF_2^m$ is distributed as $\Ber(p)$ with
  \begin{equation}
  \label{eq:marginal-p}
    p \;=\; p(h_{\mathrm{mask}}, L_{\mathrm{sum}}) \;=\; \frac{1 - \bigl(1 - 2^{1 - h_{\mathrm{mask}}}\bigr)^{L_{\mathrm{sum}}}}{2}.
  \end{equation}
  \item \emph{Search problem:} For a secret vector $\vecs \in \FF_2^n$, the \emph{search Product Reed--Muller LPN problem} $\SPRMLPN_{n, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$ requires an adversary to recover $\vecs$ given $(\Coeff(\matU_\iota), \Coeff(Y_\iota))_{\iota \in [c]}$, where $\matU_\iota \leftarrow \Unif(\RM(D^*, m_\iota)^n)$, $E_\iota \leftarrow \EEE_{\RM}(d^*, m_\iota, h_{\mathrm{mask}}, L_{\mathrm{sum}})$, and $Y_\iota = \matU_\iota^{\top}\vecs + E_\iota \bmod 2$ are sampled independently across $\iota \in [c]$.
  \item \emph{Decisional problem:} Set $M_\iota := M(D^*, m_\iota)$. The \emph{decisional Product Reed--Muller LPN problem} $\DPRMLPN_{n,\allowbreak k,\allowbreak \vecm,\allowbreak d^*,\allowbreak h_{\mathrm{mask}},\allowbreak L_{\mathrm{sum}}}$ requires an adversary to distinguish whether $c$ matrix pairs $(\Coeff(\matU_\iota),\allowbreak \Coeff(\matY_\iota))_{\iota \in [c]}$ in $\prod_{\iota=1}^c (\FF_2^{M_\iota \times n} \times \FF_2^{M_\iota \times k})$ are drawn from the real distribution
  \[
    \matU_\iota \leftarrow \Unif\bigl(\RM(D^*, m_\iota)^n\bigr), \qquad
    \Coeff(\matY_\iota) \;=\; \Coeff(\matU_\iota)\matS' + \Coeff(\matE_\iota) \bmod 2,
  \]
  where $\matS' \leftarrow \Unif(\FF_2^{n \times k})$ and $\matE_\iota \leftarrow \EEE_{\RM}(d^*, m_\iota, h_{\mathrm{mask}}, L_{\mathrm{sum}})^k$ are independent, or from the uniform distribution $\prod_{\iota=1}^c \bigl(\Unif(\FF_2^{M_\iota \times n}) \times \Unif(\FF_2^{M_\iota \times k})\bigr)$, equivalently $\matY_\iota = \matR_\iota \leftarrow \Unif(\RM(D^*, m_\iota)^k)$. When $k = n$, we abbreviate $\DPRMLPN_{n, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}} := \DPRMLPN_{n, n, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$.
\end{enumerate}
\end{definition}

To verify~\eqref{eq:marginal-p}, note that at any fixed $\vecx \in \FF_2^m$, the summands $X_\nu := \prod_{\tau=1}^{h_{\mathrm{mask}}} Q_{\nu,\tau}(\vecx)$ for $\nu \in [L_{\mathrm{sum}}]$ are independent $\Ber(2^{-h_{\mathrm{mask}}})$ random variables with $\EE[(-1)^{X_\nu}] = 1 - 2^{1 - h_{\mathrm{mask}}}$, so independence gives $\EE[(-1)^{E(\vecx)}] = (1 - 2^{1 - h_{\mathrm{mask}}})^{L_{\mathrm{sum}}}$ and hence $\Pr[E(\vecx) = 1] = \frac{1}{2}\bigl(1 - (1 - 2^{1 - h_{\mathrm{mask}}})^{L_{\mathrm{sum}}}\bigr)$.

Three features of Definition~\ref{def:prm} deserve comment. We require $h_{\mathrm{mask}} \ge 2$ and $\deg(\matU_\iota) = D^* = h_{\mathrm{mask}} d^*$ because at $h_{\mathrm{mask}} = 1$ the marginal error rate is $p = 1/2$, whereas if $\deg(\matE_\iota) < \deg(\matU_\iota)$ the top-degree coefficients of $\matY_\iota$ form a noiseless linear system in $\matS'$ (Theorem~\ref{thm:flattening}(1)). Moreover, we restrict to \emph{even} factor degrees $d^* \ge 4$ because odd $d^*$ is broken in polynomial time by a partial-derivative right-kernel attack (Theorem~\ref{thm:flattening}(2)), while $d^* = 2$ is excluded because quadratic forms carry alternating-matrix rank invariants. Finally, taking growing summand count $L_{\mathrm{sum}} = \Theta(\log^3 n)$ with $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$ keeps $p(h_{\mathrm{mask}}, L_{\mathrm{sum}}) \in (0.058, 0.125] \subset (0, 1/4)$ bounded away from $0$ and $1/2$ while defeating polynomial-time divided-power distinguishing at bounded $L_{\mathrm{sum}}$ (Theorem~\ref{thm:pfaffian-lpn}).

\begin{assumption}[Quasi-Polynomial Decisional PRM-LPN]
\label{asm:prm}
\leanvariant{QuasiPolyPRMLPNAssumption}
Let $n = 2^a$, $L_{\mathrm{sum}} = \ceil{a^3 / 4}$, and $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$, and set $\Lambda(n, d^*) := \min(L_{\mathrm{sum}}\, d^*,\; n / \log n)$.
For every constant $C_m \ge 1$, there exist constants $\eta > 0$ and $n_{\min} \ge 1$ such that for all $n \ge n_{\min}$, every even integer $d^*$ with $4 \le d^* \le a$, every $c \in \{1, 2\}$, and every $\vecm = (m_1, \dots, m_c)$ with $n + D^* \le m_\iota \le n^{C_m}$, every quantum algorithm running in time $T$ solves $\DPRMLPN_{n, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$ with advantage at most $(T + 1) \cdot 2^{-\eta \Lambda(n, d^*)}$.
\end{assumption}

In Assumption~\ref{asm:prm}, $n / \log n$ matches the exponent of BKW-type algorithms~\cite{BKW03} on $n$-dimensional LPN at constant noise rate $p$, while $L_{\mathrm{sum}} d^*$ matches the degree bound $D_{\mathrm{ann}} = L_{\mathrm{sum}} d^*$ of product-codeword annihilators of $E$ and the syzygy lower bound of Proposition~\ref{prop:zero-slice}(3). For $4 \le a \le 16$ and every $4 \le d^* \le a$, the minimum in $\Lambda(n, d^*)$ equals $n / \log n$, whereas for $17 \le a \le 19$ the active branch depends on $d^*$ and for all $a \ge 20$ and every $4 \le d^* \le a$ we have $L_{\mathrm{sum}} d^* \le \ceil{a^3/4}\, a < 2^a / a = n / \log n$. Asymptotically, $\Lambda(n, d^*) = L_{\mathrm{sum}} d^* = O(\log^4 n)$ therefore posits quasi-polynomial hardness $2^{\Omega(\mathrm{polylog}\,n)}$ in $n$, matching the $2^{\Theta(\log^4 n)}$ algebraic attacks of Section~\ref{sec:cryptanalysis}. Because we know of no reduction from standard LPN to $\DPRMLPN$ when all $M(D^*, m_\iota)$ coefficients are public, Assumption~\ref{asm:prm} is a new assumption, and its complexity-leveraging margin in Corollary~\ref{cor:fhe-cpa}(b) relies on the linear scaling of $\Lambda(n, d^*)$ in $L_{\mathrm{sum}}$.

\subsection{Statistical Injectivity and Search-to-Decision Reduction}
\label{subsec:prm-s2d}

Following the statistical-injectivity and Goldreich--Levin paradigm~\cite{GL89} used for learning with rounding~\cite{BGMRR16} and learning with alternating moduli~\cite{CJL26}, we first prove that evaluations on the radius-$d^*$ Hamming ball form an information set of $\RM(d^*, m)$ that uniquely determines the secret with overwhelming probability, and then establish an exact $2 \times 2$ code-rerandomization reduction from worst-case search $\SPRMLPN$ to average-case decisional $\DPRMLPN$.

\begin{lemma}[Hamming-Ball Information Sets and Statistical Injectivity]
\label{thm:triangular-lattice}
\lean{lem\_triangular\_lattice}
For $1 \le d^* \le m_{\mathrm{sub}} \le m$, identify $\FF_2^{m_{\mathrm{sub}}}$ with the subspace $\{\veczero_{m - m_{\mathrm{sub}}}\} \times \FF_2^{m_{\mathrm{sub}}} \subseteq \FF_2^m$, let $\XXX_{\le d^*} = \{\vecone_J \in \FF_2^{m_{\mathrm{sub}}} : |J| \le d^*\}$ be the Hamming ball of radius $d^*$ and size $M_{d^*} = M(d^*, m_{\mathrm{sub}})$, and let $\matG_{\XXX_{\le d^*}} \in \FF_2^{M_{d^*} \times M_{d^*}}$ have entries $(\matG_{\XXX_{\le d^*}})_{I, J} = (\vecone_J)^I$ with rows and columns ordered by $(|I|, \mathrm{lex}(I))$. Then:
\begin{enumerate}
  \item The matrix $\matG_{\XXX_{\le d^*}}$ is upper-triangular with unit diagonal, so $\XXX_{\le d^*}$ is an information set of $\RM(d^*, m_{\mathrm{sub}})$~\cite{MS77}.
  \item For $E \leftarrow \EEE_{\RM}(d^*, m, h_{\mathrm{mask}}, L_{\mathrm{sum}})$, the values $(E(\veczero, \vecrho))_{\vecrho \in \XXX_{\le d^*}}$ are $M_{d^*}$ mutually independent $\Ber(p)$ bits.
  \item Fix any secret $\vecs \in \FF_2^n$. For $\matU \leftarrow \Unif(\RM(D^*, m)^n)$, $E \leftarrow \EEE_{\RM}(d^*, m, h_{\mathrm{mask}}, L_{\mathrm{sum}})$, and $Y = \matU^{\top}\vecs + E \bmod 2$ with $D^* \ge d^*$, write $w_{\SSS}(\vecs') := \wt\bigl((Y(\veczero, \vecrho) + \pair{\matU(\veczero, \vecrho)}{\vecs'})_{\vecrho \in \SSS}\bigr)$ for any $\SSS \subseteq \XXX_{\le d^*}$ of size $N_{\mathrm{chk}} = |\SSS|$. Then
  \[
    \Pr_{\matU, E}\Bigl[w_{\SSS}(\vecs) \ge \tfrac{1 + 2p}{4} N_{\mathrm{chk}} \;\lor\; \exists \vecs' \in \FF_2^n \setminus \{\vecs\} : w_{\SSS}(\vecs') \le \tfrac{1 + 2p}{4} N_{\mathrm{chk}}\Bigr]
    \;\le\; 2^n e^{-(1 - 2p)^2 N_{\mathrm{chk}} / 8}.
  \]
  In particular, the map $\vecs \mapsto (\Coeff(\matU), \Coeff(Y))$ is statistically injective whenever $p \in (0, 1/2)$ is bounded away from $1/2$ and $M_{d^*} = \omega(n)$.
\end{enumerate}
\end{lemma}

\begin{proof}[\proofof{Lemma~\ref{thm:triangular-lattice}}]
For $I, J \subseteq [m_{\mathrm{sub}}]$, $(\vecone_J)^I = \mathbf{1}\{I \subseteq J\}$ gives $(\matG_{\XXX_{\le d^*}})_{I, I} = 1$ and $(\matG_{\XXX_{\le d^*}})_{I, J} = 0$ whenever $I$ strictly follows $J$ in $(|I|, \mathrm{lex}(I))$, proving Item~1. Bijectivity of $\matG_{\XXX_{\le d^*}}^{\top}$ on $\FF_2^{M_{d^*}}$ implies that $(Q(\veczero, \vecrho))_{\vecrho \in \XXX_{\le d^*}}$ is uniform over $\FF_2^{M_{d^*}}$ for every $Q \sample \RM(d^*, m)$, so the coordinatewise products and sums defining $(E(\veczero, \vecrho))_{\vecrho \in \XXX_{\le d^*}}$ are mutually independent $\Ber(p)$ bits, proving Item~2. For Item~3, let $\vece = (E(\veczero, \vecrho))_{\vecrho \in \SSS} \sim \Ber(p)^{N_{\mathrm{chk}}}$. By Hoeffding's inequality, $\Pr[\wt(\vece) \ge \frac{1 + 2p}{4} N_{\mathrm{chk}}] \le e^{-2((1 - 2p)/4)^2 N_{\mathrm{chk}}} = e^{-(1 - 2p)^2 N_{\mathrm{chk}} / 8}$. Conditioned on fixed $E$, since $D^* \ge d^*$ and evaluation on $\XXX_{\le d^*}$ surjects $\RM(D^*, m)$ onto $\FF_2^{M_{d^*}}$, for each $\vecs' \neq \vecs$ the vector $(\matU(\veczero, \vecrho)^{\top}(\vecs + \vecs') + E(\veczero, \vecrho))_{\vecrho \in \SSS}$ is uniform over $\FF_2^{N_{\mathrm{chk}}}$, having weight at most $\frac{1 + 2p}{4} N_{\mathrm{chk}}$ with probability at most $e^{-(1 - 2p)^2 N_{\mathrm{chk}} / 8}$ by Hoeffding's inequality. A union bound over $\vece$ and the $2^n - 1$ vectors $\vecs' \neq \vecs$ yields at most $2^n e^{-(1 - 2p)^2 N_{\mathrm{chk}} / 8}$.
\end{proof}

Unlike sample-by-sample hybrid predictors~\cite{BGMRR16,CJL26}, which lose a factor of the sample count $M$ in prediction advantage, $\RM(D^*, m_\iota)$ is an $\FF_2$-linear code, allowing us to embed any linear predicate $\pair{\vecv}{\vecs}$ across all $c$ tables simultaneously with \emph{zero} $1/M$ loss.

\begin{theorem}[Worst-Case Search to Average-Case Decision Reduction for PRM-LPN]
\label{thm:search-to-decision}
\leanpartial{thm\_search\_to\_decision}
Let $n \ge 2$, $c, d^*, L_{\mathrm{sum}} \ge 1$, $h_{\mathrm{mask}} \ge 2$, and $\vecm = (m_1, \dots, m_c)$ with $m_\iota \ge D^* = h_{\mathrm{mask}} d^*$, and set $M = \max_{\iota \in [c]} M(D^*, m_\iota)$ and $p = p(h_{\mathrm{mask}}, L_{\mathrm{sum}})$. Suppose $M(d^*, m_1) \ge \frac{16}{(1 - 2p)^2} n$, and suppose there exists a quantum (or classical) algorithm $\mathsf{Dist}$ running in time $T$ that solves average-case single-column $\DPRMLPN_{n, 1, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$ with advantage $\varepsilon \in (0, 1]$. Then there exists a quantum (or classical) algorithm $\mathsf{Learn}$ running in time $O\bigl(\frac{n^2}{\varepsilon^2}(T + \poly(c, n, M))\bigr)$ such that for \emph{every} fixed worst-case secret $\vecs \in \FF_2^n$, given a single instance $(\Coeff(\matU_\iota), \Coeff(Y_\iota))_{\iota \in [c]}$ of $\SPRMLPN_{n, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$ with secret $\vecs$,
\[
  \Pr_{\matU_\iota, E_\iota, \mathsf{Learn}}\Bigl[\mathsf{Learn}\bigl((\Coeff(\matU_\iota), \Coeff(Y_\iota))_{\iota \in [c]}\bigr) = \vecs\Bigr]
  \;\ge\; \frac{3}{8}\,\varepsilon \;-\; 2^{-n}.
\]
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:search-to-decision}}]
\emph{Predictor construction.}
Write $\Delta_{\mathsf{Dist}} = \Pr[\mathsf{Dist}(\text{Real}) = 1] - \Pr[\mathsf{Dist}(\text{Unif}) = 1]$, so $|\Delta_{\mathsf{Dist}}| \ge \varepsilon$. For $\sigma \in \{0, 1\}$, define $\mathsf{Dist}_\sigma(\cdot) = \sigma \oplus \mathsf{Dist}(\cdot)$, so at least one $\sigma \in \{0, 1\}$ satisfies $\Delta_{\mathsf{Dist}_\sigma} \ge \varepsilon$. Given an instance $\mathcal{I} = (\Coeff(\matU_\iota), \Coeff(Y_\iota))_{\iota \in [c]}$ with arbitrary fixed secret $\vecs \in \FF_2^n$ and a query $\vecv \in \FF_2^n$, define $\mathsf{Pred}_\sigma(\mathcal{I}, \vecv)$ as follows. If $\vecv = \veczero_n$, output $0$. Otherwise, pick $j^* \in [n]$ with $v_{j^*} = 1$, and let $\matT_{\vecv} \in \mathrm{GL}_n(\FF_2)$ be the sparse elementary matrix obtained from $\matI_n$ by swapping rows $1$ and $j^*$ and setting row $1$ to $\vecv^{\top}$. Sample $b \sample \FF_2$, $\vecr \sample \FF_2^n$, and independent codewords $R'_\iota \sample \RM(D^*, m_\iota)$ for $\iota \in [c]$, compute $\widetilde{\matU}_\iota = (\matT_{\vecv}^{-1})^{\top}\matU_\iota$, $\matU'_\iota = \widetilde{\matU}_\iota + R'_\iota \vecone_{\{1\}}$, and $Y'_\iota = Y_\iota + b R'_\iota + (\matU'_\iota)^{\top}\vecr \bmod 2$ in $O(c n M + n^3)$ bit operations, run $d \leftarrow \mathsf{Dist}_\sigma(\mathcal{I}')$ on $\mathcal{I}' := (\Coeff(\matU'_\iota),\allowbreak \Coeff(Y'_\iota))_{\iota \in [c]}$, and output $b \oplus 1 \oplus d$.

\emph{Exactness of the $2 \times 2$ codeword mix.}
Fix $\sigma \in \{0, 1\}$ with $\Delta_{\mathsf{Dist}_\sigma} \ge \varepsilon$ and any $\vecv \in \FF_2^n \setminus \{\veczero_n\}$. Over random $(\matU_\iota, E_\iota)$ and predictor randomness $(b, \vecr, R'_\iota)$, invertibility of $\matT_{\vecv}$ makes $\widetilde{\matU}_\iota$ uniform over $\RM(D^*, m_\iota)^n$ and independent of $(E_\iota, b, \vecr, R'_\iota)$, with $Y_\iota = \widetilde{\matU}_\iota^{\top}(\matT_{\vecv}\vecs) + E_\iota$ and $z := (\matT_{\vecv}\vecs)_1 = \pair{\vecv}{\vecs}$. Write $Y''_\iota = Y_\iota + b R'_\iota$ and $\mathrm{rest}_\iota = \sum_{j=2}^n (\matT_{\vecv}\vecs)_j \widetilde{U}_{\iota,j} + E_\iota$, so
\[
  \begin{pmatrix} U'_{\iota, 1} \\ Y''_\iota - \mathrm{rest}_\iota \end{pmatrix}
  \;=\;
  \begin{pmatrix} 1 & 1 \\ z & b \end{pmatrix}
  \begin{pmatrix} \widetilde{U}_{\iota, 1} \\ R'_\iota \end{pmatrix} \pmod 2.
\]
Conditioned on $b = z$, $U'_{\iota, 1}$ is uniform and independent of $(\widetilde{U}_{\iota, j \ge 2}, E_\iota, \vecr)$, and $Y'_\iota = (\matU'_\iota)^{\top}(\matT_{\vecv}\vecs + \vecr) + E_\iota$ has uniform secret $\matT_{\vecv}\vecs + \vecr \sample \FF_2^n$, matching real average-case $\DPRMLPN_{n, 1}$ identically. Conditioned on $b = 1 \oplus z$, the $2 \times 2$ matrix above has determinant $1 \in \FF_2$ and maps $(\widetilde{U}_{\iota, 1}, R'_\iota) \sample \RM(D^*, m_\iota)^2$ bijectively onto $\RM(D^*, m_\iota)^2$, so $(\matU'_\iota, Y'_\iota)$ is uniform over $\RM(D^*, m_\iota)^{n+1}$. Thus $\Pr[\mathsf{Pred}_\sigma(\mathcal{I}, \vecv) = \pair{\vecv}{\vecs}] \ge \frac{1}{2} + \frac{\varepsilon}{2}$ for every $\vecv \in \FF_2^n$.

\emph{List decoding and verification.}
If $\frac{3}{8}\varepsilon \le 2^{-n}$, outputting $\veczero_n$ suffices; assume henceforth that $\frac{3}{8}\varepsilon > 2^{-n}$, so $\log(n / \varepsilon) = O(n)$. By Fubini's theorem, $\mathrm{acc}(\mathcal{I}) := \Pr_{\vecv, b, \vecr, R'}[\mathsf{Pred}_\sigma(\mathcal{I}, \vecv) = \pair{\vecv}{\vecs}]$ satisfies $\EE_{\mathcal{I}}[\mathrm{acc}(\mathcal{I})] \ge \frac{1}{2} + \frac{\varepsilon}{2}$, so Markov's inequality on $1 - \mathrm{acc}(\mathcal{I})$ yields $\Pr_{\mathcal{I}}[\mathrm{acc}(\mathcal{I}) \ge \frac{1}{2} + \frac{\varepsilon}{4}] > \frac{\varepsilon}{2}$. Running pairwise-independent Goldreich--Levin list decoding~\cite{GL89} on $\mathsf{Pred}_0(\mathcal{I}, \cdot)$ and $\mathsf{Pred}_1(\mathcal{I}, \cdot)$ makes $O(n^2 / \varepsilon^2)$ predictor calls, performs $O\bigl(\frac{n^2}{\varepsilon^2}\log(n / \varepsilon)\bigr) = O(n^3 / \varepsilon^2)$ bit operations of Walsh--Hadamard post-processing, and produces a combined list $\mathcal{L} \subseteq \FF_2^n$ of size $O(n / \varepsilon^2)$ containing $\vecs$ with probability at least $\frac{3}{4} \cdot \frac{\varepsilon}{2} = \frac{3}{8}\varepsilon$. Fixing $\SSS \subseteq \XXX_{\le d^*} \subseteq \FF_2^{m_1}$ of size $N_{\mathrm{chk}} = \ceil{\frac{16}{(1 - 2p)^2} n} \le M(d^*, m_1) \le M$, $\mathsf{Learn}$ evaluates $(\matU_1, Y_1)$ on $\SSS$ once in $O(N_{\mathrm{chk}} n M)$ bit operations, tests $w_{\SSS}(\vecs') < \frac{1 + 2p}{4} N_{\mathrm{chk}}$ across all $\vecs' \in \mathcal{L}$ in $O(|\mathcal{L}| N_{\mathrm{chk}} n) = O\bigl(\frac{n^2}{\varepsilon^2} M\bigr)$ bit operations, and outputs the first matching $\vecs' \in \mathcal{L}$, failing statistical injectivity with probability at most $2^n e^{-2n} < 2^{-n}$ by Lemma~\ref{thm:triangular-lattice}(3).
\end{proof}

Next, a standard column hybrid reduces $k$-column decisional $\DPRMLPN$ to the single-column problem $\DPRMLPN_{n, 1}$; combined with Theorem~\ref{thm:search-to-decision}, this shows that breaking $\DPRMLPN$ with $k = n$ columns is at least as hard as solving worst-case single-column search $\SPRMLPN$.

\begin{lemma}[Multi-Column to Single-Column Reduction]
\label{lem:column}
\leanpartial{lem\_column}
Let $M = \max_{\iota \in [c]} M(D^*, m_\iota)$. If a quantum (or classical) algorithm running in time $T$ solves $\DPRMLPN_{n, k, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$ with advantage $\varepsilon$, then an algorithm running in time $T + \poly(c, n, k, L_{\mathrm{sum}}, M)$ solves $\DPRMLPN_{n, 1, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$ with advantage $\varepsilon / k$.
\end{lemma}

\begin{proof}[\proofof{Lemma~\ref{lem:column}}]
For $i \in [0, k]$, let $H_i$ be the distribution whose first $i$ columns are real and whose remaining $k - i$ columns are uniform, so $H_k$ is real and $H_0$ is uniform. Given a single-column challenge $(\Coeff(\matU_\iota), \Coeff(Y_\iota))_{\iota \in [c]}$, sample $i \sample [k]$. For each $j < i$, sample $\vecs'_j \sample \FF_2^n$ and $E_{\iota,j} \leftarrow \EEE_{\RM}(d^*, m_\iota, h_{\mathrm{mask}}, L_{\mathrm{sum}})$ and set column $j$ to $\Coeff(\matU_\iota)\vecs'_j + \Coeff(E_{\iota,j}) \bmod 2$. Set column $i$ to $\Coeff(Y_\iota)$, and for each $j > i$ sample $R_{\iota,j} \sample \RM(D^*, m_\iota)$ and set column $j$ to $\Coeff(R_{\iota,j})$. A real challenge produces $H_i$ and a uniform challenge produces $H_{i-1}$, preserving advantage $\varepsilon / k$ by telescoping. Sampling each $E_{\iota,j}$ multiplies $h_{\mathrm{mask}} \le D^* \le M$ polynomials of size at most $M$ across $L_{\mathrm{sum}}$ summands in $O(L_{\mathrm{sum}} h_{\mathrm{mask}} M^2) = \poly(L_{\mathrm{sum}}, M)$ bit operations.
\end{proof}

\subsection{Equivalence to Standard LPN in Restricted Models}
\label{subsec:prm-lpn}

We conclude this section by showing that any adversary interacting with $\DPRMLPN$ either through bounded evaluation queries or through the low-degree polynomial component $\pi_{\le d^*}$ sees a distribution information-theoretically equivalent to standard binary LPN.

\begin{theorem}[Bounded Evaluation Queries Reduce to Standard LPN]
\label{thm:eval-query}
\leanvariant{thm\_eval\_query, thm\_eval\_query\_rand}
Let $T_{\mathrm{ev}} = 2^{d^* + 1} - 1$ under Definition~\ref{def:prm} with $D^* < \min_\iota m_\iota$. Consider any adaptive adversary, possibly with unbounded internal computation, that instead of receiving ANF coefficients makes up to $T_{\mathrm{ev}}$ classical queries per table $\iota \in [c]$ to an evaluation oracle $(\iota, \vecx) \mapsto (\matU_\iota(\vecx), \matY_\iota(\vecx))$ at distinct points $\vecx \in \FF_2^{m_\iota}$. In the real distribution, its view is identically distributed to interacting with an oracle that samples $\matS' \leftarrow \Unif(\FF_2^{n \times k})$ once and answers each new distinct query with an independent sample $(\veca_t, (\matS')^{\top}\veca_t + \vece_t \bmod 2)$ where $\veca_t \leftarrow \Unif(\FF_2^n)$ and $\vece_t \leftarrow \Ber(p)^k$, caching repeated queries, and in the uniform distribution to an oracle answering each new distinct query with $(\veca_t, \vecr_t) \leftarrow \Unif(\FF_2^n \times \FF_2^k)$. In particular, any such adversary is perfectly simulated from $c\,T_{\mathrm{ev}}$ samples of $k$-column $\DLPN_{n, c T_{\mathrm{ev}}, p}$.
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:eval-query}}]
Condition on the shared secret $\matS' \in \FF_2^{n \times k}$ and fix the adversary's initial quantum state (or random tape). Fix any $T' \le T_{\mathrm{ev}}$ distinct points $\vecx_1, \dots, \vecx_{T'} \in \FF_2^{m_\iota}$ of table $\iota$. Because $T' \le 2^{d^* + 1} - 1 \le 2^{D^* + 1} - 1$ and the dual codes $\RM(d^*, m_\iota)^{\perp}$ and $\RM(D^*, m_\iota)^{\perp}$ have minimum distance at least $2^{d^* + 1}$, the vectors $\matU_\iota(\vecx_1), \dots, \matU_\iota(\vecx_{T'})$ are mutually independent and uniform over $\FF_2^n$, and for every factor $Q_{\nu,\tau} \sample \RM(d^*, m_\iota)$ the evaluations $Q_{\nu,\tau}(\vecx_1), \dots, Q_{\nu,\tau}(\vecx_{T'})$ are independent $\Ber(1/2)$ bits. Hence $\matE_\iota(\vecx_1), \dots, \matE_\iota(\vecx_{T'})$ are mutually independent $\Ber(p)^k$ vectors, independent of $\matU_\iota$ and across tables $\iota \in [c]$. Proceeding by induction over distinct classical queries $q \le c\,T_{\mathrm{ev}}$ with at most $T_{\mathrm{ev}}$ queries to each table $\iota \in [c]$, conditioned on $\matS'$, the first $q - 1$ query-answer pairs, and the adversary's internal state and $q$-th distinct classical query point $(\iota_q, \vecx_q)$, the $q$-th oracle answer $(\matU_{\iota_q}(\vecx_q), \matY_{\iota_q}(\vecx_q))$ is distributed identically to a fresh draw $(\veca_q, (\matS')^{\top}\veca_q + \vece_q)$ with $\veca_q \sample \FF_2^n$ and $\vece_q \leftarrow \Ber(p)^k$. Averaging over $\matS' \leftarrow \Unif(\FF_2^{n \times k})$ completes the real case, and the uniform case is identical with $\matR_\iota$ in place of $\matY_\iota$.
\end{proof}

\begin{corollary}[Isomorphism of the Low-Degree Component to Standard LPN]
\label{cor:low-deg-lpn}
\lean{cor\_low\_deg\_lpn}
Under Definition~\ref{def:prm}, let $\pi_{\le d^*}(f) = (c_I(f))_{|I| \le d^*} \in \FF_2^{M(d^*, m_\iota)}$ denote the vector of ANF coefficients of degree at most $d^*$, extended columnwise to polynomial vectors $\matP = (P_1, \dots, P_r)^{\top}$ by $\pi_{\le d^*}(\matP) = [\pi_{\le d^*}(P_1) \mid \dots \mid \pi_{\le d^*}(P_r)] \in \FF_2^{M(d^*, m_\iota) \times r}$. There exist public invertible unit-triangular matrices $\matL_\iota \in \mathrm{GL}_{M(d^*, m_\iota)}(\FF_2)$ for $\iota \in [c]$ such that $\bigl(\matL_\iota \pi_{\le d^*}(\matU_\iota),\allowbreak \matL_\iota \pi_{\le d^*}(\matY_\iota)\bigr)_{\iota \in [c]}$ is identically distributed to $\sum_{\iota=1}^c M(d^*, m_\iota)$ independent samples of $k$-column $\DLPN_{n, \sum_\iota M(d^*, m_\iota), p}$.
\end{corollary}

\begin{proof}[\proofof{Corollary~\ref{cor:low-deg-lpn}}]
For each $\iota \in [c]$, every point $\vecx \in \XXX_{\le d^*} \subseteq \FF_2^{m_\iota}$ satisfies $\wt(\vecx) \le d^*$ and hence annihilates all monomials of degree $> d^*$, yielding $[\matU_\iota(\vecx)^{\top} \mid \matY_\iota(\vecx)^{\top}]_{\vecx \in \XXX_{\le d^*}} = \matG_{\XXX_{\le d^*}}^{\top}[\pi_{\le d^*}(\matU_\iota) \mid \pi_{\le d^*}(\matY_\iota)]$. By Lemma~\ref{thm:triangular-lattice}(1)--(2), $\matL_\iota := \matG_{\XXX_{\le d^*}}^{\top}$ is an invertible unit lower-triangular matrix over $\FF_2$, and the rows $[\matU_\iota(\vecx)^{\top} \mid \matE_\iota(\vecx)^{\top}]_{\vecx \in \XXX_{\le d^*}}$ consist of $M(d^*, m_\iota)$ independent uniform vectors in $\FF_2^n$ and independent $\Ber(p)^k$ noise vectors.
\end{proof}

\section{Cryptanalysis of Product Reed--Muller LPN}
\label{sec:cryptanalysis}

In this section, we analyze known attacks against $\SPRMLPN$ and $\DPRMLPN$ and justify the parameter constraints and quasi-polynomial hardness exponent $\Lambda(n, d^*) = \min(L_{\mathrm{sum}} d^*, n / \log n)$ of Assumption~\ref{asm:prm}. Section~\ref{subsec:linear-ann} proves our unconditional bias upper bound against top-degree linear tests alongside point-evaluation, subcube and sunflower Fourier-bias, and product-codeword annihilator-syzygy analyses. Section~\ref{subsec:flattening} gives a polynomial-time partial-derivative attack for odd factor degrees $d^*$. Section~\ref{subsec:div-power} gives a polynomial-time characteristic-two divided-power attack for bounded $L_{\mathrm{sum}}$ together with an unconditional proof that degree $L_{\mathrm{sum}} + 1$ is minimal among deterministic polynomial relations on $\Coeff(\EEE_{\RM})$, and Section~\ref{subsec:alt-designs} records alternative masking and compression designs ruled out by these attacks.

\subsection{Evaluation Attacks, Linear Tests, and Annihilators}
\label{subsec:linear-ann}

In this subsection, we first prove an unconditional upper bound exponential in $L_{\mathrm{sum}}$ on the bias of every linear test over the homogeneous degree-$D^*$ part of $\EEE_{\RM}$, and then analyze point-evaluation decoding, constructive low-weight linear tests, and product-codeword annihilator syzygies. On homogeneous top-degree parts, multiplication in $\BBB_m$ coincides with exterior multiplication in $\Lambda^*(\FF_2^m)$ ($e_i \wedge e_i = 0$), because any product of monomials sharing a variable drops to degree strictly below $D^*$.

\begin{theorem}[Exponential Bias Bound Against Top-Degree Linear Tests]
\label{thm:top-linear-bound}
\lean{thm\_top\_linear\_bound}
Let $d^* \ge 1$, $h_{\mathrm{mask}} \ge 2$, $L_{\mathrm{sum}} \ge 1$, and $m \ge D^* = h_{\mathrm{mask}} d^*$ be integers. For $E \leftarrow \EEE_{\RM}(d^*, m, h_{\mathrm{mask}}, L_{\mathrm{sum}})$, every non-zero $\FF_2$-linear functional $\psi : \Lambda^{D^*}(\FF_2^m) \to \FF_2$ on the homogeneous degree-$D^*$ part $\pi_{D^*}(E)$ satisfies
\begin{equation}
\label{eq:top-bias}
  0 \;\le\; \EE_{E}\bigl[(-1)^{\psi(\pi_{D^*}(E))}\bigr]
  \;\le\; \beta_{\max}
  \;:=\; \Bigl((h_{\mathrm{mask}} - 1)\, 2^{-\binom{2d^*}{d^*}}\Bigr)^{L_{\mathrm{sum}}}.
\end{equation}
Consequently, in the $k$-column problem $\DPRMLPN_{n, k, \vecm, d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$, any distinguisher that receives $\Coeff(\matU_1), \dots, \Coeff(\matU_c)$ in full, applies arbitrary unbounded computation, and makes at most $q_{\mathrm{lin}}$ classical linear queries to $\pi_{D^*}(Y_{\iota,j})$ per column $(\iota, j) \in [c] \times [k]$ achieves distinguishing advantage at most $\frac{c k}{2}\, 2^{q_{\mathrm{lin}}/2}\,\beta_{\max}$ for non-adaptive ($\matU$-dependent) queries and at most $\frac{c k}{2}\, 2^{q_{\mathrm{lin}}}\,\beta_{\max}$ for adaptive queries.
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:top-linear-bound}}]
Write $h = h_{\mathrm{mask}} \ge 2$. In $\BBB_m$, $\pi_{D^*}(E) = \sum_{\nu=1}^{L_{\mathrm{sum}}} \alpha_{\nu,1} \wedge \cdots \wedge \alpha_{\nu,h}$ where $\alpha_{\nu,\tau} = \pi_{d^*}(Q_{\nu,\tau}) \leftarrow \Unif(\Lambda^{d^*}(\FF_2^m))$ are mutually independent. Independence across $\nu \in [L_{\mathrm{sum}}]$ gives $\EE_E[(-1)^{\psi(\pi_{D^*}(E))}] = (\beta_1(\psi))^{L_{\mathrm{sum}}}$, where $\beta_1(\psi) = \allowbreak \EE_{\alpha_1,\dots,\alpha_h}[(-1)^{\psi(\alpha_1 \wedge \cdots \wedge \alpha_h)}]$. Conditioning on $\alpha_1, \dots, \alpha_{h-1}$ makes $\alpha_h \mapsto \psi(\alpha_1 \wedge \cdots \wedge \alpha_h)$ linear on $\Lambda^{d^*}(\FF_2^m)$, so $\beta_1(\psi)$ equals the probability over $\alpha_1, \dots, \alpha_{h-1}$ that $\psi(\alpha_1 \wedge \cdots \wedge \alpha_{h-1} \wedge e_B) = 0$ for all $B \in \binom{[m]}{d^*}$, hence $\beta_1(\psi) \ge 0$.

We prove by induction on $h \ge 2$ that for every non-zero $\psi : \Lambda^{h d^*}(\FF_2^m) \to \FF_2$ and every $I_0 \in \binom{[m]}{h d^*}$ with $\psi(e_{I_0}) = 1$, $P_h(\psi, I_0) := \Pr_{\alpha_1,\dots,\alpha_{h-1}}[\forall B \in \binom{I_0}{d^*} : \psi(\alpha_1 \wedge \cdots \wedge \alpha_{h-1} \wedge e_B) = 0] \le (h - 1) 2^{-\binom{2d^*}{d^*}}$. For $h = 2$ with $|I_0| = 2d^*$, conditioning on $(\alpha_1)_J$ for all $J \not\subseteq I_0$ writes $\psi(\alpha_1 \wedge e_B) = (\alpha_1)_{I_0 \setminus B} + b_B \bmod 2$ for $B \in \binom{I_0}{d^*}$, where $b_B$ depends only on conditioned bits and $\{(\alpha_1)_{I_0 \setminus B}\}_{B \in \binom{I_0}{d^*}}$ are $\binom{2d^*}{d^*}$ independent uniform bits, giving $P_2(\psi, I_0) = 2^{-\binom{2d^*}{d^*}}$. For $h \ge 3$, set $\eta = \alpha_1 \wedge \cdots \wedge \alpha_{h-2}$ and define $\widehat{\eta} \in \Lambda^{(h-2)d^*}(\FF_2^{I_0})$ by $\widehat{\eta}_C = \psi(\eta \wedge e_{I_0 \setminus C})$ for $C \in \binom{I_0}{(h-2)d^*}$. Fixing any $B_h \in \binom{I_0}{d^*}$, $I'_0 = I_0 \setminus B_h$, and $\psi'(\xi) = \psi(\xi \wedge e_{B_h})$ gives $\psi'(e_{I'_0}) = 1$, and $\widehat{\eta} = 0$ implies $\psi'(\eta \wedge e_{B'}) = 0$ for all $B' \in \binom{I'_0}{d^*}$, so $\Pr[\widehat{\eta} = 0] \le P_{h-1}(\psi', I'_0) \le (h - 2) 2^{-\binom{2d^*}{d^*}}$. Conditioned on $\widehat{\eta} \neq 0$ and on $(\alpha_{h-1})_J$ for $J \not\subseteq I_0$, let $C_0 \in \binom{I_0}{(h-2)d^*}$ be the sorted-tuple lexicographically smallest subset with $\widehat{\eta}_{C_0} = 1$. As $B_1$ ranges over $\binom{I_0 \setminus C_0}{d^*}$ with $B = I_0 \setminus (C_0 \sqcup B_1)$, any other partition $C' \sqcup B'_1 = C_0 \sqcup B_1$ with $\widehat{\eta}_{C'} = 1$ satisfies $C_0 <_{\mathrm{lex}} C'$ and hence $B'_1 <_{\mathrm{lex}} B_1$, forming a unit-triangular system of rank $\binom{2d^*}{d^*}$ in $\alpha_{h-1}|_{I_0}$ satisfied with conditional probability $2^{-\binom{2d^*}{d^*}}$. This proves~\eqref{eq:top-bias}.

For the distinguishing bounds, condition on $(\matU_1, \dots, \matU_c)$ and $\matS'$, which shifts query answers on column $(\iota, j)$ by known constants $\psi(\pi_{D^*}(\matU_\iota^{\top}\vecs'_j))$. Let $\beta_{\max} = ((h - 1) 2^{-\binom{2d^*}{d^*}})^{L_{\mathrm{sum}}}$. For non-adaptive queries, passing to a linearly independent basis $\psi_1, \dots, \psi_{q'}$ ($q' \le q_{\mathrm{lin}}$) and applying Parseval's identity and Cauchy--Schwarz bounds single-column total variation distance from $\Unif(\FF_2^{q'})$ by $\frac{1}{2}\sqrt{\sum_{\emptyset \neq S \subseteq [q']} \beta_{\max}^2} < \frac{1}{2} 2^{q_{\mathrm{lin}}/2} \beta_{\max}$. For adaptive queries, assuming without loss of generality that each successive query is linearly independent of prior queries along the path so that the path has depth $q' \le \min(q_{\mathrm{lin}}, \binom{m_\iota}{D^*})$, every transcript leaf $\vecz \in \FF_2^{q'}$ defines $q'$ linearly independent functionals $\psi_1, \dots, \psi_{q'}^{(\vecz)}$, so Fourier inversion bounds $|\Pr_{\mathrm{Real}}[\vecz] - 2^{-q'}| \le 2^{-q'}(2^{q'} - 1)\beta_{\max} < \beta_{\max}$, giving single-column total variation distance $< \frac{1}{2} 2^{q'} \beta_{\max} \le \frac{1}{2} 2^{q_{\mathrm{lin}}} \beta_{\max}$. Summing across the $c k$ independent columns and averaging over $(\matU, \matS')$ completes the proof.
\end{proof}

For the parameters of Assumption~\ref{asm:prm}, Theorem~\ref{thm:top-linear-bound} unconditionally rules out any distinguisher making up to $\theta L_{\mathrm{sum}}\bigl(\binom{2d^*}{d^*} - \log h_{\mathrm{mask}}\bigr)$ adaptive top-degree linear queries per column, for any constant $\theta \in (0, 1)$, whenever $h_{\mathrm{mask}} \le 2^{\binom{2d^*}{d^*} - 1}$: this condition holds for all large $n$ when $d^* = \Theta(\log n / \log\log n)$, ruling out $n^{\Theta(1/\log\log n)}$ queries, and across all dimensions satisfying $h_{\mathrm{mask}} \le 2^{\binom{2d^*}{d^*} - 1}$ when $d^* \ge 4$ is a fixed constant. Because $x_i^2 = x_i$ overlap contractions prevent passing to $\Lambda^{D^*}(\FF_2^m)$ below top degree, proving unconditional multi-query bias bounds for linear tests on intermediate components $d^* < d < D^*$ remains an open problem. We next analyze point evaluations, low-weight linear tests, and annihilator syzygies on a single-column instance $(\Coeff(\matU), \Coeff(Y))$ on $m$ variables.

\begin{proposition}[Evaluation, Linear, and Annihilator Attacks on PRM-LPN]
\label{prop:zero-slice}
\lean{prop\_zero\_slice}
Set $M := M(D^*, m)$ with $D^* = h_{\mathrm{mask}} d^* \le m$, and let $(\Coeff(\matU), \Coeff(Y)) \in \FF_2^{M \times n} \times \FF_2^M$ be drawn from single-column $\DPRMLPN_{n, 1, (m), d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$.
\begin{enumerate}
  \item \textbf{Point-evaluation LPN:} In the real distribution $Y = \matU^{\top}\vecs + E \bmod 2$, each evaluation $(\matU(\vecx), Y(\vecx))$ for $\vecx \in \FF_2^m$ is a binary LPN sample with secret $\vecs$ and marginal noise rate $p$ from~\eqref{eq:marginal-p}. Any at most $2^{d^* + 1} - 1$ distinct points are mutually independent, and evaluating a point $\vecx$ of Hamming weight $w$ reads at most $(n + 1) 2^w$ ANF coefficients.
  \item \textbf{Subcube and sunflower linear tests:} Gaussian elimination finds, in $O(n^3)$ bit operations, the sparse support representation of a non-zero vector $\bm{\ell} \in \FF_2^M$ satisfying $\bm{\ell}^{\top}\Coeff(\matU) = \veczero^{\top}$ supported on either (i) the $M(D^*, k_{\min})$ monomials in the first $k_{\min} = \min\{k : M(D^*, k) > n\}$ variables whenever $M(D^*, m) > n$, or (ii) $n + 1$ degree-$D^*$ monomials sharing a common core of $D^* - 1$ variables, forming a sunflower with singleton petals, whenever $m \ge n + D^*$. Every such linear test $\bm{\ell}^{\top}\Coeff(Y)$ has zero bias on uniform instances, bias at least $2^{-L_{\mathrm{sum}} M(d^*, k_{\min})}$ in case~(i), and bias at least $2^{-L_{\mathrm{sum}} \binom{D^*}{d^*}}$ in case~(ii), whereas every non-zero top-degree test satisfies~\eqref{eq:top-bias}.
  \item \textbf{Product-codeword annihilators and syzygy lower bound:} Let $D_{\mathrm{ann}} = L_{\mathrm{sum}} d^*$. Whenever $h_{\mathrm{mask}} \ge \ceil{\log L_{\mathrm{sum}}} + 3$, with probability at least $(1 - 2^{-h_{\mathrm{mask}}})^{L_{\mathrm{sum}}} \ge 7/8$, every summand $\nu \in [L_{\mathrm{sum}}]$ of $E$ has a factor $Q_{\nu,\tau_\nu}$ with $Q_{\nu,\tau_\nu}(\veczero) = 0$, and $g^* = \prod_{\nu=1}^{L_{\mathrm{sum}}}(1 + Q_{\nu,\tau_\nu}) \in \RM(D_{\mathrm{ann}}, m)$ satisfies $\deg(g^*) \le D_{\mathrm{ann}}$, $g^*(\veczero) = 1$, and $g^* E = 0$ in $\BBB_m$. For any $m'$-variable subset $\AAA \subseteq [m]$, define the syzygy map $\Phi_{\mathrm{syz}} : \RM(D_{\mathrm{ann}}, m')^{n+1} \to \RM(D_{\mathrm{ann}} + D^*, m')$ by $(g_0, \dots, g_n) \mapsto g_0 Y|_{\AAA} + \sum_{i=1}^n g_i U_i|_{\AAA}$. If $D_{\mathrm{ann}} \le n/2$, then $\dim\ker(\Phi_{\mathrm{syz}})$ has statistical distance at most $2^{-n/2}$ between real and uniform instances unless $m' > D_{\mathrm{ann}}$ and $M(D^*, m') > n/2$, so any distinguisher depending solely on $\dim\ker(\Phi_{\mathrm{syz}})$ requires codomain dimension $M(D_{\mathrm{ann}} + D^*, m') \ge 2^{D_{\mathrm{ann}}} = 2^{L_{\mathrm{sum}} d^*}$.
\end{enumerate}
\end{proposition}

\begin{proof}[\proofof{Proposition~\ref{prop:zero-slice}}]
\emph{Item~1.}
In the real distribution $Y(\vecx) = \pair{\matU(\vecx)}{\vecs} + E(\vecx) \bmod 2$, each $E(\vecx)$ has marginal distribution $\Ber(p)$ by~\eqref{eq:marginal-p}, any at most $2^{d^* + 1} - 1$ distinct points are mutually independent by Theorem~\ref{thm:eval-query} when $D^* < m$ and trivially when $D^* = m$ since $\RM(m, m) = \BBB_m$, and evaluating the $n + 1$ polynomials $(\matU(\vecx), Y(\vecx))$ at $\vecx$ of weight $w$ sums ANF coefficients over subsets $I \subseteq \mathrm{supp}(\vecx)$ of size $\le D^*$, costing at most $(n + 1) 2^w$ coefficient reads.

\emph{Item~2(i): Subcube linear tests.}
Because $M(D^*, k) = M(D^*, k-1) + M(D^*-1, k-1) \le 2 M(D^*, k-1)$, we have $n < M(D^*, k_{\min}) \le 2n$, so Gaussian elimination finds $\tilde{\bm{\ell}} \in \FF_2^{M(D^*, k_{\min})} \setminus \{\veczero\}$ with $\tilde{\bm{\ell}}^{\top}\Coeff(\matU|_{[k_{\min}]}) = \veczero^{\top}$ in $O(n^3)$ bit operations, extending by zeros to $\bm{\ell} \in \FF_2^M$. Conditioning one summand $Z_\nu = \prod_{\tau=1}^{h_{\mathrm{mask}}} Q_{\nu,\tau}|_{[k_{\min}]}$ ($h_{\mathrm{mask}} \ge 2$) on $Q_{\nu,1}, \dots, Q_{\nu, h_{\mathrm{mask}}-1}$ makes $\tilde{\bm{\ell}}^{\top}\Coeff(Z_\nu)$ a homogeneous $\FF_2$-linear functional of the $t = M(d^*, k_{\min})$ uniform bits $\Coeff(Q_{\nu, h_{\mathrm{mask}}}|_{[k_{\min}]})$, so $\EE_{Q_{\nu, h_{\mathrm{mask}}}}[(-1)^{\tilde{\bm{\ell}}^{\top}\Coeff(Z_\nu)}] \in \{0, 1\}$, equaling $1$ whenever $Q_{\nu,1}|_{[k_{\min}]} \equiv 0$ (probability $2^{-t}$) and multiplying across $\nu \in [L_{\mathrm{sum}}]$ to $\ge 2^{-L_{\mathrm{sum}} M(d^*, k_{\min})}$.

\emph{Item~2(ii): Sunflower linear tests.}
For $\SSS_{\mathrm{star}} = \{A_0 \sqcup \{y_r\}\}_{r=1}^{n+1} \subseteq \binom{[m]}{D^*}$ with $|A_0| = D^* - 1$, Gaussian elimination finds $\tilde{\bm{\ell}} \in \FF_2^{n+1} \setminus \{\veczero\}$ with $\tilde{\bm{\ell}}^{\top}\Coeff(\matU)_{\SSS_{\mathrm{star}}} = \veczero^{\top}$ in $O(n^3)$ bit operations, extending by zeros to $\bm{\ell} \in \FF_2^M$. Writing $\alpha_{\nu,\tau} = \pi_{d^*}(Q_{\nu,\tau})$ and $\omega_\nu = \alpha_{\nu,1} \wedge \dots \wedge \alpha_{\nu, h_{\mathrm{mask}}-1}$, the functional $\psi_\nu(\alpha_{\nu, h_{\mathrm{mask}}}) = \sum_{r : \tilde{\ell}_r = 1} (\omega_\nu \wedge \alpha_{\nu, h_{\mathrm{mask}}})_{A_0 \sqcup \{y_r\}}$ vanishes identically whenever (a) $\omega_\nu|_{A_0} = 0 \in \Lambda^{D^* - d^*}(\FF_2^{A_0})$, a homogeneous system of at most $\binom{D^*-1}{d^*-1}$ equations in $\alpha_{\nu, h_{\mathrm{mask}}-1}|_{A_0}$ satisfied with probability $\ge 2^{-\binom{D^*-1}{d^*-1}}$, and (b) $\sum_{\tau^*=1}^{h_{\mathrm{mask}}-1} \tilde{\alpha}_{\nu,\tau^*} \wedge \bigwedge_{\tau \neq \tau^*} \alpha_{\nu,\tau}|_{A_0} = 0 \in \Lambda^{D^* - d^* - 1}(\FF_2^{A_0})$, where $(\tilde{\alpha}_{\nu,\tau^*})_C = \sum_{r : \tilde{\ell}_r = 1} (\alpha_{\nu,\tau^*})_{C \sqcup \{y_r\}}$ uses petal variables outside $A_0$ and is independent of $\{\alpha_{\nu,\tau}|_{A_0}\}$, satisfying all $\binom{D^*-1}{d^*}$ homogeneous equations with conditional probability $\ge 2^{-\binom{D^*-1}{d^*}}$. By Pascal's identity $\binom{D^*-1}{d^*-1} + \binom{D^*-1}{d^*} = \binom{D^*}{d^*}$, $\EE[(-1)^{\psi_\nu}] \ge 2^{-\binom{D^*}{d^*}}$, giving bias $\ge 2^{-L_{\mathrm{sum}} \binom{D^*}{d^*}}$ across $\nu \in [L_{\mathrm{sum}}]$, while Theorem~\ref{thm:top-linear-bound} gives~\eqref{eq:top-bias}.

\emph{Item~3: Annihilator syzygies.}
Write $\Delta := D_{\mathrm{ann}} = L_{\mathrm{sum}} d^*$. When $h_{\mathrm{mask}} \ge \ceil{\log L_{\mathrm{sum}}} + 3$, each summand $\nu \in [L_{\mathrm{sum}}]$ fails to have a factor $Q_{\nu,\tau_\nu}$ with $Q_{\nu,\tau_\nu}(\veczero) = 0$ independently with probability $2^{-h_{\mathrm{mask}}} \le \frac{1}{8 L_{\mathrm{sum}}}$, so all $L_{\mathrm{sum}}$ summands admit such a factor with probability $(1 - 2^{-h_{\mathrm{mask}}})^{L_{\mathrm{sum}}} \ge 1 - L_{\mathrm{sum}} 2^{-h_{\mathrm{mask}}} \ge 7/8$. On this event, $g^*(\vecx) = \prod_{\nu=1}^{L_{\mathrm{sum}}}(1 + Q_{\nu,\tau_\nu}(\vecx)) \in \RM(\Delta, m)$ satisfies $\deg(g^*) \le \Delta$, $g^*(\veczero) = 1$, hence $g^*|_{\AAA} \neq 0$ for every $\AAA \subseteq [m]$, and $g^* E = 0$ in $\BBB_m$ via $(1 + Q_{\nu,\tau_\nu})Q_{\nu,\tau_\nu} = 0$. On any $m'$-variable subset $\AAA \subseteq [m]$, $\Phi_{\mathrm{syz}}(g_0, \dots, g_n) = g_0 Y|_{\AAA} + \sum_{i=1}^n g_i U_i|_{\AAA}$ has secret-invariant kernel dimension via $g_i \mapsto g_i + s_i g_0$, placing $(g^*|_{\AAA}, s_1 g^*|_{\AAA}, \dots, s_n g^*|_{\AAA}) \neq \veczero$ in $\ker(\Phi_{\mathrm{syz}})$ on real instances.

Write $\Phi_U(g'_1, \dots, g'_n) = \sum_{i=1}^n g'_i U_i|_{\AAA}$. For $\Delta \le n/2$, if $m' \le \Delta$, then $\RM(\Delta, m') = \BBB_{m'}$ contains all $2^{m'}$ point indicators, so $\Phi_U$ surjects onto $\RM(\Delta + D^*, m') = \BBB_{m'}$ unless some $\vecx \in \FF_2^{m'}$ satisfies $\matU|_{\AAA}(\vecx) = \veczero_n$, which occurs with probability at most $2^{m' - n} \le 2^{-n/2}$. Similarly, if $M(D^*, m') \le n/2$, then $\{U_i|_{\AAA}\}_{i=1}^n$ spans $\RM(D^*, m')$ with probability at least $1 - 2^{M(D^*, m') - n} \ge 1 - 2^{-n/2}$, forcing $\mathrm{im}(\Phi_U) = \RM(D^*, m')\cdot\RM(\Delta, m') = \RM(\Delta + D^*, m')$ and making $\dim\ker(\Phi_{\mathrm{syz}})$ identical on real and uniform instances. Hence distinguishing $\dim\ker(\Phi_{\mathrm{syz}})$ with advantage $> 2^{-n/2}$ requires $m' \ge m'_{\min} := \min\{u > \Delta : M(D^*, u) > n/2\}$. If $m'_{\min} \le 2\Delta$, then $M(\Delta + D^*, m') \ge M(\Delta + 1, \Delta + 1) = 2^{\Delta + 1} > 2^\Delta$. If $2\Delta < m'_{\min} < D^*$, then $2^{m'_{\min}} = M(D^*, m'_{\min}) > n/2$ gives $\log M(\Delta + D^*, m') \ge m'_{\min} > 2\Delta$, whereas if $m'_{\min} \ge \max(2\Delta + 1, D^*)$, then $(e m'_{\min} / D^*)^{D^*} > n/2$ yields $\log M(\Delta + D^*, m') \ge \Delta\log(m'_{\min}/\Delta) \ge \Delta$. Thus $M(\Delta + D^*, m') \ge 2^\Delta = 2^{L_{\mathrm{sum}} d^*}$ in every case.
\end{proof}

In the converse direction of Proposition~\ref{prop:zero-slice}(3), when $m \ge m'$ for $m' := \max\bigl(3(D_{\mathrm{ann}} + D^*),\allowbreak \ceil{2(D_{\mathrm{ann}} + D^*)\, 2^{(\log n + 2)/D^*}}\bigr)$, the domain dimension $(n + 1) M(D_{\mathrm{ann}}, m')$ is at most half the codomain dimension $M(D_{\mathrm{ann}} + D^*, m')$. Under the Boolean semi-regularity heuristic used in algebraic LPN and LWE cryptanalysis~\cite{BO23,Ste24,NMSU25}, uniform polynomials $U_1|_{\AAA}, \dots, U_n|_{\AAA}, R|_{\AAA}$ admit no non-trivial syzygies at degree $D_{\mathrm{ann}}$ beyond Koszul and field-equation relations, so $\dim\ker(\Phi_{\mathrm{syz}})$ distinguishes real from uniform instances by solving a linear system of dimension $M(D_{\mathrm{ann}} + D^*, m') = 2^{O(L_{\mathrm{sum}}(d^* + \log n / h_{\mathrm{mask}}) + D^*)}$. Under binary index encoding ($D^* = \Theta(\log n)$ and $d^* = \Theta(\log n / \log\log n)$), this matches the $2^{\Omega(L_{\mathrm{sum}} d^*)}$ lower bound up to constant factors in the exponent.

\subsection{Partial-Derivative Attack on Odd Factor Degrees}
\label{subsec:flattening}

In this subsection, we show that noise of degree strictly below $D^*$ or of odd factor degree $d^*$ admits polynomial-time secret recovery via partial-derivative matrices. For a homogeneous polynomial $f = \sum_{|I| = D} c_I \vecx^I \in \Lambda^D(\FF_2^m)$ and $1 \le t < D$, let $\matM_t(f) \in \FF_2^{\binom{m}{t} \times \binom{m}{D-t}}$ denote its matrix of $t$-th partial derivatives (its catalecticant or flattening matrix), with entry $(\matM_t(f))_{A, B} = c_{A \cup B}$ if $A \cap B = \emptyset$ and $0$ otherwise.

\begin{theorem}[Low-Degree Noise and Odd-Degree Partial-Derivative Attack]
\label{thm:flattening}
\leanpartial{thm\_flattening}
Let $\vecs \in \FF_2^n$, $\matU \leftarrow \Unif(\RM(D, m)^n)$, and $Y = \matU^{\top}\vecs + E \bmod 2$ on $m \ge D$ variables.
\begin{enumerate}
  \item \textbf{Low-degree noise:} If $\deg(E) < D$ and $\binom{m}{D} \ge n + \Omega(n)$, then $\pi_D(Y) = \pi_D(\matU)^{\top}\vecs \bmod 2$ forms a noiseless linear system that recovers $\vecs$ in $O(n^3 + n \binom{m}{D})$ bit operations with probability $1 - 2^{-\Omega(n)}$.
  \item \textbf{Odd factor degree:} Suppose $E \leftarrow \EEE_{\RM}(d^*, m, h_{\mathrm{mask}}, L_{\mathrm{sum}})$ with $D = D^* = h_{\mathrm{mask}} d^*$. Let $\AAA \subseteq [m]$ have size $s$ with $2D^* \le s \le m$, let $1 \le t < D^*/2$, and suppose $\rk(\matM_t(\pi_{D^*}(E)|_{\AAA})) \le R_{\AAA}(t) < \binom{s}{t}$ and $\binom{s - t}{D^* - t} \ge n \binom{s}{t} + R_{\AAA}(t) + \Omega(n)$. Projecting $\matM_t(\pi_{D^*}(Y)|_{\AAA})$ onto the common right kernel of $\{\matM_t(\pi_{D^*}(U_i)|_{\AAA})\}_{i=1}^n$ isolates a non-zero left-kernel vector of $\matM_t(\pi_{D^*}(E)|_{\AAA})$ and recovers $\vecs$ with probability $1 - 2^{-\Omega(n)}$ in time $\poly\bigl(\binom{s}{D^* - t}, n\bigr)$. Moreover,
  \[
    \rk\bigl(\matM_t(\pi_{D^*}(E)|_{\AAA})\bigr)
    \;\le\; R_s(t)
    \;:=\; L_{\mathrm{sum}} \sum_{\substack{0 \le t_1,\dots,t_{h_{\mathrm{mask}}} \le d^*\\ t_1 + \dots + t_{h_{\mathrm{mask}}} = t}} \prod_{\tau=1}^{h_{\mathrm{mask}}} \min\!\left(\binom{s}{t_\tau},\, \binom{s}{d^* - t_\tau}\right).
  \]
  For odd $d^* = 2r_0 + 1$, every factor satisfies $\min(t_\tau, d^* - t_\tau) \le r_0$, yielding a $\poly(M(D^*, m))$-time key-recovery attack for all large $n$ in two parameter regimes: (a) $h_{\mathrm{mask}} \ge 4$ with $t = \floor{D^*/2} - 1$ and $m \ge s = \Omega(n)$, when either $h_{\mathrm{mask}} = \Theta(\log\log n)$, $D^* = O(\log n)$, $L_{\mathrm{sum}} = \mathrm{polylog}(n)$, or $D^* = O(1)$, $L_{\mathrm{sum}} = n^{o(1)}$; and (b) $h_{\mathrm{mask}} = 3$, constant $D^*$, and $L_{\mathrm{sum}} = n^{o(1)}$, with $t = \floor{D^*/2}$ and $m \ge s \ge (\frac{3d^* + 1}{2} + \epsilon)n$ ($\epsilon > 0$).
\end{enumerate}
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:flattening}}]
\emph{Item~1.}
When $\deg(E) < D$, $\pi_D(E) = 0$, so $\pi_D(Y) = \pi_D(\matU)^{\top}\vecs \bmod 2$ yields $\binom{m}{D} \ge n + \Omega(n)$ noiseless uniform $\FF_2$-linear equations in $\vecs$, which have full column rank $n$ with probability $1 - 2^{-\Omega(n)}$ and solve in $O(n^3 + n\binom{m}{D})$ bit operations.

\emph{Item~2: Unit-triangular projection.}
Fix $\AAA \subseteq [m]$ of size $s = |\AAA| \ge 2D^*$ and $1 \le t < D^*/2$. For any non-zero vector $\vecz \in \FF_2^{\binom{s}{t}} \setminus \{\veczero\}$, consider the linear map $\Phi_{\vecz} : \Lambda^{D^*}(\FF_2^s) \to \Lambda^{D^*-t}(\FF_2^s)$ defined by $\Phi_{\vecz}(f) = \vecz^{\top}\matM_t(f)$. Let $A_0 \in \binom{\AAA}{t}$ be the sorted-tuple lexicographically smallest $t$-subset with $z_{A_0} = 1$. For any two distinct $t$-subsets $A_0 \neq A'$ of $I = A_0 \sqcup B$ ($B \in \binom{\AAA \setminus A_0}{D^* - t}$), their complements $B = I \setminus A_0$ and $B' = I \setminus A'$ satisfy $B \triangle B' = A_0 \triangle A'$, so $A_0 <_{\mathrm{lex}} A'$ implies $\min(B \triangle B') = \min(A_0 \triangle A') \in A_0 \setminus A' \subseteq B'$, hence $B' <_{\mathrm{lex}} B$. Ordering rows $\{A_0 \sqcup B\}$ and columns $B \in \binom{\AAA \setminus A_0}{D^* - t}$ lexicographically by $B$ makes the $\binom{s-t}{D^*-t} \times \binom{s-t}{D^*-t}$ submatrix of $\Phi_{\vecz}$ lower-triangular with unit diagonal. Thus $\rk_{\FF_2}(\Phi_{\vecz}) \ge \binom{s - t}{D^* - t}$ for every $\vecz \neq \veczero$, and for uniform $f \sample \Lambda^{D^*}(\FF_2^s)$, $\Phi_{\vecz}(f)$ hits any fixed vector with probability at most $2^{-\binom{s-t}{D^*-t}}$.

\emph{Right-kernel isolation.}
Conditioned on fixed $E$ with $V_E = \mathrm{rowspace}(\matM_t(\pi_{D^*}(E)|_{\AAA}))$ of dimension $\le R_{\AAA}(t) < \binom{s}{t}$, let $\matK_{\mathrm{right}}$ be a matrix whose columns form a basis of $\bigcap_{i=1}^n \ker\bigl(\matM_t(\pi_{D^*}(U_i)|_{\AAA})\bigr)$. A vector $\vecw^{\top} \in V_E \setminus \{\veczero^{\top}\}$ satisfies $\vecw^{\top}\matK_{\mathrm{right}} = \veczero^{\top}$ if and only if $\sum_{i=1}^n \vecz_i^{\top}\matM_t(\pi_{D^*}(U_i)|_{\AAA}) = \vecw^{\top}$ for some $(\vecz_1, \dots, \vecz_n) \neq \veczero$. Union-bounding over all $2^{n\binom{s}{t}} - 1$ non-zero tuples $(\vecz_1, \dots, \vecz_n)$ and $2^{R_{\AAA}(t)}$ vectors $\vecw^{\top} \in V_E$ bounds the probability of the bad intersection event $\mathcal{B}_{\mathrm{int}}$, namely $V_E \cap \sum_{i=1}^n \mathrm{rowspace}\bigl(\matM_t(\pi_{D^*}(U_i)|_{\AAA})\bigr) \neq \{\veczero^{\top}\}$, by $2^{n\binom{s}{t} + R_{\AAA}(t) - \binom{s-t}{D^*-t}} = 2^{-\Omega(n)}$. Whenever $\mathcal{B}_{\mathrm{int}}$ does not hold, $\ker_{\mathrm{left}}\bigl(\matM_t(\pi_{D^*}(Y)|_{\AAA})\matK_{\mathrm{right}}\bigr) = \allowbreak \ker_{\mathrm{left}}\bigl(\matM_t(\pi_{D^*}(E)|_{\AAA})\bigr)$, which is non-trivial because $R_{\AAA}(t) < \binom{s}{t}$ and depends solely on $E$. Choosing its lexicographically first non-zero vector gives a deterministic vector $\veclambda(E)^{\top} \neq \veczero^{\top}$ independent of $\matU$, so over uniform $\matU$ the $n$ vectors $\{\Phi_{\veclambda(E)}(\pi_{D^*}(U_i|_{\AAA}))\}_{i=1}^n$ have full rank $n$ except with probability $2^{-\Omega(n)}$, uniquely recovering $\vecs$ after conditioning out $\mathcal{B}_{\mathrm{int}}$.

\emph{Leibniz rank bound and parameter regimes.}
Write $\pi_{D^*}(E)|_{\AAA} = \sum_{\nu=1}^{L_{\mathrm{sum}}} \bigwedge_{\tau=1}^{h_{\mathrm{mask}}} \alpha_{\nu,\tau}$ with $\alpha_{\nu,\tau} = \pi_{d^*}(Q_{\nu,\tau}|_{\AAA}) \in \Lambda^{d^*}(\FF_2^s)$. Because interior contraction $\partial_{\{y\}}$ is a derivation in characteristic $2$, iterating the Leibniz rule $t$ times expands row $A \in \binom{\AAA}{t}$ of $\matM_t(\bigwedge_\tau \alpha_{\nu,\tau})$ as
\[
  \partial_A\Biggl(\bigwedge_{\tau=1}^{h_{\mathrm{mask}}} \alpha_{\nu,\tau}\Biggr)
  \;=\; \sum_{A_1 \sqcup \dots \sqcup A_{h_{\mathrm{mask}}} = A} \;\bigwedge_{\tau=1}^{h_{\mathrm{mask}}} \partial_{A_\tau}(\alpha_{\nu,\tau}) \pmod 2.
\]
For each $t_\tau = |A_\tau| \in [0, d^*]$, $\{\partial_{A_\tau}(\alpha_{\nu,\tau}) : |A_\tau| = t_\tau\} \subseteq \Lambda^{d^* - t_\tau}(\FF_2^s)$ has at most $\binom{s}{t_\tau}$ generators in a space of dimension $\binom{s}{d^* - t_\tau}$, bounding its span dimension by $\min(\binom{s}{t_\tau}, \binom{s}{d^* - t_\tau})$ and proving $\rk(\matM_t(\pi_{D^*}(E)|_{\AAA})) \le R_s(t)$. When $d^* = 2r_0 + 1$ is odd, $\min(t_\tau, 2r_0 + 1 - t_\tau) \le r_0$, giving $R_s(t) \le L_{\mathrm{sum}}(d^* + 1)^{h_{\mathrm{mask}}} \binom{s}{r_0}^{h_{\mathrm{mask}}}$ where $r_0 h_{\mathrm{mask}} = \frac{D^* - h_{\mathrm{mask}}}{2}$. In regime~(a) with $h_{\mathrm{mask}} = \Theta(\log\log n)$, $D^* = O(\log n)$, $L_{\mathrm{sum}} = \mathrm{polylog}(n)$, $t = \floor{D^*/2} - 1$, and $s = \Omega(n)$, we have $(D^* - t) - t \ge 2$, so $\binom{s-t}{D^*-t}/\binom{s}{t} = \Omega((n / \log n)^2) \gg n$, and $(D^* - t) - r_0 h_{\mathrm{mask}} = \ceil{h_{\mathrm{mask}}/2} + 1$, giving $\log\binom{s-t}{D^*-t} - \log R_s(t) = \Omega(\log n \log\log n)$ and $\binom{s}{t} / R_s(t) \ge s^{h_{\mathrm{mask}}/2 - 3/2} (r_0!)^{h_{\mathrm{mask}}} / (t^t L_{\mathrm{sum}}(d^*+1)^{h_{\mathrm{mask}}}) > 1$ for all large $n$. For constant $D^* = O(1)$, $L_{\mathrm{sum}} = n^{o(1)}$, and $h_{\mathrm{mask}} \ge 4$ with $t = \floor{D^*/2} - 1$ and $s = \Omega(n)$, $t - r_0 h_{\mathrm{mask}} = \floor{h_{\mathrm{mask}}/2} - 1 \ge 1$ ensures $R_s(t) = n^{o(1)} O(s^{t-1}) < \binom{s}{t}$ and $D^* - 2t \ge 2$ ensures $\binom{s-t}{D^*-t} \ge n\binom{s}{t} + R_s(t) + \Omega(n)$. In regime~(b), where $h_{\mathrm{mask}} = 3$, $D^* = 3d^*$ is odd and constant, and $L_{\mathrm{sum}} = n^{o(1)}$, setting $t = \floor{D^*/2} = 3r_0 + 1 < D^*/2$ with $m \ge s \ge (\frac{3d^* + 1}{2} + \epsilon)n$ gives $t - r_0 h_{\mathrm{mask}} = 1$, so $R_s(t) = n^{o(1)} O(s^{t-1}) < \binom{s}{t}$, while $D^* - t = t + 1$ gives $\binom{s-t}{D^*-t} = \frac{s - 2t}{t + 1}\binom{s-t}{t} \ge n\binom{s}{t} + R_s(t) + \Omega(n)$ for all large $n$.
\end{proof}

We know of no analogous partial-derivative attack for odd $d^*$ at $h_{\mathrm{mask}} = 2$, where $2 r_0 = d^* - 1$ leaves insufficient room between $t$ and $D^* - t$. For \emph{even} $d^* = 2r_0$, choosing $t_1, \dots, t_{h_{\mathrm{mask}}} \in [0, r_0]$ with $\sum_\tau t_\tau = t$ gives $R_s(t) > \binom{s}{t}$ for all $h_{\mathrm{mask}} \ge 2$ and $1 \le t \le D^*/2$, with $R_s(t) \ge L_{\mathrm{sum}} \binom{s}{t}$ in particular, so $\matM_t(\pi_{D^*}(E)|_{\AAA})$ is not guaranteed any non-trivial left kernel. Even at small $L_{\mathrm{sum}}$ where $\rk(\matM_t(\pi_{D^*}(E)|_{\AAA})) < \binom{s}{t}$, searching directly for a low-rank linear combination of $\matM_t(\pi_{D^*}(Y)|_{\AAA})$ and $\{\matM_t(\pi_{D^*}(U_i)|_{\AAA})\}_{i=1}^n$ is an instance of the MinRank problem~\cite{FLP08}.

\subsection{Divided-Power Attack and Degree Optimality}
\label{subsec:div-power}

In this subsection, we show that even factor degrees $d^*$ still succumb to a polynomial-time attack via divided-power operations in characteristic two whenever $L_{\mathrm{sum}}$ is bounded, and prove that the resulting degree-$(L_{\mathrm{sum}} + 1)$ relation has the minimum possible algebraic degree among all deterministic polynomial identities on $\Coeff(\EEE_{\RM})$. For a homogeneous $D$-form $\omega = \sum_{|I|=D} c_I e_I \in \Lambda^D(\FF_2^m)$ and integer $q \ge 1$, define the $q$-th divided power~\cite{Cartan54,Roby65} combinatorially by
\begin{equation}
\label{eq:div-power}
  \gamma_q(\omega) \;=\; \sum_{|K| = q D} \gamma_{q, K}(\omega)\, e_K, \qquad
  \gamma_{q, K}(\omega) \;=\; \sum_{\{I_1, \dots, I_q\} \in \Pi_D(K)} \prod_{u=1}^q c_{I_u} \pmod 2,
\end{equation}
where $\Pi_D(K)$ is the set of unordered partitions of $K$ into $q$ pairwise disjoint $D$-subsets.

\begin{theorem}[Divided-Power Annihilation and Exact Degree Optimality]
\label{thm:pfaffian-lpn}
\leanpartial{thm\_pfaffian\_lpn}
Let $d^* \ge 1$, $h_{\mathrm{mask}} \ge 2$, $L_{\mathrm{sum}} \ge 1$, and $D^* = h_{\mathrm{mask}} d^* \le m$.
\begin{enumerate}
  \item \textbf{Divided-power annihilation and distinguishing:} For any homogeneous forms $\alpha_\nu \in \Lambda^{d_{1,\nu}}(\FF_2^m)$ and $\beta_\nu \in \Lambda^{d_{2,\nu}}(\FF_2^m)$ with $d_{1,\nu}, d_{2,\nu} \ge 1$ and $d_{1,\nu} + d_{2,\nu} = D^*$, we have $\gamma_u(\alpha_\nu \wedge \beta_\nu) = 0$ for all $u \ge 2$ and $\gamma_{L_{\mathrm{sum}} + 1}\bigl(\sum_{\nu=1}^{L_{\mathrm{sum}}} \alpha_\nu \wedge \beta_\nu\bigr) = 0$. Consequently, for $E \leftarrow \EEE_{\RM}(d^*, m, h_{\mathrm{mask}}, L_{\mathrm{sum}})$ and $q = L_{\mathrm{sum}} + 1 \le m / D^*$, the identity $\gamma_q(\pi_{D^*}(Y + \matU^{\top}\vecs)) = \gamma_q(\pi_{D^*}(E)) = 0$ yields noiseless degree-$q$ equations in $\vecs \in \FF_2^n$ over $N_{\mathrm{mon}} = \sum_{k=1}^{\min(q, n)} \binom{n}{k}$ secret monomials, each computable in $O(N_{\mathrm{mon}} q^2 (D^*)^2 2^{q D^*})$ bit operations. If $L_{\mathrm{sum}} \le \min(\frac{1}{3} D^*, c_0 \log(m / D^*))$ for any constant $c_0 > 0$, $m = \Omega(n)$, and $D^* = n^{o(1)}$, linearizing these equations distinguishes $\DPRMLPN_{n, 1}$ in time $\poly(M(D^*, m))$ with advantage $1 - 2^{-\Omega(n)}$. For general $L_{\mathrm{sum}}$, forming and linearizing $O(N_{\mathrm{mon}})$ equations costs $\poly(N_{\mathrm{mon}}, 2^{q D^*}) = 2^{O(L_{\mathrm{sum}}(\log n + D^*))}$, which simplifies to $2^{O(L_{\mathrm{sum}} \log n)}$ whenever $D^* = O(\log n)$.
  \item \textbf{Exact algebraic degree optimality:} If $L_{\mathrm{sum}} \le M(D^*, m)$, then the noise coefficient support $\mathrm{supp}(\Coeff(\EEE_{\RM})) \subseteq \FF_2^{M(D^*, m)}$ contains every vector of Hamming weight at most $L_{\mathrm{sum}}$. Consequently, no non-zero multilinear polynomial over $\FF_2$ of algebraic degree at most $L_{\mathrm{sum}}$ in all $M(D^*, m)$ ANF coefficients vanishes identically on $\mathrm{supp}(\Coeff(\EEE_{\RM}))$.
\end{enumerate}
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:pfaffian-lpn}}]
For Item~1, let $\omega = \alpha \wedge \beta \in \Lambda^{D^*}(\FF_2^m)$ with $\alpha \in \Lambda^{d_1}(\FF_2^m)$, $\beta \in \Lambda^{d_2}(\FF_2^m)$, $d_1, d_2 \ge 1$, and $d_1 + d_2 = D^*$. From~\eqref{eq:div-power}, setting $\gamma_0(\eta) = 1$ gives $\gamma_1(\eta) = \eta$ and $\gamma_u(\eta_1 + \eta_2) \equiv \sum_{v=0}^u \gamma_v(\eta_1) \wedge \gamma_{u-v}(\eta_2) \pmod 2$~\cite{Cartan54,Roby65}. For $u \ge 2$ on a monomial factor $e_A \wedge \beta$ ($|A| = d_1 \ge 1$), pairwise disjointness of $\{I_1, \dots, I_u\} \in \Pi_{D^*}(K)$ in~\eqref{eq:div-power} prevents non-empty $A$ from lying in two blocks simultaneously, giving $\gamma_u(e_A \wedge \beta) = 0$. Expanding $\alpha = \sum_{|A|=d_1} a_A e_A$ by additivity gives products $\bigwedge_\iota \gamma_{v_\iota}(a_{A_\iota} e_{A_\iota} \wedge \beta)$ with $\sum_\iota v_\iota = u$: terms with any $v_\iota \ge 2$ vanish, while terms with all $v_\iota \in \{0, 1\}$ multiply at least two factors containing $\beta$ and vanish via $\beta \wedge \beta = 0$. Hence $\gamma_u(\alpha \wedge \beta) = 0$ for all $u \ge 2$, and additivity gives $\gamma_q(\sum_{\nu=1}^{L_{\mathrm{sum}}} \omega_\nu) = \sum_{S \subseteq [L_{\mathrm{sum}}],\, |S| = q} \bigwedge_{\nu \in S} \omega_\nu = 0$ at $q = L_{\mathrm{sum}} + 1$.

Write $\tilde{Y} = \pi_{D^*}(Y)$ and $\tilde{U}_i = \pi_{D^*}(U_i)$. In the real distribution, $\gamma_q(\tilde{Y} + \sum_{i=1}^n s_i \tilde{U}_i) = \gamma_q(\pi_{D^*}(E)) = 0$, giving on every $(q D^*)$-subset $K \subseteq [m]$ the relation
\[
  \gamma_{q, K}(\tilde{Y}) + \sum_{1 \le |T| \le \min(q, n)} \Bigl(\prod_{i \in T} s_i\Bigr)\, C_{T, K}(\tilde{Y}, \tilde{\matU}) \;=\; 0 \pmod 2,
\]
where $C_{T, K}$ sums $(\gamma_{u_0}(\tilde{Y}) \wedge \bigwedge_{i \in T} \gamma_{u_i}(\tilde{U}_i))_K$ over $u_0 + \sum_{i \in T} u_i = q$ with $u_i \ge 1$ and $u_0 \le q - 1$. Over $\FF_2$, $\gamma_{u, J}(\eta)$ and disjoint exterior products on subsets of $K$ of size $q D^*$ are computed by enforcing canonical minimum-element ordering $\min(I_1) < \dots < \min(I_u)$ via ranked subset convolution in $O(q^2 (D^*)^2 2^{q D^*})$ bit operations per monomial column, or $O(N_{\mathrm{mon}} q^2 (D^*)^2 2^{q D^*})$ across all $N_{\mathrm{mon}}$ columns.

When $L_{\mathrm{sum}} \le \min(\frac{1}{3} D^*, c_0 \log(m / D^*))$ with $m = \Omega(n)$ and $D^* = n^{o(1)}$, we have $2 S_0 \binom{q D^*}{D^*} + q D^* \binom{m}{D^*-1} \le \binom{m}{D^*}$ for $S_0 = 2^q(N_{\mathrm{mon}} + n)$ at large $n$, with $2^{q D^*} = (m / D^*)^{O(D^*)} = \poly(M)$ and $N_{\mathrm{mon}} \le n^q = \poly(M)$. Deterministically construct $S_0$ subsets $K_1, \dots, K_{S_0} \subseteq [m]$ of size $q D^*$ by greedily selecting at step $r \in [S_0]$ any $q$ pairwise disjoint $D^*$-subsets $I_{r,1}, \dots, I_{r,q} \in \binom{[m]}{D^*} \setminus \bigcup_{r' < r} \binom{K_{r'}}{D^*}$ and setting $K_r = \bigsqcup_{u=1}^q I_{r,u}$. In the uniform distribution, where $\tilde{Y} = \tilde{R} \sample \Lambda^{D^*}(\FF_2^m)$ is independent of $\tilde{\matU}$, fix $\tilde{\matU}$ and any candidate vector $\vecw \in \FF_2^{N_{\mathrm{mon}}}$. Conditioned on all coefficients of $\tilde{R}$ inside $\bigcup_{r' < r} \binom{K_{r'}}{D^*}$ and all remaining $D^*$-subsets of $K_r$ outside $\{I_{r,1}, \dots, I_{r,q}\}$, the $q$ bits $(c_{I_{r,1}}(\tilde{R}), \dots, c_{I_{r,q}}(\tilde{R}))$ are independent $\Ber(1/2)$ variables, and $\Phi_{\vecw, K_r}(\tilde{R}, \tilde{\matU}) = \gamma_{q, K_r}(\tilde{R}) + \sum_T w_T C_{T, K_r}(\tilde{R}, \tilde{\matU})$ restricts to a non-zero degree-$q$ polynomial in $\RM(q, q)$ with leading term $\prod_{u=1}^q c_{I_{r,u}}(\tilde{R})$, vanishing with conditional probability at most $1 - 2^{-q}$. Union-bounding over all $2^{N_{\mathrm{mon}}}$ candidates $\vecw$ gives $\Pr_{\tilde{R}}[\exists \vecw : \Phi_{\vecw, K_r} = 0\,\forall r \in [S_0]] \le 2^{N_{\mathrm{mon}}}(1 - 2^{-q})^{S_0} \le 2^{-\Omega(n)}$. For general $L_{\mathrm{sum}}$, forming and solving $O(N_{\mathrm{mon}})$ equations costs $\poly(N_{\mathrm{mon}}, 2^{q D^*}) = 2^{O(L_{\mathrm{sum}}(\log n + D^*))}$.

For Item~2, take any collection $\SSS = \{I^{(1)}, \dots, I^{(r)}\}$ of $0 \le r \le L_{\mathrm{sum}}$ distinct subsets of $[m]$ of size $|I^{(\nu)}| \le D^* = h_{\mathrm{mask}} d^*$. Partition each $I^{(\nu)} = I^{(\nu)}_1 \sqcup \dots \sqcup I^{(\nu)}_{h_{\mathrm{mask}}}$ into $h_{\mathrm{mask}}$ pairwise disjoint blocks of size $|I^{(\nu)}_\tau| \le d^*$. Because $0 \in \RM(d^*, m)$ and $\vecx^{I^{(\nu)}_\tau} \in \RM(d^*, m)$ lie in the support of $\Unif(\RM(d^*, m))$, setting $Q_{\nu,\tau}(\vecx) = \vecx^{I^{(\nu)}_\tau}$ for $1 \le \nu \le r$ and $Q_{\nu,\tau}(\vecx) = 0$ for $r < \nu \le L_{\mathrm{sum}}$ produces $E(\vecx) = \sum_{\nu=1}^r \vecx^{I^{(\nu)}}$, whose coefficient vector is $\vecone_{\SSS} \in \FF_2^{M(D^*, m)}$. Thus $\mathrm{supp}(\Coeff(\EEE_{\RM}))$ contains the entire radius-$L_{\mathrm{sum}}$ Hamming ball in $\FF_2^{M(D^*, m)}$, which is an information set of $\RM(L_{\mathrm{sum}}, M(D^*, m))$ by Lemma~\ref{thm:triangular-lattice}(1). Hence no non-zero multilinear polynomial over $\FF_2$ of degree at most $L_{\mathrm{sum}}$ in all $M(D^*, m)$ coefficients vanishes identically on $\mathrm{supp}(\Coeff(\EEE_{\RM}))$.
\end{proof}

Theorem~\ref{thm:pfaffian-lpn} explains why $L_{\mathrm{sum}}$ must grow with $n$: keeping $p$ bounded away from $1/2$ requires $h_{\mathrm{mask}} \ge \log L_{\mathrm{sum}} - O(1)$, while bounded $L_{\mathrm{sum}} = O(1)$ is broken in polynomial time by $\gamma_{L_{\mathrm{sum}}+1}$. Setting $L_{\mathrm{sum}} = \Theta(\log^3 n)$ and $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$ raises divided-power linearization to $2^{\Theta(\log^4 n)}$ while keeping $h_{\mathrm{mask}} = \Theta(\log\log n)$.

\paragraph{Bias versus Low-Rank Structure.}
Inverse theorems for Reed--Muller codes by Kaufman and Lovett~\cite{KL08}, Green and Tao~\cite{GT09}, and Bhowmick and Lovett~\cite{BhL15} prove that any degree-$D^*$ Boolean polynomial with constant evaluation bias $1 - 2p$ can be expressed as a function of a bounded number of lower-degree polynomials. Our noise $E$ possesses this low-rank decomposition explicitly by construction. In $\DPRMLPN$, however, the adversary observes only the affine coset $E + \mathrm{span}\{U_1, \dots, U_n\}$, almost all of whose $2^n - 1$ other elements are unbiased, and must locate the structured element inside that coset. The annihilator-syzygy and divided-power attacks above are direct algebraic methods for doing so, and we know of no way to turn the structure theorems into a faster distinguisher.

\paragraph{Relation to Broken Reed--Muller and Code-Based Schemes.}
Sidelnikov's Reed--Muller McEliece cryptosystem~\cite{Sid94} was broken by Minder and Shokrollahi~\cite{MS07} and in polynomial time by Chizhov and Borodin~\cite{CB14}. Bogdanov and Lee's code-based homomorphic encryption candidate~\cite{BoL11} was broken via Schur-product distinguishers~\cite{GOT12}, and polynomial-reconstruction encryption~\cite{KY01} was broken by Coron~\cite{Cor04}. In each of those systems, a hidden algebraic code or secret evaluation locus is disguised inside a public generator matrix, and structural invariants such as minimum-weight codewords, square codes, or error-locator ideals uncover the secret code. By contrast, in $\DPRMLPN$ the code $\RM(D^*, m)$ is public and unscrambled, the secret $\matS'$ is a standard linear LPN secret, and algebraic structure resides solely in the additive noise $\matE$, placing $\DPRMLPN$ in the structured-noise LPN lineage of Arora and Ge~\cite{AG11}, Briaud and {\O}ygarden~\cite{BO23}, Steiner~\cite{Ste24}, Cueto Noval \etal~\cite{NMSU25}, and Chen, Ji, and Li~\cite{CJL26}.

\subsection{Alternative Masking and Compression Designs}
\label{subsec:alt-designs}

We record three alternative designs that fail against the algebraic attacks above and motivate our construction choices in Section~\ref{sec:construction}.

\paragraph{Decision-Tree Masks.}
A multiplexer mask $E_{\mathrm{mux}} = T_0 + P_{\mathrm{root}}(T_0 + T_1)$ with $1 \le \deg(P_{\mathrm{root}}) < D$ and $\max(\deg(T_0), \deg(T_1)) \le D - \deg(P_{\mathrm{root}})$ has homogeneous degree-$D$ part equal to a single exterior product $\pi_{\deg(P_{\mathrm{root}})}(P_{\mathrm{root}}) \wedge \pi_{D - \deg(P_{\mathrm{root}})}(T_0 + T_1)$, so $\gamma_2(\pi_D(E_{\mathrm{mux}})) = 0$ and Theorem~\ref{thm:pfaffian-lpn}(1) breaks it in polynomial time at $L_{\mathrm{sum}} = 1$.

\paragraph{Unmasked Quadratic Majorities.}
If, for some fixed randomness vector $\vecrho_0$, the noise $E_j(\cdot, \vecrho_0)$ has degree at most $1$ in the ciphertext variables while the gate computes $\Maj_3(y_1, y_2, y_3)$, then $E_j(\cdot, \vecrho_0)$ vanishes under $\pi_2$ in the ciphertext variables, whereas $\omega_{\mathrm{core}} = \pi_2(\Maj_3(y_1, y_2, y_3)) = (y_1 + y_3) \wedge (y_2 + y_3) \in \Lambda^2(\FF_2^{2n})$ is a decomposable $2$-form of rank $2$ annihilated by the $4 \times 4$ submatrix Pfaffians $\gamma_2(\omega_{\mathrm{core}}) = 0$. Consequently, $\gamma_2(\pi_2(P_j(\cdot, \vecrho_0) + \sum_{i=1}^n S'_{i,j} U_i(\cdot, \vecrho_0))) = 0$ produces noiseless quadratic equations in column $j$ of $\matS'$ that linearize over $\binom{n+1}{2}$ monomials $\{S'_{i,j}, S'_{i,j} S'_{i',j}\}$ in polynomial time by Theorem~\ref{thm:pfaffian-lpn}(1) at $L_{\mathrm{sum}} = 1$.

\paragraph{Compressed and Black-Box Keys.}
Replacing explicit ANF tables by compact representations introduces direct distinguishing or key-recovery channels:
\begin{itemize}
  \item If the $M_0$ zero-ciphertext rows of a table are expanded linearly from an $N_{\mathrm{up}}$-row LPN table with $M_0 \ge N_{\mathrm{up}} + n + \Omega(n)$, a public left annihilator of the expansion matrix eliminates the noise and leaves a full-rank noiseless linear system in the secret.
  \item If $\matU$ and $\matP$ are published as polynomial-width matrix branching programs randomized via Kilian's construction~\cite{Kilian88} and crossing a balanced variable cut $c_{\mathrm{cut}} = O(1)$ times, invertible randomizers cancel across each cut crossing and bound the communication-matrix rank by $W_{\mathrm{mbp}}^{c_{\mathrm{cut}}}$, distinguishing $P_j \xor U_i$ from $P_j$ under direct-sum independence.
  \item If keys are encoded homomorphically into a finite abelian group equipped with a public threshold or decoding oracle, Blum--Luby--Rubinfeld linearity testing~\cite{BLR93} over $\FF_2^s$ or heavy-Fourier extraction over $\ZZ_q^s$ recovers linear equations in the secret: over $\ZZ_q^s$ with $d = \gcd(a_1(\vecx),\allowbreak \dots,\allowbreak a_s(\vecx), q)$ and $q' = q / d \ge 3$, the threshold character places Fourier weight $> 2(2/\pi)^2 = 8/\pi^2 > 0.81$ on $\{\pm\veca(\vecx) \bmod q\}$, uniquely identifying $\pm\veca(\vecx)$ in $\poly(s, \log q)$ queries.
\end{itemize}

\section{Homomorphic Encryption from Product Reed--Muller LPN}
\label{sec:construction}

In this section, we use $\DPRMLPN$ and low-noise binary LPN to construct the leveled scheme \SchemeLevel, its two-block variant \SchemeLevelTwoB, its linear specialization \SchemeLHE, and the unleveled FHE schemes \SchemeFHE and \SchemeBoot under circular (KDM) security. Following the leveled key-switching blueprint~\cite{Gentry09,BV11,BGV12,CGHKV25,GRV26} entirely over $\FF_2$, fresh plaintexts are encrypted under a sparse-secret LPN public key containing no Reed--Muller polynomial, and each homomorphic gate maps its inputs to a fresh $2n$-bit ciphertext under the next level's key:
\[
  (\ct_0, \ct_1)
  \xrightarrow{w_{t,j}(\vecrho)}
  \bigl(Z^{(0)}_{\cdot, j}, Z^{(1)}_{\cdot, j}\bigr)
  \xrightarrow{\sigma_{h_{\mathrm{maj}}},\,\sigma_{h'}}
  \matF_{\matS}(\vecx)
  \xrightarrow{+(\matS')^{\top}\matU+\matE}
  \ct' \in \FF_2^{2n},
\]
keeping evaluated ciphertexts at $2n$ bits and evaluated decryption cost at $O(n^2)$ bit operations across arbitrary depth.

\subsection{Ciphertext Invariant, Encryption, and Key Switching}
\label{subsec:ct-crs}

In this subsection, we define the repetition-code ciphertext invariant, sparse-secret public-key encryption, and $\DPRMLPN$-masked key-switching keys. Fix an internal dimension $n = 2^a$ with $a \ge 8$, constant majority thresholds $h_{\mathrm{maj}} = 2^{r-1} = O(1)$ and $h' = 2^{r'-1} \le h_{\mathrm{maj}}/2$ with arities $\ell = 2 h_{\mathrm{maj}} - 1$ and $\ell' = 2 h' - 1$, mask summand count $L_{\mathrm{sum}} = \ceil{a^3 / 4} = \Theta(\log^3 n)$, and product arity $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3 = 3 \log\log n + O(1)$ with marginal noise rate $p \in (0, 1/4)$ from~\eqref{eq:marginal-p} and error-rate bounds $0 < \delta_{\mathrm{mid}} < \delta_{\mathrm{inv}} < 1/4$.

Under a secret key matrix $\matS = [\vecs_1 \mid \dots \mid \vecs_n] \in \FF_2^{n_{\mathrm{in}} \times n}$, where $n_{\mathrm{in}} = n_0$ for fresh encryptions under $\matS_{\mathrm{init}}$ and $n_{\mathrm{in}} = n$ at all evaluated wires under $\matS_0, \dots, \matS_L$, we write $\mathcal{V}_\delta(\matS, b) \subseteq \FF_2^{n_{\mathrm{in}}} \times \FF_2^n$ for the set of ciphertexts $\ct = (\vecu, \vecv)$ encrypting $b \in \FF_2$ at error fraction $\delta \in \{\delta_{\mathrm{mid}}, \delta_{\mathrm{inv}}\}$ whose noisy codeword encodes $b$ via the $n$-bit repetition code:
\begin{equation}
\label{eq:phase-inv}
  \vecy_{\matS}(\ct) \;=\; \vecv + \matS^{\top}\vecu \;=\; b\vecone_n + \vece \pmod 2, \qquad \wt(\vece) \;\le\; \delta n.
\end{equation}
Retaining $\sk = (\matS_{\mathrm{init}}, \matS_L)$, decryption $\Dec(\sk, \ct)$ computes $\vecy = \vecv + \matS_{\mathrm{init}}^{\top}\vecu \bmod 2$ in $O(n_0 n)$ bit operations on a fresh ciphertext $\ct \in \FF_2^{n_0 + n}$ or $\vecy = \vecv + \matS_L^{\top}\vecu \bmod 2$ in $O(n^2)$ bit operations on an evaluated ciphertext $\ct \in \FF_2^{2n}$, and outputs $\Maj_n(\vecy) = \mathbf{1}\{\wt(\vecy) > n/2\}$, recovering $b$ whenever $\wt(\vece) < n/2$. When $n_0 > n$ as in Algorithm~\ref{alg:keygen-enc-dec}, bit length alone distinguishes fresh from evaluated ciphertexts, whereas parameterizations allowing $n_0 \le n$ dispatch by static ciphertext type or a $1$-bit tag. Flipping $(\vecu, \vecv) \mapsto (\vecu, \vecv + \vecone_n \bmod 2)$ complements the encrypted bit with identical error $\vece$, converting $\mathsf{NAND}$ outputs to $\mathsf{AND}$ at zero evaluation cost.

Fresh encryption uses the low-noise LPN public-key scheme of Alekhnovich~\cite{Alekhnovich03} in the primal normal form of Applebaum \etal~\cite{ACPS09}. Because summing a dense subset of constant-noise LPN samples would drive the coordinate error rate toward $1/2$, both the secret and the encryption randomness are sparse. Key generation samples $\matS_{\mathrm{init}} \leftarrow \Ber(p_0)^{n_0 \times n}$ ($n_0 > n$) at rate $p_0 = 1 / (4\sqrt{n_0})$, $\matA_0 \leftarrow \Unif(\FF_2^{n_0 \times n_0})$, and $\matE_0 \leftarrow \Ber(p_0)^{n_0 \times n}$, publishing $\pk = (\matA_0, \matB_0)$ where $\matB_0 = \matA_0 \matS_{\mathrm{init}} + \matE_0 \bmod 2$. The public key contains no Reed--Muller polynomial and occupies $n_0(n_0 + n)$ bits. When $n_0$ is chosen as an even power of two, $p_0 = 2^{-(\log\sqrt{n_0} + 2)}$ is dyadic and each $\Ber(p_0)$ bit uses $\log\sqrt{n_0} + 2 = O(\log n_0)$ fair random bits in the worst case, while general $n_0$ uses expected $O(1)$ fair random bits per coordinate. To encrypt $b \in \FF_2$, $\Enc(\pk, b)$ samples $\vecxi, \vece_u \leftarrow \Ber(p_0)^{n_0}$ and $\vece_v \leftarrow \Ber(p_0)^n$ in $O(n_0^2)$ bit operations and outputs $\ct_0 = (\tilde{\vecu}, \tilde{\vecv}) = (\matA_0^{\top}\vecxi + \vece_u \bmod 2,\allowbreak\; \matB_0^{\top}\vecxi + \vece_v + b\vecone_n \bmod 2) \in \FF_2^{n_0} \times \FF_2^n$.
This ciphertext decrypts directly under $\matS_{\mathrm{init}}$. Before homomorphic evaluation, an initial key-switching key $\Kin : \matS_{\mathrm{init}} \to \matS_0$ converts $\ct_0$ once into a $2n$-bit ciphertext under $\matS_0 \in \FF_2^{n \times n}$. Write $\vece_{\mathrm{fresh}} = \matE_0^{\top}\vecxi + \matS_{\mathrm{init}}^{\top}\vece_u + \vece_v \bmod 2$, $W = \wt(\vecxi) + \wt(\vece_u)$, and $B = \floor{\frac{5}{8}\sqrt{n_0}}$. Conditioned on $W = w$, $\vece_{\mathrm{fresh}}$ has the product distribution $\Ber(q_w)^n$ with $q_w = \frac{1}{2}(1 - (1 - 2p_0)^{w+1}) \le (w + 1)p_0$. For every $w \le B$, $q_w \le \frac{5}{32} + p_0 \le \delta_{\mathrm{mid}} - \gamma_0$ whenever $\delta_{\mathrm{mid}}$ exceeds $\frac{5}{32} + p_0$ by a constant $\gamma_0 > 0$, so applying the same Chernoff upper bound for every $w \le B$, averaging over $w \le B$, and adding $\Pr[W > B] \le 2^{-\Omega(\sqrt{n_0})}$ shows $\ct_0 \in \mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_{\mathrm{init}}, b)$ except with probability $2^{-\Omega(\min(\sqrt{n_0}, n))}$.

\paragraph{Key-Switching Keys.}
Each key-switching key $\Kop : \matS_{\mathrm{in}} \to \matS_{\mathrm{out}}$ on $m_{\mathsf{op}}$ variables, for $\mathsf{op} \in \{\mathrm{in}, \mathrm{ref}, \mathrm{xor}, \mathrm{nand}\}$ with $\matS_{\mathrm{out}} \in \FF_2^{n \times n}$ and gate polynomial $\matF^{\mathsf{op}}_{\matS_{\mathrm{in}}} \in \RM(D^*, m_{\mathsf{op}})^n$ defined below, samples $\matU_{\mathsf{op}} \leftarrow \Unif(\RM(D^*, m_{\mathsf{op}})^n)$ and $\matE_{\mathsf{op}} \leftarrow \EEE_{\RM}(d^*, m_{\mathsf{op}}, h_{\mathrm{mask}}, L_{\mathrm{sum}})^n$ (Definition~\ref{def:prm}) and publishes
\begin{equation}
\label{eq:table-def}
  \Kop = \bigl(\Coeff(\matU_{\mathsf{op}}), \Coeff(\matP_{\mathsf{op}})\bigr), \quad
  \Coeff(\matP_{\mathsf{op}}) = \Coeff(\matU_{\mathsf{op}})\matS_{\mathrm{out}} + \Coeff(\matF^{\mathsf{op}}_{\matS_{\mathrm{in}}}) + \Coeff(\matE_{\mathsf{op}}) \bmod 2
\end{equation}
in $(\FF_2^{M(D^*, m_{\mathsf{op}}) \times n})^2$, occupying $2 n M(D^*, m_{\mathsf{op}})$ bits. Evaluating $\ct' = (\matU_{\mathsf{op}}(\vecx), \matP_{\mathsf{op}}(\vecx)) \in \FF_2^{2n}$ at $\vecx = (\vecx_{\mathrm{ct}}, \vecrho) \in \FF_2^{m_{\mathsf{op}}}$ yields $\vecv' + \matS_{\mathrm{out}}^{\top}\vecu' = \matF^{\mathsf{op}}_{\matS_{\mathrm{in}}}(\vecx) + \matE_{\mathsf{op}}(\vecx) \bmod 2$. Thus $\Coeff(\matP_{\mathsf{op}})$ is a $\DPRMLPN$ sample under output secret $\matS_{\mathrm{out}}$, shifted by the gate polynomial $\Coeff(\matF^{\mathsf{op}}_{\matS_{\mathrm{in}}})$ of the input key. Computing~\eqref{eq:table-def} takes $\poly(n, L_{\mathrm{sum}}, M(D^*, m_{\mathsf{op}}))$ bit operations because every intermediate product in $\matF^{\mathsf{op}}$ and $\matE_{\mathsf{op}}$ has degree at most $D^*$ and multiplies in $O(M(D^*, m_{\mathsf{op}})^2)$ bit operations. Our formal definitions and standard-model security reductions sample $\matA_0$ and $\Coeff(\matU_{\mathsf{op}})$ uniformly; in the random-oracle model, expanding $\matA_0 = \XOF(\mathsf{seed}_{A_0})$ and $\Coeff(\matU_{\mathsf{op}}) = \XOF(\mathsf{seed}_U)$ from $\csp$-bit seeds compresses $|\pk|$ to $n_0 n + \csp$ bits and halves serialized table storage to $n M(D^*, m_{\mathsf{op}}) + \csp$ bits, which we use only when reporting seeded storage figures in Section~\ref{sec:eval}.

\subsection{Gate Polynomials for Refresh and Addition}
\label{subsec:unary-xor}

In this subsection, we construct the refresh polynomial $\matF^{\mathrm{ref}}$ and the addition polynomial $\matF^{\mathrm{xor}}$ and show that both have degree $h_{\mathrm{maj}} a + 1$ rather than $h_{\mathrm{maj}}(a + 1)$, because $x^2 = x$ merges repeated linear factors across sampled coordinates. Set $k_{\mathrm{maj}} = \ceil{c_{\mathrm{ind}} n / (\ell a)}$ for $c_{\mathrm{ind}} \ge 8$, so $r_{\mathrm{maj}} = \ell k_{\mathrm{maj}} a = \Theta(n)$ evaluation-randomness bits provide $k_{\mathrm{maj}}$-wise independence across all $n$ output coordinates in each of the $\ell = 2 h_{\mathrm{maj}} - 1$ sampled positions. Partition $\vecrho \in \FF_2^{r_{\mathrm{maj}}}$ into $\ell$ independent seeds $\vecalpha^{(1)}, \dots, \vecalpha^{(\ell)} \in \FF_2^{k_{\mathrm{maj}} a}$, and let $w_{t,j}(\vecrho) = w_j(\vecalpha^{(t)}) \in \FF_2^a$ be the $t$-th sampled index from~\eqref{eq:vandermonde}.

For a single ciphertext $\ct = (\vecu, \vecv) \in \FF_2^{n_{\mathrm{in}} + n}$ under $\matS \in \FF_2^{n_{\mathrm{in}} \times n}$, where $m_{\mathrm{in}} = n_0 + n + r_{\mathrm{maj}}$ for $\Kin : \matS_{\mathrm{init}} \to \matS_0$ and $m_{\mathrm{ref}} = 2n + r_{\mathrm{maj}} = \Theta(n)$ at all evaluated levels $\tau \ge 1$, identify $[n] \cong \FF_2^a$, set $\vecx_{\mathrm{ref}} = (\vecu, \vecv, \vecrho)$, and define $Z_{t,j}(\matS; \vecu, \vecv, \vecrho) = \sum_{\veci \in \FF_2^a} (v_{\veci} + \pair{\vecu}{\vecs_{\veci}})\,\Ind_{\veci}(w_{t,j}(\vecrho))$.
The refresh polynomial $F^{\mathrm{ref}}_{\matS,j}(\vecx_{\mathrm{ref}}) = \sigma_{h_{\mathrm{maj}}}(Z_{1,j}, \dots, Z_{\ell,j})$ reduces the error fraction from $\delta_{\mathrm{inv}}$ to $\delta_{\mathrm{mid}}$, with $\matF^{\mathrm{in}}_{\matS_{\mathrm{init}}} := \matF^{\mathrm{ref}}_{\matS_{\mathrm{init}}}$ for $\Kin$. For two $2n$-bit ciphertexts $\ct_0 = (\vecu_0, \vecv_0)$ and $\ct_1 = (\vecu_1, \vecv_1)$ under $\matS \in \FF_2^{n \times n}$, set $\vecx_{\mathrm{xor}} = (\vecu_0, \vecv_0, \vecu_1, \vecv_1, \vecrho)$ on $m_{\mathrm{xor}} = 4n + r_{\mathrm{maj}} = \Theta(n)$ variables, sample both inputs at the shared indices $w_{t,j}(\vecrho)$ via $Z^{(\iota)}_{t,j} = Z_{t,j}(\matS; \vecu_\iota, \vecv_\iota, \vecrho)$, and define
\begin{equation}
\label{eq:fxor}
  F^{\mathrm{xor}}_{\matS,j}(\vecx_{\mathrm{xor}}) \;=\; \sigma_{h_{\mathrm{maj}}}\bigl(Z^{(0)}_{1,j}, \dots, Z^{(0)}_{\ell,j}\bigr) + \sigma_{h_{\mathrm{maj}}}\bigl(Z^{(1)}_{1,j}, \dots, Z^{(1)}_{\ell,j}\bigr) \pmod 2.
\end{equation}

\begin{proposition}[Exact Degree of Refresh and Addition]
\label{prop:xor-deg}
\lean{prop\_xor\_deg}
For $\ell = 2^r - 1$, $h_{\mathrm{maj}} = 2^{r-1}$, and every coordinate $j \in [n]$, every secret matrix $\matS \in \FF_2^{n_{\mathrm{in}} \times n}$ satisfies $\deg(F^{\mathrm{ref}}_{\matS,j}) = h_{\mathrm{maj}} a + 1$ in $\BBB_{n_{\mathrm{in}} + n + r_{\mathrm{maj}}}$ with $F^{\mathrm{ref}}_{\matS,j}(\ct, \vecrho) = \Maj_\ell(\vecy_{\matS}(\ct)[w_{\cdot, j}(\vecrho)])$, and every secret matrix $\matS \in \FF_2^{n \times n}$ satisfies $\deg(F^{\mathrm{xor}}_{\matS,j}) = h_{\mathrm{maj}} a + 1$ in $\BBB_{m_{\mathrm{xor}}}$ with $F^{\mathrm{xor}}_{\matS,j}(\ct_0, \ct_1, \vecrho) = \Maj_\ell(\vecy_{\matS}(\ct_0)[w_{\cdot, j}(\vecrho)]) \xor \Maj_\ell(\vecy_{\matS}(\ct_1)[w_{\cdot, j}(\vecrho)])$.
\end{proposition}

\begin{proof}[\proofof{Proposition~\ref{prop:xor-deg}}]
For each $t \in [\ell]$ and $j \in [n]$, expand $\Ind_{\veci}(w_{t,j}(\vecrho)) = \prod_{\beta=1}^a (w_{t,j,\beta}(\vecrho) + 1 + i_\beta)$ into $\sum_{R \subseteq [a]} W_{t,j,R}(\vecrho) \prod_{\beta \notin R} (1 + i_\beta)$, where $W_{t,j,R}(\vecrho) = \prod_{\beta \in R} w_{t,j,\beta}(\vecrho)$ has degree $|R|$ in $\vecrho$ by Lemma~\ref{lem:vandermonde}. Substituting into $Z_{t,j}(\matS; \vecu, \vecv, \vecrho)$ gives
\[
  Z_{t,j}(\matS; \vecu, \vecv, \vecrho) \;=\; L_{\matS,[a]}(\vecu, \vecv)\, W_{t,j,[a]}(\vecrho) \;+\; \sum_{R \subsetneq [a]} L_{\matS,R}(\vecu, \vecv)\, W_{t,j,R}(\vecrho),
\]
where each $L_{\matS,R}(\vecu, \vecv) = \sum_{\veci \in \FF_2^a} (v_{\veci} + \pair{\vecu}{\vecs_{\veci}})\prod_{\beta \notin R}(1 + i_\beta) \bmod 2$ has degree at most $1$ in $(\vecu, \vecv)$ and is independent of $t$. In any $h_{\mathrm{maj}}$-fold product $\prod_{u=1}^{h_{\mathrm{maj}}} Z_{t_u, j}$, expand over choices $R_1, \dots, R_{h_{\mathrm{maj}}} \subseteq [a]$ where $g \in [0, h_{\mathrm{maj}}]$ indices satisfy $R_u \subsetneq [a]$ ($|R_u| \le a - 1$) and $h_{\mathrm{maj}} - g$ indices satisfy $R_u = [a]$. When $g = 0$, all $h_{\mathrm{maj}}$ factors share $L_{\matS,[a]}(\vecu, \vecv)$, collapsing in $\BBB_m$ via $L_{\matS,[a]}^{h_{\mathrm{maj}}} \equiv L_{\matS,[a]}$ to $(\vecu, \vecv)$-degree $1$ and $\vecrho$-degree $h_{\mathrm{maj}} a$, for total degree at most $h_{\mathrm{maj}} a + 1$. When $1 \le g \le h_{\mathrm{maj}}$, the $h_{\mathrm{maj}} - g$ top-randomness factors contribute at most one factor of $L_{\matS,[a]}$, while the $g$ remaining factors contribute $(\vecu, \vecv)$-degree at most $g$ and $\vecrho$-degree at most $g(a - 1)$, giving total degree at most $(h_{\mathrm{maj}} - g)a + g(a - 1) + \min(h_{\mathrm{maj}}, g + 1) \le h_{\mathrm{maj}} a + 1$. For exactness, since $\vecalpha^{(1)}, \dots, \vecalpha^{(\ell)}$ occupy disjoint variable blocks and $w_{t,j}(\vecalpha^{(t)}) = \alpha^{(t)}_0 + \dots$ contains the independent variables $(\alpha^{(t)}_{0,1}, \dots, \alpha^{(t)}_{0,a})$, the product $\prod_{t=1}^{h_{\mathrm{maj}}} \prod_{\beta=1}^a \alpha^{(t)}_{0,\beta}$ appears solely in the $A = [h_{\mathrm{maj}}]$, $g = 0$ summand with non-zero linear multiplier $L_{\matS,[a]}(\veczero, \vecv) = \sum_{\veci} v_{\veci}$, and $L^{(0)}_{\matS,[a]} + L^{(1)}_{\matS,[a]}$ in~\eqref{eq:fxor}, establishing $\deg(F^{\mathrm{ref}}_{\matS,j}) = \deg(F^{\mathrm{xor}}_{\matS,j}) = h_{\mathrm{maj}} a + 1$. Lemma~\ref{lem:lucas-maj} gives functional correctness.
\end{proof}

\subsection{Multiplication Gate and Two-Block Index Encoding}
\label{subsec:nand-deg}

In this subsection, we construct the NAND polynomial $\matF^{\mathrm{nand}}$, calibrate the even factor degree $d^*$, prove that for any fixed $\delta \in (0, 1/4)$, sampled majorities that succeed with probability greater than $1/2$ on every ciphertext with at most $\delta n$ errors under uniform full-cube randomness require degree $\Omega(\log n)$, and show how two-block one-hot index encoding lowers $\log M$ from $\Theta(\log^2 n)$ to $\Theta(\log n \log\log n)$. Before evaluating NAND, each input at error fraction $\delta_{\mathrm{inv}}$ is refreshed via $\Kref$ to an intermediate key $\matS_{\mathrm{mid}} \in \FF_2^{n \times n}$ at error fraction $\delta_{\mathrm{mid}} < \delta_{\mathrm{inv}}$, allowing $\Knand$ to use smaller arity $\ell' = 2 h' - 1$ with $h' \le h_{\mathrm{maj}}/2$.

Set $k_{\mathrm{nand}} = \ceil{c_{\mathrm{ind}} n / (\ell' a)}$ and $r_{\mathrm{nand}} = \ell' k_{\mathrm{nand}} a = \Theta(n)$. On refreshed $2n$-bit ciphertexts $\ct'_0 = (\vecu'_0, \vecv'_0)$ and $\ct'_1 = (\vecu'_1, \vecv'_1)$ under $\matS_{\mathrm{mid}}$ and evaluation randomness $\vecrho \in \FF_2^{r_{\mathrm{nand}}}$, let $w'_{1,j}(\vecrho),\allowbreak \dots,\allowbreak w'_{\ell',j}(\vecrho) \in \FF_2^a$ denote $\ell'$ shared indices on $\vecx_{\mathrm{nand}} = (\ct'_0, \ct'_1, \vecrho) \in \FF_2^{m_{\mathrm{nand}}}$ with $m_{\mathrm{nand}} = 4n + r_{\mathrm{nand}}$. Setting $\tilde{Z}^{(\iota)}_{t,j} = Z_{t,j}(\matS_{\mathrm{mid}}; \vecu'_\iota, \vecv'_\iota, \vecrho)$, define
\begin{equation}
\label{eq:fnand}
  F^{\mathrm{nand}}_{\matS_{\mathrm{mid}}, j}(\vecx_{\mathrm{nand}}) \;=\; 1 + \sigma_{h'}\bigl(\tilde{Z}^{(0)}_{1,j}, \dots, \tilde{Z}^{(0)}_{\ell',j}\bigr)\,\sigma_{h'}\bigl(\tilde{Z}^{(1)}_{1,j}, \dots, \tilde{Z}^{(1)}_{\ell',j}\bigr) \pmod 2.
\end{equation}

\begin{lemma}[Multilinear Degree Bound for Shared-Randomness NAND]
\label{lem:pigeonhole-deg}
\lean{lem\_pigeonhole\_deg}
Let $\ell' = 2 h' - 1$. Over $\BBB_{m_{\mathrm{nand}}}$, the polynomial~\eqref{eq:fnand} satisfies $\deg(F^{\mathrm{nand}}_{\matS_{\mathrm{mid}}, j}) \le \ell' a + 2 h' = (2 h' - 1) a + 2 h'$. In particular, whenever $h' \le h_{\mathrm{maj}} / 2$ and $a \ge h_{\mathrm{maj}} - 1$, we have $\deg(F^{\mathrm{nand}}_{\matS_{\mathrm{mid}}, j}) \le h_{\mathrm{maj}} a + 1$.
\end{lemma}

\begin{proof}[\proofof{Lemma~\ref{lem:pigeonhole-deg}}]
Expanding both $\sigma_{h'}$ factors sums over pairs of $h'$-subsets $A, B \subseteq [\ell']$:
\[
  \sigma_{h'}\bigl(\tilde{Z}^{(0)}_{\cdot, j}\bigr)\,\sigma_{h'}\bigl(\tilde{Z}^{(1)}_{\cdot, j}\bigr)
  = \sum_{|A| = |B| = h'}
  \Bigl(\prod_{t \in A \setminus B} \tilde{Z}^{(0)}_{t,j}\Bigr)
  \Bigl(\prod_{t \in B \setminus A} \tilde{Z}^{(1)}_{t,j}\Bigr)
  \Bigl(\prod_{t \in A \cap B} \tilde{Z}^{(0)}_{t,j} \tilde{Z}^{(1)}_{t,j}\Bigr).
\]
Since $|A| + |B| = 2 h' > 2 h' - 1 = \ell'$, the pigeonhole principle forces $|A \cap B| \ge 1$ and $|A \cup B| \le \ell'$. At every shared position $t \in A \cap B$, both inputs query the same index $w'_{t,j}(\vecrho)$, so $\Ind_{\veci}(w'_{t,j}(\vecrho))\,\Ind_{\veci'}(w'_{t,j}(\vecrho))$ vanishes for $\veci \neq \veci'$ and collapses via $f^2 \equiv f$ to $\Ind_{\veci}(w'_{t,j}(\vecrho))$ of $\vecrho$-degree at most $a$ for $\veci = \veci'$. Across $A \cup B$, $\vecrho$ variables contribute degree at most $|A \cup B| \cdot a \le \ell' a$, while the $2 h'$ linear ciphertext factors contribute degree at most $2 h'$, giving $\deg(F^{\mathrm{nand}}_{\matS_{\mathrm{mid}}, j}) \le (2 h' - 1) a + 2 h' \le h_{\mathrm{maj}} a + 1$ for $h' \le h_{\mathrm{maj}}/2$ and $a \ge h_{\mathrm{maj}} - 1$.
\end{proof}

To satisfy $\max(\deg(\matF^{\mathrm{ref}}), \deg(\matF^{\mathrm{xor}}), \deg(\matF^{\mathrm{nand}})) \le D^*$ while avoiding both the low-degree noise attack of Theorem~\ref{thm:flattening}(1) and the odd-degree partial-derivative attack of Theorem~\ref{thm:flattening}(2), we set the \emph{even} factor degree
\begin{equation}
\label{eq:dstar}
  d^* \;=\; \max\!\left(8,\; 2\left\lceil \frac{h_{\mathrm{maj}} a + 1}{2 h_{\mathrm{mask}}} \right\rceil\right) \;\ge\; 8, \qquad D^* \;=\; h_{\mathrm{mask}} d^*.
\end{equation}
Because constant $h_{\mathrm{maj}} = O(1)$ suffices for noise reduction via majority decoding and $h_{\mathrm{mask}} = \Theta(\log\log n)$ cancels in $D^* = h_{\mathrm{mask}} d^* = h_{\mathrm{maj}} a + O(\log\log n) = \Theta(\log n)$, the table size satisfies $\log M(D^*, m_{\mathsf{op}}) = \Theta(\log^2 n)$ at evaluated levels, and for $\Kin$ whenever $n_0 = n^{O(1)}$. For $h_{\mathrm{maj}} \le 8$ and every $a \ge 8$, and for any constant $h_{\mathrm{maj}}$ once $a$ is sufficiently large,~\eqref{eq:dstar} satisfies $4 \le d^* \le a$ as required by Assumption~\ref{asm:prm}. The next proposition shows that $\Omega(\log n)$ gate degree is necessary for any sampled majority meeting the per-input correctness hypothesis of Proposition~\ref{prop:maj-deg-lb} at fixed $\delta \in (0, 1/4)$ under uniform full-cube randomness $\vecrho \sample \FF_2^{r_{\mathrm{rand}}}$, motivating two-block one-hot index encoding below.

\begin{proposition}[Degree Lower Bound Under Uniform Evaluation Randomness]
\label{prop:maj-deg-lb}
\lean{prop\_maj\_deg\_lb\_paper}
Let $n = 2^a$, let $\ell \ge 3$ be odd, and let $w_{1,j}, \dots, w_{\ell,j} : \FF_2^{r_{\mathrm{rand}}} \to \FF_2^a$ be arbitrary (possibly non-linear) index maps. If $F_{\matS,j}(\vecu, \vecv, \vecrho) = \Maj_\ell(\vecy_{\matS}(\vecu, \vecv)[w_{\cdot,j}(\vecrho)])$ recovers the encrypted bit with probability strictly greater than $1/2$ over $\vecrho \leftarrow \Unif(\FF_2^{r_{\mathrm{rand}}})$ on every ciphertext of error rate at most $\delta \in (0, 1/4)$, then $\deg(F_{\matS,j}) \ge a - \log(1/\delta) - 1$ in $\BBB_{2n + r_{\mathrm{rand}}}$. Consequently, for any fixed $\delta \in (0, 1/4)$, any key-switching table~\eqref{eq:table-def} on $m = \Omega(n)$ variables with $D^* \ge \deg(F_{\matS,j})$ satisfies $\log M(D^*, m) = \Omega(\log^2 n)$.
\end{proposition}

\begin{proof}[\proofof{Proposition~\ref{prop:maj-deg-lb}}]
Set $\vecu = \veczero_n$ so $\vecy_{\matS}(\veczero_n, \vecv) = \vecv \in \FF_2^n$, and let $\mu_{\veci} = \frac{1}{\ell}\sum_{t=1}^\ell \Pr_{\vecrho}[w_{t,j}(\vecrho) = \veci]$, so $\sum_{\veci \in \FF_2^a} \mu_{\veci} = 1$. By Markov's inequality, $B_{\mathrm{high}} = \{\veci \in \FF_2^a : \mu_{\veci} > \frac{2}{\delta n}\}$ satisfies $|B_{\mathrm{high}}| < \frac{\delta}{2} n \le \delta n$, so $\vecv^* = \vecone_{\FF_2^a \setminus B_{\mathrm{high}}}$ is a valid encryption of $b = 1$ with error weight $|B_{\mathrm{high}}| \le \delta n$. Correctness above probability $1/2$ forces $G(\vecv, \vecrho) := F_{\matS,j}(\veczero_n, \vecv, \vecrho)|_{v_{\veci}=0\,\forall \veci \in B_{\mathrm{high}}}$ to satisfy $\Pr_{\vecrho}[G(\vecv^*, \vecrho) = 1] > 1/2$ while $G(\veczero, \vecrho) \equiv 0$. Pick a minimal non-empty subset $S^* \subseteq \FF_2^a \setminus B_{\mathrm{high}}$ such that $g_{S^*}(\vecrho) := G(\vecone_{S^*}, \vecrho)$ is not the zero polynomial in $\BBB_{r_{\mathrm{rand}}}$. Minimality forces $g_{S^*}(\vecrho)$ to equal the exact ANF coefficient of $\prod_{\veci \in S^*} v_{\veci}$ in $G(\vecv, \vecrho)$, so $1 \le |S^*| \le \ell$ and $\deg(F_{\matS,j}) \ge |S^*| + \deg_{\vecrho}(g_{S^*})$. Furthermore, $g_{S^*}(\vecrho) = \Maj_\ell(\vecone_{S^*}[w_{\cdot,j}(\vecrho)]) = 1$ requires at least $h = (\ell + 1)/2$ sampled indices to land in $S^*$, so Markov's inequality gives $\Pr_{\vecrho}[g_{S^*}(\vecrho) = 1] \le \frac{1}{h}\sum_{t=1}^\ell \Pr[w_{t,j}(\vecrho) \in S^*] = \frac{\ell}{h}\sum_{\veci \in S^*} \mu_{\veci} \le \frac{4 |S^*|}{\delta 2^a}$. By the minimum distance of $\RM(\deg_{\vecrho}(g_{S^*}), r_{\mathrm{rand}})$, $2^{-\deg_{\vecrho}(g_{S^*})} \le \Pr_{\vecrho}[g_{S^*}(\vecrho) = 1] \le \frac{4|S^*|}{\delta 2^a}$, whence $\deg(F_{\matS,j}) \ge a - \log(1/\delta) + (|S^*| - \log |S^*| - 2) \ge a - \log(1/\delta) - 1$ since $k - \log k - 2 \ge -1$ for all integers $k \ge 1$.
\end{proof}

\begin{proposition}[Two-Block One-Hot Index Encoding]
\label{prop:two-block}
\lean{prop\_two\_block, prop\_two\_block\_tables}
Factor $[n] \cong [n_1] \times [n_2]$ with $n_1 = 2^{\ceil{a/2}}$ and $n_2 = 2^{\floor{a/2}}$, and encode each sampled coordinate via a pair of one-hot vectors drawn uniformly from the one-hot product support $\mathcal{R}_{\mathsf{op},\mathrm{2blk}} \subsetneq \FF_2^{r_{\mathsf{op},\mathrm{2blk}}}$, with $r_{\mathsf{op},\mathrm{2blk}} = \ell n(n_1 + n_2)$ for $\mathsf{op} \in \{\mathrm{in}, \mathrm{ref}, \mathrm{xor}\}$ and $r_{\mathrm{nand,2blk}} = \ell' n(n_1 + n_2)$, across $m_{\mathrm{in,2blk}} = n_0 + n + \ell n(n_1 + n_2)$, $m_{\mathrm{ref,2blk}} = 2n + \ell n(n_1 + n_2)$, $m_{\mathrm{xor,2blk}} = 4n + \ell n(n_1 + n_2)$, and $m_{\mathrm{nand,2blk}} = 4n + \ell' n(n_1 + n_2)$ variables, so $m_{\mathsf{op},\mathrm{2blk}} = \Theta(n^{1.5})$ at evaluated levels. Each coordinate indicator then has degree $2$ instead of $a$, lowering the multilinear gate degrees to $\deg(F^{\mathrm{ref}}), \deg(F^{\mathrm{xor}}) \le 3 h_{\mathrm{maj}} = O(1)$ and $\deg(F^{\mathrm{nand}}) \le 6 h' = O(1)$. With $L_{\mathrm{sum}} = \ceil{a^3 / 4}$ and $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$, setting the even factor degree $d^*_{\mathrm{2blk}} = 2\max\bigl(d_0 / 2, \ceil{\max(3 h_{\mathrm{maj}}, 6 h') / (2 h_{\mathrm{mask}})}\bigr) \ge 4$, with $d_0 = 4$ for one fixed circuit or $d_0 = 8$ for adaptive key reuse and multi-hop FHE (Theorem~\ref{thm:univ-closure}), defines \SchemeLevelTwoB with $D^*_{\mathrm{2blk}} = h_{\mathrm{mask}} d^*_{\mathrm{2blk}} = \Theta(\log\log n)$ and $\log M(D^*_{\mathrm{2blk}}, m_{\mathsf{op},\mathrm{2blk}}) = \Theta(\log n \log\log n)$ at evaluated levels, and for $\Kin$ whenever $n_0 = n^{O(1)}$.
\end{proposition}

\begin{proof}[\proofof{Proposition~\ref{prop:two-block}}]
Write $a_1 = \ceil{a/2}$, $a_2 = \floor{a/2}$, $n_1 = 2^{a_1}$, and $n_2 = 2^{a_2}$ so $n_1 n_2 = n$ and $n_1 + n_2 = \Theta(\sqrt{n})$. Representing each of the $\ell$ (or $\ell'$ for $\mathrm{nand}$) sampled coordinates for each output $j \in [n]$ by two one-hot vectors $(\vecr^{(1)}_{t,j}, \vecr^{(2)}_{t,j}) \in \FF_2^{n_1} \times \FF_2^{n_2}$ sampled uniformly from the one-hot product domain $\mathcal{R}_{\mathsf{op},\mathrm{2blk}} \subsetneq \FF_2^{r_{\mathsf{op},\mathrm{2blk}}}$ of cardinality $n^{\ell n}$ (or $n^{\ell' n}$) across $r_{\mathsf{op},\mathrm{2blk}} = \Theta(n^{1.5})$ variables replaces $\Ind_{\veci}(w_{t,j}(\vecrho))$ by $r^{(1)}_{t,j,i_1} r^{(2)}_{t,j,i_2}$ of degree $2$ while providing full $n$-wise independence across output coordinates $j \in [n]$. Over $\BBB_{m_{\mathsf{op},\mathrm{2blk}}}$, each coordinate polynomial $Z^{\mathrm{2blk}}_{t,j} = \sum_{(i_1, i_2)} (v_{(i_1, i_2)} + \pair{\vecu}{\vecs_{(i_1, i_2)}})\, r^{(1)}_{t,j,i_1} r^{(2)}_{t,j,i_2}$ has total degree $3$, so $h_{\mathrm{maj}}$-fold products satisfy $\deg(F^{\mathrm{ref}}), \deg(F^{\mathrm{xor}}) \le 3 h_{\mathrm{maj}} = O(1)$, while in~\eqref{eq:fnand} any shared position $t \in A \cap B$ contributes ciphertext degree at most $2$ and selector degree at most $4$, whereas each unshared position contributes total degree $3$, giving $\deg(F^{\mathrm{nand}}) \le 3(|A \triangle B|) + 6 |A \cap B| = 6 h' = O(1)$. Because $\RM(d^*_{\mathrm{2blk}}, m_{\mathsf{op},\mathrm{2blk}})^{\perp}$ has minimum distance $2^{d^*_{\mathrm{2blk}} + 1}$, evaluations of $\RM(d^*_{\mathrm{2blk}}, m_{\mathsf{op},\mathrm{2blk}})$ are mutually independent at any set of at most $2^{d^*_{\mathrm{2blk}} + 1} - 1$ distinct points $\vecx = (\vecx_{\mathrm{ct}}, \vecrho) \in \FF_2^{m_{\mathsf{op},\mathrm{2blk}}}$, including points formed by a fixed ciphertext $\vecx_{\mathrm{ct}}$ and distinct selectors $\vecrho \in \mathcal{R}_{\mathsf{op},\mathrm{2blk}}$. With $L_{\mathrm{sum}} = \ceil{a^3/4} = \Theta(\log^3 n)$, $h_{\mathrm{mask}} = \Theta(\log \log n)$, and even $d^*_{\mathrm{2blk}} = 2\max(d_0/2, \ceil{\max(3 h_{\mathrm{maj}}, 6 h')/(2 h_{\mathrm{mask}})}) = O(1)$ for $d_0 \in \{4, 8\}$, we obtain $D^*_{\mathrm{2blk}} = h_{\mathrm{mask}} d^*_{\mathrm{2blk}} = \Theta(\log \log n)$ and $\log M(D^*_{\mathrm{2blk}}, m_{\mathsf{op},\mathrm{2blk}}) = \Theta(D^*_{\mathrm{2blk}} \log m_{\mathsf{op},\mathrm{2blk}}) = \Theta(\log n \log \log n)$ at evaluated levels, and for $\Kin$ whenever $n_0 = n^{O(1)}$.
\end{proof}

\subsection{Leveled and Unleveled FHE Constructions}
\label{subsec:full-scheme}

In this subsection, we specify the one-hop leveled scheme \SchemeLevel in Algorithms~\ref{alg:keygen-enc-dec} and~\ref{alg:eval}, introduce the multi-hop FHE schemes \SchemeFHE and \SchemeBoot, and state the circular security assumption required for unbounded depth. In \SchemeLevel, each fresh ciphertext $\ct_0 \in \FF_2^{n_0 + n}$ is first converted once via $\Kin : \matS_{\mathrm{init}} \to \matS_0$ into a $2n$-bit ciphertext under $\matS_0$, after which $L$ bounds total Boolean circuit depth: both $\mathsf{EvalXOR}$ and $\mathsf{EvalNAND}$ consume one level and output a $2n$-bit ciphertext, so a circuit of multiplicative depth $d_\times \le L$ on $\mu$ inputs reaches plaintext algebraic degree up to $\min\{\mu, 2^{d_\times}\}$ while the table degree $D^*$ remains fixed. Wires passing unchanged across level $\tau$ evaluate $\mathsf{EvalXOR}(\mathsf{K}_{\mathrm{xor},\tau}, \ct, (\veczero_n, \veczero_n))$ from $\matS_{\tau-1}$ to $\matS_\tau$, so \SchemeLevel is one-hop with final outputs under $\matS_L$. For depth-$L$ $\FF_2$-linear circuits, including any $B$-input linear form compiled as a balanced binary XOR tree of depth $L = \ceil{\log B}$, retaining only $\Kin$ and $\{\mathsf{K}_{\mathrm{xor},\tau}\}_{\tau=1}^L$ defines \SchemeLHE, with outputs decrypted under $\matS_L$. We write $\mathcal{R}_{\mathrm{maj}} \subseteq \FF_2^{r_{\mathrm{maj}}}$ and $\mathcal{R}_{\mathrm{nand}} \subseteq \FF_2^{r_{\mathrm{nand}}}$ for the evaluation-randomness domains, equal to $\FF_2^{r_{\mathrm{maj}}}$ and $\FF_2^{r_{\mathrm{nand}}}$ under binary index encoding and to the one-hot domains of Proposition~\ref{prop:two-block} under two-block index encoding.

\begin{algorithm}[!ht]
\caption{Key generation, encryption, and decryption of \SchemeLevel.}
\label{alg:keygen-enc-dec}
\scriptsize
\noindent\lean{paperKeyGen, paperEnc, paperDec}\par\vspace{2pt}
\begin{algorithmic}[1]
\Procedure{$\KeyGen$}{$\onesec, 1^L$}
  \State Fix $n = 2^a$ ($a \ge \max(8, h_{\mathrm{maj}} - 1)$), $n_0 > n$, $p_0 = 1/(4\sqrt{n_0})$, $L_{\mathrm{sum}} = \ceil{a^3/4}$, $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$, $\ell = 2 h_{\mathrm{maj}} - 1$, $\ell' = 2 h' - 1$, and even $(d^*, D^*)$ via~\eqref{eq:dstar} with $d^* \le a$.
  \State Sample $\matS_{\mathrm{init}} \leftarrow \Ber(p_0)^{n_0 \times n}$, level keys $\matS_0, \matS_1, \dots, \matS_L \sample \FF_2^{n \times n}$, and intermediate keys $\matS_{\mathrm{mid}, 1}, \dots, \matS_{\mathrm{mid}, L} \sample \FF_2^{n \times n}$.
  \State Sample $\matA_0 \sample \FF_2^{n_0 \times n_0}$, $\matE_0 \leftarrow \Ber(p_0)^{n_0 \times n}$, and set $\matB_0 = \matA_0 \matS_{\mathrm{init}} + \matE_0 \bmod 2$.
  \State Sample $\matU_{\mathrm{in}} \sample \RM(D^*, m_{\mathrm{in}})^n$, $\matE_{\mathrm{in}} \leftarrow \EEE_{\RM}(d^*, m_{\mathrm{in}}, h_{\mathrm{mask}}, L_{\mathrm{sum}})^n$, and build $\Kin : \matS_{\mathrm{init}} \to \matS_0$ via~\eqref{eq:table-def} with $\matF^{\mathrm{ref}}_{\matS_{\mathrm{init}}}$.
  \For{$\tau = 1$ \textbf{to} $L$}
    \State Sample $\matU_{\mathrm{xor},\tau} \sample \RM(D^*, m_{\mathrm{xor}})^n$, $\matE_{\mathrm{xor},\tau} \leftarrow \EEE_{\RM}(d^*, m_{\mathrm{xor}}, h_{\mathrm{mask}}, L_{\mathrm{sum}})^n$, and build $\mathsf{K}_{\mathrm{xor},\tau} : \matS_{\tau-1} \to \matS_\tau$ via~\eqref{eq:table-def} and~\eqref{eq:fxor}.
    \State Sample $\matU_{\mathrm{ref},\tau} \sample \RM(D^*, m_{\mathrm{ref}})^n$, $\matE_{\mathrm{ref},\tau} \leftarrow \EEE_{\RM}(d^*, m_{\mathrm{ref}}, h_{\mathrm{mask}}, L_{\mathrm{sum}})^n$, and build $\mathsf{K}_{\mathrm{ref},\tau} : \matS_{\tau-1} \to \matS_{\mathrm{mid},\tau}$ via~\eqref{eq:table-def}.
    \State Sample $\matU_{\mathrm{nand},\tau} \sample \RM(D^*, m_{\mathrm{nand}})^n$, $\matE_{\mathrm{nand},\tau} \leftarrow \EEE_{\RM}(d^*, m_{\mathrm{nand}}, h_{\mathrm{mask}}, L_{\mathrm{sum}})^n$, and build $\mathsf{K}_{\mathrm{nand},\tau} : \matS_{\mathrm{mid},\tau} \to \matS_\tau$ via~\eqref{eq:table-def} and~\eqref{eq:fnand}.
    \State Set $\evk_\tau = (\mathsf{K}_{\mathrm{xor},\tau}, \mathsf{K}_{\mathrm{ref},\tau}, \mathsf{K}_{\mathrm{nand},\tau})$.
  \EndFor
  \State \Return $\pk = (\matA_0, \matB_0)$, $\evk = (\Kin, \evk_1, \dots, \evk_L)$, $\sk = (\matS_{\mathrm{init}}, \matS_L)$.
\EndProcedure
\vspace{2pt}
\Procedure{$\Enc$}{$\pk = (\matA_0, \matB_0), b \in \FF_2$}
  \State Sample $\vecxi, \vece_u \leftarrow \Ber(p_0)^{n_0}$ and $\vece_v \leftarrow \Ber(p_0)^n$, and \Return $\ct_0 = (\matA_0^{\top}\vecxi + \vece_u \bmod 2,\; \matB_0^{\top}\vecxi + \vece_v + b\vecone_n \bmod 2)$.
\EndProcedure
\vspace{2pt}
\Procedure{$\Dec$}{$\sk = (\matS_{\mathrm{init}}, \matS_{\mathrm{out}}), \ct = (\vecu, \vecv)$}
  \State Set $\matS_{\mathrm{dec}} = \matS_{\mathrm{init}}$ if $\ct \in \FF_2^{n_0 + n}$ and $\matS_{\mathrm{dec}} = \matS_{\mathrm{out}}$ if $\ct \in \FF_2^{2n}$.
  \State Compute $\vecy = \vecv + \matS_{\mathrm{dec}}^{\top}\vecu \bmod 2$ and \Return $\mathbf{1}\{\wt(\vecy) > n/2\}$.
\EndProcedure
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[!ht]
\caption{Randomized homomorphic gate evaluation in \SchemeLevel and \SchemeFHE.}
\label{alg:eval}
\scriptsize
\noindent\lean{evalRef, evalXOR, evalNAND, leveledEval, cyclicEvalHop}\par\vspace{2pt}
\begin{algorithmic}[1]
\Procedure{$\mathsf{EvalRef}$}{$\Kref = (\Coeff(\matU_{\mathrm{ref}}), \Coeff(\matP_{\mathrm{ref}})), \ct = (\vecu, \vecv)$}
  \State Sample $\vecrho \sample \mathcal{R}_{\mathrm{maj}}$, set $\vecx = (\vecu, \vecv, \vecrho)$, and \Return $\ct' = (\matU_{\mathrm{ref}}(\vecx), \matP_{\mathrm{ref}}(\vecx)) \in \FF_2^{2n}$.
\EndProcedure
\vspace{2pt}
\Procedure{$\mathsf{EvalXOR}$}{$\Kxor = (\Coeff(\matU_{\mathrm{xor}}), \Coeff(\matP_{\mathrm{xor}})), \ct_0 = (\vecu_0, \vecv_0), \ct_1 = (\vecu_1, \vecv_1)$}
  \State Sample $\vecrho \sample \mathcal{R}_{\mathrm{maj}}$ and form $\vecx = (\vecu_0, \vecv_0, \vecu_1, \vecv_1, \vecrho)$.
  \State Evaluate $\vecu' = \matU_{\mathrm{xor}}(\vecx)$ and $\vecv' = \matP_{\mathrm{xor}}(\vecx)$, and \Return $\ct' = (\vecu', \vecv') \in \FF_2^{2n}$.
\EndProcedure
\vspace{2pt}
\Procedure{$\mathsf{EvalNAND}$}{$\Kref, \Knand, \ct_0, \ct_1$}
  \For{$\iota \in \{0, 1\}$}
    \State Compute $\ct'_\iota \leftarrow \mathsf{EvalRef}(\Kref, \ct_\iota) \in \FF_2^{2n}$.
  \EndFor
  \State Sample $\vecrho_{\mathrm{nand}} \sample \mathcal{R}_{\mathrm{nand}}$ and set $\vecx_{\mathrm{nand}} = (\ct'_0, \ct'_1, \vecrho_{\mathrm{nand}}) \in \FF_2^{m_{\mathrm{nand}}}$.
  \State Evaluate $\vecu'' = \matU_{\mathrm{nand}}(\vecx_{\mathrm{nand}})$ and $\vecv'' = \matP_{\mathrm{nand}}(\vecx_{\mathrm{nand}})$, and \Return $\ct'' = (\vecu'', \vecv'') \in \FF_2^{2n}$.
\EndProcedure
\end{algorithmic}
\end{algorithm}

We write $\mathsf{EvalAdd} := \mathsf{EvalXOR}$ for homomorphic $\FF_2$-addition and $\mathsf{EvalMul}$ for homomorphic $\FF_2$-multiplication ($\mathsf{AND}$), obtained by calling $\mathsf{EvalNAND}$ and complementing $\vecv'' \mapsto \vecv'' + \vecone_n \bmod 2$. At the circuit level, $\Eval(\evk, C, \ct_1, \dots, \ct_\mu)$ converts each fresh input $\ct_\iota \in \FF_2^{n_0 + n}$ once via $\mathsf{EvalRef}(\Kin, \ct_\iota)$, evaluates $C$ level by level via Algorithm~\ref{alg:eval}, and pads any output wire terminating at depth $L' < L$ across levels $L' + 1, \dots, L$ via $\mathsf{EvalXOR}(\mathsf{K}_{\mathrm{xor},\tau}, \ct, (\veczero_n, \veczero_n))$ so $\ct_C \in \FF_2^{2n}$ decrypts under $\matS_L$.

\paragraph{Unleveled FHE under Circular Security.}
With fresh evaluation coins and a good key transcript, each gate preserves its specified error invariant except with the failure probability bounded in Theorem~\ref{thm:univ-closure}, so distinct level keys serve solely to keep the key-switching graph acyclic in Theorem~\ref{thm:ind-cpa}. Closing the leveled key chain into a length-$2$ cycle that alternates between two primary level keys $\matS_1$ and $\matS_2$, with NAND gates routed through intermediate keys $\matS_{\mathrm{mid},1}$ and $\matS_{\mathrm{mid},2}$, yields a multi-hop FHE scheme \SchemeFHE under circular (KDM) security with a constant number of key-switching keys: key generation samples $\matS_{\mathrm{init}} \leftarrow \Ber(p_0)^{n_0 \times n}$, primary level keys $\matS_1, \matS_2 \sample \FF_2^{n \times n}$ with $\sk = (\matS_{\mathrm{init}}, \matS_1)$, and intermediate keys $\matS_{\mathrm{mid},1}, \matS_{\mathrm{mid},2} \sample \FF_2^{n \times n}$, and publishes $\Kin : \matS_{\mathrm{init}} \to \matS_1$ together with the six keys $\evk_{\mathrm{cyc}} = \{\mathsf{K}_{\mathrm{xor},\iota} : \matS_\iota \to \matS_{3-\iota},\allowbreak\; \mathsf{K}_{\mathrm{ref},\iota} : \matS_\iota \to \matS_{\mathrm{mid},\iota},\allowbreak\; \mathsf{K}_{\mathrm{nand},\iota} : \matS_{\mathrm{mid},\iota} \to \matS_{3-\iota}\}_{\iota \in \{1,2\}}$.
On a layered circuit whose size $|C|$ counts identity pass-through wires, alternating between the two level keys uses at most $3|C|$ gate lookups plus at most one final parity-alignment lookup via $\mathsf{EvalXOR}$ with $(\veczero_n, \veczero_n)$ returning an $\matS_2$ output to $\matS_1$, while aligning an opposite-parity input wire per gate on an unlayered DAG uses at most four table evaluations per gate, and any evaluated $\FF_2^{2n}$ ciphertext under $\matS_1$ re-enters subsequent $\Eval$ calls directly without $\Kin$. Because circular / KDM security does not follow from \indcpa security in general~\cite{ABBC10,CGH12,KRW15,GKW17}, we state Assumption~\ref{def:circ-prm}(1) explicitly below; keeping $\pk$ and $\matS_{\mathrm{init}}$ outside the cycle lets the reduction sample $\matS_{\mathrm{init}}$ itself, though we do not claim this makes $2$-circular security weaker than $1$-circular security.

\paragraph{Bootstrapped FHE.}
Alternatively, following Gentry's bootstrapping blueprint~\cite{Gentry09}, we evaluate the majority-of-parities decryption function $\matS_{\mathrm{gate}} \mapsto \mathbf{1}\{\wt(\vecv + \matS_{\mathrm{gate}}^{\top}\vecu) > n/2\}$ homomorphically inside \SchemeLevel using a Wallace-tree carry-save adder and a bootstrapping key $\bk$ encrypting the $n^2$ bits of $\matS_{\mathrm{gate}}$ under $\matS_0$ (Assumption~\ref{def:circ-prm}(2)). Retaining this second route provides an explicit logarithmic-depth homomorphic decryption circuit and an alternative key arrangement without comparing the relative strength of Assumptions~\ref{def:circ-prm}(1) and~\ref{def:circ-prm}(2).

\begin{proposition}[Logarithmic-Depth Decryption Circuit]
\label{prop:wallace-boot}
\lean{prop\_wallace\_boot}
For any dimension $n = 2^a$ ($a \ge 1$) and public ciphertext $\ct = (\vecu, \vecv) \in \FF_2^{2n}$, the decryption map $\matS_{\mathrm{gate}} \mapsto \Dec(\matS_{\mathrm{gate}}, \ct)$ on $n^2$ key bits $\{S_{\mathrm{gate},i,j}\}_{i,j \in [n]}$ compiles into a layered fan-in $2$ $\{\mathsf{XOR}, \mathsf{NAND}\}$ Boolean circuit $C_{\mathrm{Dec}, \ct}$ of size $O(n^2)$ and depth $L_{\mathrm{boot}}(n) \le 3 \log_{3/2} n + 4 a + O(\log(a + 1)) = O(\log n)$.
\end{proposition}

\begin{proof}[\proofof{Proposition~\ref{prop:wallace-boot}}]
\emph{Parity trees.}
Fix $\ct = (\vecu, \vecv) \in \FF_2^{2n}$ with $n = 2^a$ ($a \ge 1$) and input bits $\{S_{\mathrm{gate},i,j}\}_{i,j \in [n]}$, and synthesize constant-$0$ and constant-$1$ wires in two initial layers via $0 = S_{\mathrm{gate},1,1} \xor S_{\mathrm{gate},1,1}$ and $1 = \mathsf{NAND}(0, 0)$. For each coordinate $j \in [n]$, padding $\{i \in [n] : u_i = 1\}$ with constant-$0$ wires to size $n$ and complementing one leaf via $\mathsf{XOR}$ with constant-$1$ when $v_j = 1$ in one leaf-selection layer sums $y_j = v_j \xor \Xor_{i : u_i = 1} S_{\mathrm{gate},i,j}$ across a depth-$a$ binary tree of fan-in $2$ $\mathsf{XOR}$ gates so all $n$ wires $y_1, \dots, y_n$ emerge at level $a + 3$ using $O(n^2)$ gates. Set register width $W = a + 2$ and public integer offset $\Delta_{\mathrm{bias}} = 2^{W-1} - (n/2 + 1) = \frac{3}{2}n - 1 \in [0, 2^{W-1})$. Because $0 \le \wt(\vecy) \le n = 2^a$, the integer sum $\Sigma = \wt(\vecy) + \Delta_{\mathrm{bias}}$ satisfies $0 \le \Sigma < \frac{5}{2}n < 2^W$, and its bit-$(W-1)$ value $\floor{\Sigma / 2^{W-1}} \in \{0, 1\}$ equals $1$ if and only if $\wt(\vecy) \ge n/2 + 1$.

\emph{Carry-save reduction.}
Place $y_1, \dots, y_n$ in column $0$ alongside constant-$1$ wires for the $1$-bits of $\Delta_{\mathrm{bias}}$ in columns $0, \dots, W - 2$, leaving column $W - 1$ initially empty and padding any final column of height $< 2$ with constant-$0$ wires after carry-save reduction. Each $3$-level carry-save stage applies parallel three-to-two full adders computing $\mathrm{sum} = x \xor y \xor z$ and $\mathrm{carry} = \mathsf{NAND}(\mathsf{NAND}(x, y), \mathsf{NAND}(x \xor y, z))$, advancing intermediate wires via identity pass-through gates, on every column of height $\ge 3$. While maximum column height $H \ge 4$, $H \mapsto \floor{2H/3} + 1 < H$ drops all columns to height $\le 3$ in $\log_{3/2} n + O(1)$ stages. Once all columns have height $\le 3$, the lowest-index column of height $3$ drops permanently to height $\le 2$ at each subsequent stage, clearing all remaining height-$3$ columns across columns $0, \dots, W - 2$ in at most $W - 1 = a + 1$ stages, for at most $3(\log_{3/2} n + a + O(1))$ Boolean levels and $O(n)$ gates.

\emph{Zero-overflow invariant and final carry.}
Let $F_c$ denote the total number of full adders ever executed in column $c$ and $N_c$ the cumulative number of wires ever entering column $c$. Because every full adder in column $c$ permanently reduces wire count by $2$ while requiring at least $3$ wires, $F_c \le \floor{\max(0, N_c - 1)/2}$. For $a = 1$, $N_0 = 2$ and $N_1 = 1$ give $F_0 = F_1 = 0$. For $a \ge 2$, $\Delta_{\mathrm{bias}} = 2^a + 2^{a-1} - 1$ contributes one initial wire in columns $0, \dots, a - 2$ and column $a$, and zero in column $a - 1$, so $N_0 = 2^a + 1$ gives $F_0 \le 2^{a-1}$, inductively $N_1 \le 2^{a-1} + 1 \implies F_1 \le 2^{a-2}, \dots, N_{a-2} \le 5 \implies F_{a-2} \le 2$, and $N_{a-1} \le 2 \implies F_{a-1} = 0$, leaving $N_{W-2} \le 1$ and $F_{W-2} = 0$. Hence column $W - 1$ receives zero wires during carry-save reduction, and a $(W-1)$-bit Kogge--Stone carry tree computes $\floor{\Sigma / 2^{W-1}}$ as the carry out of column $W - 2$ in $O(\log(a + 1))$ levels and $O((a + 1) \log(a + 1))$ gates, giving total depth $L_{\mathrm{boot}}(n) \le 3\log_{3/2} n + 4a + O(\log(a + 1)) = O(\log n)$.
\end{proof}

Setting $L = L_{\mathrm{boot}}(n) + 1$ in \SchemeLevel with $\matS_{\mathrm{gate}} := \matS_{L_{\mathrm{boot}}(n)+1}$, retaining $\sk = (\matS_{\mathrm{init}}, \matS_{L_{\mathrm{boot}}(n)})$, and publishing $\bk = \{(\vecu_{i,j}, \matS_0^{\top}\vecu_{i,j} + \vece_{i,j} + S_{\mathrm{gate},i,j}\vecone_n \bmod 2)\}_{i,j \in [n]} \subseteq (\FF_2^{2n})^{n^2}$ with independent $\vecu_{i,j} \sample \FF_2^n$ and $\vece_{i,j} \leftarrow \Ber(p)^n$ defines \SchemeBoot: fresh ciphertexts convert via $\Kin : \matS_{\mathrm{init}} \to \matS_0$ and advance across levels $1, \dots, L_{\mathrm{boot}}(n)$ to $\matS_{L_{\mathrm{boot}}(n)}$, while each outer gate evaluates at level $L_{\mathrm{boot}}(n) + 1$ into $\matS_{\mathrm{gate}}$ and immediately bootstraps back to $\matS_{L_{\mathrm{boot}}(n)}$ by evaluating the $\{\mathsf{XOR}, \mathsf{NAND}\}$ circuit $C_{\mathrm{Dec}, \ct}$ homomorphically on $\bk$, yielding a multi-hop FHE scheme with $O(\log n)$ key-switching levels under Assumption~\ref{def:circ-prm}(2) and Corollary~\ref{cor:fhe-cpa}(b).

\begin{assumption}[Circular / KDM Security of PRM-LPN]
\label{def:circ-prm}
\leanvariant{CircPRMAssumption1, CircPRMAssumption2}
Under the parameters of Assumption~\ref{asm:prm}, let $(d_{\mathrm{enc}}^*,\allowbreak D_{\mathrm{enc}}^*,\allowbreak m_{\mathrm{in,enc}}) = (d^*,\allowbreak D^*,\allowbreak m_{\mathrm{in}})$ from~\eqref{eq:dstar} on $m_{\mathsf{op}}$ variables under binary index encoding, or $(d_{\mathrm{enc}}^*,\allowbreak D_{\mathrm{enc}}^*,\allowbreak m_{\mathrm{in,enc}}) = (d^*_{\mathrm{2blk}},\allowbreak D^*_{\mathrm{2blk}},\allowbreak m_{\mathrm{in,2blk}})$ from Proposition~\ref{prop:two-block} at $d_0 = 8$ on $m_{\mathsf{op},\mathrm{2blk}}$ variables under two-block index encoding. The advantage bound $(T + 1) \cdot 2^{-\eta \Lambda(n, d_{\mathrm{enc}}^*)}$ of Assumption~\ref{asm:prm} also holds for distinguishing each of the following real distributions from the uniform distribution in which every $\Coeff(\matP)$ and $\Coeff(\matY_{\mathrm{in}})$ is replaced by an independent uniform element of $\FF_2^{M(D_{\mathrm{enc}}^*, m) \times n}$, keeping every $\Coeff(\matU)$, and $\bk$ is replaced by a uniform element of $(\FF_2^{2n})^{n^2}$:
\begin{enumerate}
  \item \emph{$2$-circular evaluation key (\SchemeFHE):} For independent uniform $\matS_1, \matS_2, \matS_{\mathrm{mid},1}, \matS_{\mathrm{mid},2} \sample \FF_2^{n \times n}$, the six keys of $\evk_{\mathrm{cyc}}$ generated by~\eqref{eq:table-def} together with the PRM-LPN sample $(\Coeff(\matU_{\mathrm{in}}),\allowbreak \Coeff(\matY_{\mathrm{in}}))$, where $\Coeff(\matY_{\mathrm{in}}) = \Coeff(\matU_{\mathrm{in}})\matS_1 + \Coeff(\matE_{\mathrm{in}}) \bmod 2$ on $m_{\mathrm{in,enc}}$ variables.
  \item \emph{Bootstrapping evaluation key (\SchemeBoot):} For independent uniform $\matS_0, \dots, \matS_{L_{\mathrm{boot}}(n)+1}$ and $\matS_{\mathrm{mid},1}, \dots,\allowbreak \matS_{\mathrm{mid},L_{\mathrm{boot}}(n)+1}$ in $\FF_2^{n \times n}$ with $\matS_{\mathrm{gate}} = \matS_{L_{\mathrm{boot}}(n)+1}$, the keys $\evk_1, \dots, \evk_{L_{\mathrm{boot}}(n)+1}$ generated by~\eqref{eq:table-def}, the bootstrapping key $\bk$ of \SchemeBoot above, and the PRM-LPN sample $(\Coeff(\matU_{\mathrm{in}}),\allowbreak \Coeff(\matY_{\mathrm{in}}))$, where $\Coeff(\matY_{\mathrm{in}}) = \Coeff(\matU_{\mathrm{in}})\matS_0 + \Coeff(\matE_{\mathrm{in}}) \bmod 2$ on $m_{\mathrm{in,enc}}$ variables.
\end{enumerate}
\end{assumption}

Assumption~\ref{def:circ-prm} is a circular (key-dependent message, KDM) security assumption positing pseudorandomness of the key-dependent evaluation key, which, as in FHE schemes from learning with errors~\cite{Gentry09,BV11,BGV12} and Gupte \etal~\cite{GRV26}, is close to assuming security of the resulting FHE scheme directly. Removing $\bk$ in Item~2 or omitting one direction in Item~1 renders the key-switching graph acyclic and reduces directly to Assumption~\ref{asm:prm}. Unlike standard LPN, where affine KDM security reduces to plain LPN~\cite{ACPS09}, we do not know whether circular / KDM security under $\EEE_{\RM}$ reduces to Assumption~\ref{asm:prm}.

\section{Correctness, Security, and Parameter Regimes}
\label{sec:security}

In this section, we establish correctness first for a fixed circuit and then universally across all valid ciphertexts for reused keys, reduce \indcpa security to Assumptions~\ref{asm:lpn}, \ref{asm:prm}, and~\ref{def:circ-prm}, record how key-switching tables restrict to pure $\DPRMLPN$ instances at zero ciphertext input and permit input-key recovery under output-column leakage, and instantiate our two asymptotic parameter regimes.

\subsection{Fixed-Circuit and Reused-Key Correctness}
\label{subsec:correctness}

In this subsection, we prove that every homomorphic gate preserves the repetition-code invariant~\eqref{eq:phase-inv} below $\delta_{\mathrm{inv}} n$, both for one fixed circuit and when fixed evaluation keys are reused across adaptively chosen ciphertexts.

For majority arity $\ell = 2 h - 1$ and input error rate $\delta \in (0, 1/4)$, let
\begin{equation}
\label{eq:maj-fail}
  \varepsilon_{\mathrm{maj}}(\ell, \delta) \;=\; \sum_{\iota=h}^{\ell} \binom{\ell}{\iota} \delta^\iota (1 - \delta)^{\ell - \iota} \;\le\; \binom{\ell}{h} \delta^h
\end{equation}
denote the probability that a majority of $\ell$ independent $\Ber(\delta)$ bits equals $1$. When two inputs share sampled indices, a union bound ensures that at least one majority errs with probability at most $2 \varepsilon_{\mathrm{maj}}(\ell, \delta)$ regardless of correlation between the two inputs. Adding the marginal mask noise $E_j(\vecx) \sim \Ber(p)$ bounds the per-coordinate error rate by $p_{\mathrm{ref}} := p + \varepsilon_{\mathrm{maj}}(\ell, \delta_{\mathrm{inv}})$ for refresh, $p_{\mathrm{xor}} := p + 2 \varepsilon_{\mathrm{maj}}(\ell, \delta_{\mathrm{inv}})$ for addition, and $p_{\mathrm{nand}} := p + 2 \varepsilon_{\mathrm{maj}}(\ell', \delta_{\mathrm{mid}})$ for NAND.

\begin{remark}[Relation to Brakerski's Barrier]
\label{rem:brakerski}
\leanpartial{rem\_brakerski}
Brakerski~\cite{Brakerski13} proved that any secure encryption scheme capable of homomorphically evaluating majority must have a decryption function that is not weakly learnable. Because our schemes evaluate majority, this necessary condition must hold for our decryption function $\Dec$. Under Assumptions~\ref{asm:lpn} and~\ref{asm:prm}, it does hold as a direct consequence of Theorem~\ref{thm:ind-cpa}: we do not circumvent Brakerski's barrier, which rules out decryption via a single noiseless linear test, whereas $\Dec$ computes a majority over $n$ noisy parities.
\end{remark}

\begin{theorem}[Correctness for a Fixed Circuit]
\label{thm:correctness}
\lean{thm\_correctness\_trace}
Suppose $5/32 + 1/(4\sqrt{n_0}) \le \delta_{\mathrm{mid}} - \gamma_0$ for a constant $\gamma_0 > 0$, $p_{\mathrm{ref}} < \delta_{\mathrm{mid}} < \delta_{\mathrm{inv}}$, and $\max(p_{\mathrm{xor}}, p_{\mathrm{nand}}) < \delta_{\mathrm{inv}}$ via~\eqref{eq:maj-fail}. For each $\mathsf{op} \in \{\mathrm{ref}, \mathrm{xor}, \mathrm{nand}\}$, set $\delta_{\mathrm{ref}} = \delta_{\mathrm{mid}}$, $\delta_{\mathrm{xor}} = \delta_{\mathrm{nand}} = \delta_{\mathrm{inv}}$, $k_{\mathrm{ref}} = k_{\mathrm{xor}} = k_{\mathrm{maj}}$, and $k_{\mathrm{nand}}$ as in Section~\ref{subsec:nand-deg}, or $k_{\mathsf{op}} = n$ under Proposition~\ref{prop:two-block}, and choose an integer $1 \le s_{\mathsf{op}} \le \min(k_{\mathsf{op}}, \floor{\delta_{\mathsf{op}} n})$. Each fresh ciphertext $\ct_0 \leftarrow \Enc(\pk, b)$ lies in $\mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_{\mathrm{init}}, b)$, and hence decrypts to $b$, except with probability at most $2^{-\Omega(\min(\sqrt{n_0}, n))}$. For every fixed layered Boolean circuit $C : \FF_2^\mu \to \FF_2$ of depth $L$ and size $|C|$, where $|C|$ counts identity pass-through wires so evaluation makes $\mu$ initial key switches and at most $3|C|$ gate table lookups, evaluated by \SchemeLevel or \SchemeLevelTwoB on fresh encryptions of $\vecb \in \FF_2^\mu$, let $\mathcal{B}_C$ denote the event that any fresh input, $\Kin$ lookup, intermediate refresh lookup, or gate lookup violates its target validity set $\mathcal{V}_{\delta_{\mathrm{mid}}}$ or $\mathcal{V}_{\delta_{\mathrm{inv}}}$ from~\eqref{eq:phase-inv}. Then
\[
  \Pr\bigl[\Dec(\sk, \ct_C) \neq C(\vecb)\bigr]
  \;\le\; \Pr[\mathcal{B}_C]
  \;\le\; \mu \cdot 2^{-\Omega(\min(\sqrt{n_0}, n))} + (3 |C| + \mu) \cdot \max_{\mathsf{op} \in \{\mathrm{ref}, \mathrm{xor}, \mathrm{nand}\}} \frac{\binom{n}{s_{\mathsf{op}}}\, p_{\mathsf{op}}^{s_{\mathsf{op}}}}{\binom{\floor{\delta_{\mathsf{op}} n} + 1}{s_{\mathsf{op}}}}.
\]
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:correctness}}]
For each fresh encryption $\ct_0 = (\tilde{\vecu}, \tilde{\vecv}) \leftarrow \Enc(\pk, b)$, let $W = \wt(\vecxi) + \wt(\vece_u)$ and $B = \floor{\frac{5}{8}\sqrt{n_0}}$. Conditioned on $W = w$, the error vector $\vece_{\mathrm{fresh}} = \matE_0^{\top}\vecxi + \matS_{\mathrm{init}}^{\top}\vece_u + \vece_v \bmod 2$ has product law $\Ber(q_w)^n$ with $q_w = \frac{1}{2}(1 - (1 - 2p_0)^{w+1}) \le (w + 1)p_0$. For every $w \le B$, $q_w \le 5/32 + p_0 \le \delta_{\mathrm{mid}} - \gamma_0$, so Chernoff's bound gives $\Pr[\wt(\vece_{\mathrm{fresh}}) > \delta_{\mathrm{mid}} n \mid W = w] \le e^{-2\gamma_0^2 n}$ uniformly over all $w \le B$. Averaging these conditional bounds across $w \le B$ and adding $\Pr[W > B] \le 2^{-\Omega(\sqrt{n_0})}$ proves $\Pr[\ct_0 \notin \mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_{\mathrm{init}}, b)] \le 2^{-\Omega(\min(\sqrt{n_0}, n))}$. In acyclic \SchemeLevel, gates are scheduled at their earliest ready level and persisting wires are counted as identity pass-through gates inside $|C|$. Order the $\mu$ initial key switches and at most $3|C|$ table lookups topologically; each lookup $g$ evaluates a table $\Kop : \matS_{\mathrm{in}} \to \matS_{\mathrm{out}}$ whose mask $\matE_g = (E_{g,1}, \dots, E_{g,n})$ and fresh evaluation coins $\vecrho_g \sample \mathcal{R}_{\mathsf{op}}$ are independent of $\matS_{\mathrm{in}}$ and of $g$'s own upstream input ciphertexts, which come from lower levels or from $\mathsf{K}_{\mathrm{ref},\tau}$ when $g$ queries $\mathsf{K}_{\mathrm{nand},\tau}$. Let $V_g$ be the event that $g$'s upstream inputs lie in their target validity sets for the prescribed wire bits, namely $\mathcal{V}_{\delta_{\mathrm{inv}}}$ for $\Kin$, $\Kref$, and $\Kxor$ and $\mathcal{V}_{\delta_{\mathrm{mid}}}$ for each refreshed input to $\Knand$, and let $F_g$ be the event that $g$'s output leaves its target validity set. Condition jointly on $\matS_{\mathrm{in}}$ and the realized upstream input ciphertexts $\vecx_{\mathrm{ct}}$ of $g$. On every valid realization $(\matS_{\mathrm{in}}, \vecx_{\mathrm{ct}}) \in V_g$, all input phase vectors are deterministically fixed while $(\matE_g, \vecrho_g)$ retains its joint product law, and for every fixed evaluation point $\vecx_g = (\vecx_{\mathrm{ct}}, \vecrho_g)$, $\{E_{g,j}(\vecx_g)\}_{j \in [n]}$ are $n$ mutually independent $\Ber(p)$ bits by~\eqref{eq:marginal-p}. By Lemma~\ref{lem:vandermonde}, or full independence under Proposition~\ref{prop:two-block}, for every subset $J \subseteq [n]$ of size $|J| = s_{\mathsf{op}} \le k_{\mathsf{op}}$, the output error indicators $\{\chi_j\}_{j \in J}$ are mutually independent over $(\matE_g, \vecrho_g)$ given $(\matS_{\mathrm{in}}, \vecx_{\mathrm{ct}})$ with $\EE[\chi_j \mid \matS_{\mathrm{in}}, \vecx_{\mathrm{ct}}] \le p_{\mathsf{op}}$. Applying Markov's inequality to $\binom{\wt(\vecchi)}{s_{\mathsf{op}}}$ gives
\[
  \Pr\bigl[\wt(\vecchi) > \delta_{\mathsf{op}} n \,\big|\, \matS_{\mathrm{in}}, \vecx_{\mathrm{ct}}\bigr]
  \;\le\; \frac{\EE\bigl[\binom{\wt(\vecchi)}{s_{\mathsf{op}}} \,\big|\, \matS_{\mathrm{in}}, \vecx_{\mathrm{ct}}\bigr]}{\binom{\floor{\delta_{\mathsf{op}} n} + 1}{s_{\mathsf{op}}}}
  \;\le\; \frac{\binom{n}{s_{\mathsf{op}}}\, p_{\mathsf{op}}^{s_{\mathsf{op}}}}{\binom{\floor{\delta_{\mathsf{op}} n} + 1}{s_{\mathsf{op}}}}
\]
uniformly for every $(\matS_{\mathrm{in}}, \vecx_{\mathrm{ct}}) \in V_g$. Averaging jointly over $(\matS_{\mathrm{in}}, \vecx_{\mathrm{ct}}) \in V_g$ yields the same bound on $\Pr[V_g \cap F_g]$, and since the first failure in topological order occurring at $g$ implies $V_g \cap F_g$, summing over all $\mu$ fresh encryptions and at most $3|C| + \mu$ lookups bounds $\Pr[\mathcal{B}_C]$ and hence $\Pr[\Dec(\sk, \ct_C) \neq C(\vecb)]$.
\end{proof}

In \SchemeFHE and \SchemeBoot, and whenever fixed keys are reused on ciphertexts chosen adaptively after seeing $\evk$, gate inputs may depend on previous outputs of the same key. Using the $T_{\mathrm{ev}}$-wise independence of $\RM(d^*, m)$ evaluations, we establish universal correctness across all valid inputs simultaneously.

\begin{theorem}[Universal Correctness for Reused Keys]
\label{thm:univ-closure}
\lean{thm\_univ\_closure\_observed}
Let $T_{\mathrm{ev}} = 2^{d^* + 1} - 1$ (or $2^{d^*_{\mathrm{2blk}} + 1} - 1$ under Proposition~\ref{prop:two-block}) and assume the hypotheses of Theorem~\ref{thm:correctness}. Let $\kappa \ge 1$, and for each raw table operator $\mathsf{op} \in \{\mathrm{ref}, \mathrm{xor}, \mathrm{nand}\}$ acting on inputs of $d_{\mathsf{op}} n$ bits ($d_{\mathrm{ref}} = 2$, $d_{\mathrm{xor}} = d_{\mathrm{nand}} = 4$), write $\mathcal{R}_{\mathsf{op}} \subseteq \FF_2^{r_{\mathsf{op}}}$ for its evaluation-randomness domain of size $N_{\mathsf{op}} = |\mathcal{R}_{\mathsf{op}}|$, with $\mathcal{R}_{\mathrm{ref}} = \mathcal{R}_{\mathrm{xor}} = \mathcal{R}_{\mathrm{maj}}$. Let $G$ denote the complete key-generation transcript, comprising all secret matrices, $\pk$, $\Kin$, the $N_{\mathrm{key}}$ internal key-switching tables, and $\bk$ in \SchemeBoot, with entry target key $\matS_\star(G) = \matS_1$ in \SchemeFHE and $\matS_\star(G) = \matS_0$ otherwise. Over $G$, both of the following hold simultaneously with probability at least $1 - (N_{\mathrm{key}} + 1) \cdot 2^{-\kappa}$, minus $n^2 2^{-\Omega(n)}$ for $\bk$ in \SchemeBoot:
\begin{enumerate}
  \item \emph{Typed internal table closure:} Conditioned on $G$, define the valid input set and target output set of each internal table $\Kop : \matS_{\mathrm{in}} \to \matS_{\mathrm{out}}$ by $\mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{in}}, b) \to \mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_{\mathrm{out}}, b)$ for $\mathsf{op} = \mathrm{ref}$, $\mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{in}}, b_0) \times \mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{in}}, b_1) \to \mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{out}}, b_0 \xor b_1)$ for $\mathsf{op} = \mathrm{xor}$, and $\mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_{\mathrm{in}}, b_0) \times \mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_{\mathrm{in}}, b_1) \to \mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{out}}, 1 \xor b_0 b_1)$ for the raw NAND table $\mathsf{op} = \mathrm{nand}$. For every input $\vecx_{\mathrm{ct}}$ in the table's valid input set, including inputs chosen adaptively from prior outputs, the table output over fresh $\vecrho \sample \mathcal{R}_{\mathsf{op}}$ lies in its target output set except with conditional probability at most
  \[
    \varepsilon_{\mathrm{univ}}(\mathsf{op})
    \;\le\; 2^{(d_{\mathsf{op}} n + \kappa)/T_{\mathrm{ev}}} \cdot \frac{\binom{n}{s_{\mathsf{op}}}\,\bigl(p_{\mathsf{op}}^{s_{\mathsf{op}}} + T_{\mathrm{ev}} \cdot N_{\mathsf{op}}^{-1}\bigr)}{\binom{\floor{\delta_{\mathsf{op}} n} + 1}{s_{\mathsf{op}}}}.
  \]
  In particular, the composite procedure $\mathsf{EvalNAND}$ (Algorithm~\ref{alg:eval}) maps every pair in $\mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{in}}, b_0) \times \mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{in}}, b_1)$ into $\mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_{\mathrm{out}}, 1 \xor b_0 b_1)$ except with probability at most $2\varepsilon_{\mathrm{univ}}(\mathrm{ref}) + \varepsilon_{\mathrm{univ}}(\mathrm{nand})$.
  \item \emph{Honest fresh-input conversion:} Conditioned on $G$, for every $b \in \FF_2$, an honestly generated fresh ciphertext $\ct_0 \leftarrow \Enc(\pk, b)$ converted once by $\Kin$ lies in $\mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_\star(G), b) \subseteq \mathcal{V}_{\delta_{\mathrm{inv}}}(\matS_\star(G), b)$ except with conditional probability at most $\varepsilon_{\mathrm{in}} \le 2^\kappa\bigl(2 \cdot 2^{-\Omega(\min(\sqrt{n_0}, n))} + 2 \binom{n}{s_{\mathrm{ref}}} p_{\mathrm{ref}}^{s_{\mathrm{ref}}} / \binom{\floor{\delta_{\mathrm{mid}} n} + 1}{s_{\mathrm{ref}}}\bigr)$.
\end{enumerate}
Consequently, fix in advance a fresh-input budget $\mu$, a hop bound $t$, and a deterministic cumulative gate budget $S$, and consider any adaptive multi-hop strategy that encrypts at most $\mu$ fresh plaintexts and evaluates $t$ layered circuits $C_1, \dots, C_t$ satisfying $\sum_{r=1}^t |C_r| \le S$ on every execution path, where each circuit choice, input-wire selection, and fresh plaintext bit may depend on $(\pk, \evk)$ and earlier ciphertexts. Then \SchemeFHE decrypts every hop correctly except with probability at most $(N_{\mathrm{key}} + 1) 2^{-\kappa} + \mu\,\varepsilon_{\mathrm{in}} + (4S + t)\max_{\mathsf{op}} \varepsilon_{\mathrm{univ}}(\mathsf{op})$, and \SchemeBoot, where $|C_{\mathrm{Dec}}| = \max_{\ct} |C_{\mathrm{Dec},\ct}|$ includes pass-through wires, decrypts every hop correctly with the additional term $n^2 2^{-\Omega(n)}$ and $[3(|C_{\mathrm{Dec}}| + 1)S + \mu L_{\mathrm{boot}}(n)]$ in place of $4S + t$.
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:univ-closure}}]
Fix a raw internal table $\Kop : \matS_{\mathrm{in}} \to \matS_{\mathrm{out}}$ for $\mathsf{op} \in \{\mathrm{ref}, \mathrm{xor}, \mathrm{nand}\}$ over randomness domain $\mathcal{R}_{\mathsf{op}} \subseteq \FF_2^{r_{\mathsf{op}}}$ of cardinality $N = N_{\mathsf{op}} = |\mathcal{R}_{\mathsf{op}}|$. Condition on fixed secret matrices $(\matS_{\mathrm{in}}, \matS_{\mathrm{out}})$ in $G$; this fixes the valid input set of $\Kop$ (of size at most $2^{d_{\mathsf{op}} n}$) and the target bit $b_{\mathrm{out}} \in \FF_2$ of each valid input $\vecx_{\mathrm{ct}}$, using radius $\delta_{\mathrm{inv}}$ on inputs to $\mathrm{ref}, \mathrm{xor}$ and $\delta_{\mathrm{mid}}$ on inputs to raw $\mathrm{nand}$. Fix any valid input $\vecx_{\mathrm{ct}}$ and any coordinate subset $J \subseteq [n]$ of size $|J| = s_{\mathsf{op}} \le k_{\mathsf{op}}$. For each $\vecrho \in \mathcal{R}_{\mathsf{op}}$, $B_j(\vecx_{\mathrm{ct}}, \vecrho) = F^{\mathsf{op}}_{\matS_{\mathrm{in}}, j}(\vecx_{\mathrm{ct}}, \vecrho) \xor b_{\mathrm{out}} \in \{0, 1\}$ is deterministic and $\chi_j(\vecx_{\mathrm{ct}}, \vecrho) = B_j(\vecx_{\mathrm{ct}}, \vecrho) \xor E_j(\vecx_{\mathrm{ct}}, \vecrho)$. Set $W_{\vecrho}(\matE) = \prod_{j \in J} \chi_j(\vecx_{\mathrm{ct}}, \vecrho) \in \{0, 1\}$ and $\Phi_{\vecx_{\mathrm{ct}}, J}(\matE) = \frac{1}{N} \sum_{\vecrho \in \mathcal{R}_{\mathsf{op}}} W_{\vecrho}(\matE)$.

For fixed $\vecrho$, independence of $E_j$ across $j \in J$ gives $\mu_{\vecrho} = \EE_{\matE}[W_{\vecrho}(\matE)] = \prod_{j \in J} p^{1 - B_j} (1 - p)^{B_j} \le \prod_{j \in J} (p + B_j(\vecx_{\mathrm{ct}}, \vecrho))$, and averaging over $\vecrho \sample \mathcal{R}_{\mathsf{op}}$ via $s_{\mathsf{op}}$-wise independence yields $\frac{1}{N} \sum_{\vecrho \in \mathcal{R}_{\mathsf{op}}} \mu_{\vecrho} \le p_{\mathsf{op}}^{s_{\mathsf{op}}}$. For any $K \le T_{\mathrm{ev}}$ distinct vectors $\tilde{\vecrho}_1, \dots, \tilde{\vecrho}_K \in \mathcal{R}_{\mathsf{op}}$, minimum distance $2^{d^* + 1}$ (or $2^{d^*_{\mathrm{2blk}} + 1}$) of the dual Reed--Muller code makes every factor $Q_{\nu,\tau}$ uniform on $\{(\vecx_{\mathrm{ct}}, \tilde{\vecrho}_v)\}_{v=1}^K$, so $\{W_{\tilde{\vecrho}_v}(\matE)\}_{v=1}^K$ are mutually independent over $\matE$. Grouping $(\sum_{\vecrho \in \mathcal{R}_{\mathsf{op}}} W_{\vecrho})^{T_{\mathrm{ev}}}$ by partitions of $[T_{\mathrm{ev}}]$ into $K \in [T_{\mathrm{ev}}]$ blocks, where Stirling numbers satisfy $S(T_{\mathrm{ev}}, K) \le \binom{T_{\mathrm{ev}}}{K} T_{\mathrm{ev}}^{T_{\mathrm{ev}} - K}$, and using $W_{\vecrho}^u = W_{\vecrho}$ for $u \ge 1$ gives
\[
\begin{aligned}
  \EE_{\matE}\bigl[\Phi_{\vecx_{\mathrm{ct}}, J}(\matE)^{T_{\mathrm{ev}}}\bigr]
  &\;\le\; \frac{1}{N^{T_{\mathrm{ev}}}} \sum_{K=1}^{T_{\mathrm{ev}}} S(T_{\mathrm{ev}}, K) \Bigl(\sum_{\vecrho \in \mathcal{R}_{\mathsf{op}}} \mu_{\vecrho}\Bigr)^K\\
  &\;\le\; \frac{1}{N^{T_{\mathrm{ev}}}} \sum_{K=0}^{T_{\mathrm{ev}}} \binom{T_{\mathrm{ev}}}{K} T_{\mathrm{ev}}^{T_{\mathrm{ev}} - K} \bigl(N p_{\mathsf{op}}^{s_{\mathsf{op}}}\bigr)^K
  \;=\; \Bigl(p_{\mathsf{op}}^{s_{\mathsf{op}}} + \frac{T_{\mathrm{ev}}}{N}\Bigr)^{T_{\mathrm{ev}}}.
\end{aligned}
\]
Summing $\Psi_{\vecx_{\mathrm{ct}}}(\matE) = \sum_{|J| = s_{\mathsf{op}}} \Phi_{\vecx_{\mathrm{ct}}, J}(\matE) = \EE_{\vecrho}[\binom{\wt(\vecchi(\vecx_{\mathrm{ct}}, \vecrho))}{s_{\mathsf{op}}}]$ via Minkowski's $L^{T_{\mathrm{ev}}}$ inequality gives $(\EE_{\matE}[\Psi_{\vecx_{\mathrm{ct}}}(\matE)^{T_{\mathrm{ev}}}])^{1/T_{\mathrm{ev}}} \le \binom{n}{s_{\mathsf{op}}}(p_{\mathsf{op}}^{s_{\mathsf{op}}} + T_{\mathrm{ev}}/N)$. Applying Markov's inequality to $\Psi_{\vecx_{\mathrm{ct}}}(\matE)^{T_{\mathrm{ev}}}$ with multiplier $2^{d_{\mathsf{op}} n + \kappa}$, union-bounding over all valid inputs $\vecx_{\mathrm{ct}}$ and all $N_{\mathrm{key}}$ internal tables, and averaging over the secret matrices in $G$ proves Item~1 except with probability $N_{\mathrm{key}} 2^{-\kappa}$ over $G$; in $\mathsf{EvalNAND}$, the two $\Kref$ calls use fresh coins and map both inputs into $\mathcal{V}_{\delta_{\mathrm{mid}}}$ except with probability at most $2\varepsilon_{\mathrm{univ}}(\mathrm{ref})$ (even if $\ct_0 = \ct_1$), on which event raw $\Knand$ errs with probability at most $\varepsilon_{\mathrm{univ}}(\mathrm{nand})$. For Item~2, define $F_{\mathrm{in}}(G) = \sum_{b=0}^1 \Pr_{\mathrm{Enc}, \vecrho}[\mathsf{EvalRef}(\Kin, \Enc(\pk, b)) \notin \mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_\star(G), b) \mid G]$. By Theorem~\ref{thm:correctness}, conditioning jointly on $(\matS_{\mathrm{init}}, \ct_0)$ bounds $\EE_G[F_{\mathrm{in}}(G)] \le 2 \cdot 2^{-\Omega(\min(\sqrt{n_0}, n))} + 2\binom{n}{s_{\mathrm{ref}}} p_{\mathrm{ref}}^{s_{\mathrm{ref}}} / \binom{\floor{\delta_{\mathrm{mid}} n}+1}{s_{\mathrm{ref}}}$, so Markov's inequality over $G$ gives $F_{\mathrm{in}}(G) \le \varepsilon_{\mathrm{in}}$ except with probability at most $2^{-\kappa}$. In \SchemeBoot, each of the $n^2$ masks $\vece_{i,j} \leftarrow \Ber(p)^n$ in $\bk$ ($p < \delta_{\mathrm{mid}}$) places $\ct_{i,j} \in \mathcal{V}_{\delta_{\mathrm{mid}}}(\matS_0, S_{\mathrm{gate},i,j})$ except with probability $2^{-\Omega(n)}$. Fixing any $G$ in the intersection of these key-generation events, each successive honest input conversion or internal table lookup draws fresh coins independent of $G$ and prior execution history, whether the adaptive strategy observes ciphertexts only after full input conversion or also observes pre-conversion fresh ciphertexts $\ct_0$. In \SchemeFHE, at most $\mu$ fresh inputs convert once to $\matS_1$ via $\Kin$. On layered circuits whose size $|C_r|$ includes identity pass-through wires, alternating between the two primary level keys uses at most $3|C_r|$ gate lookups per hop and at most $1$ final parity-alignment lookup via $\mathsf{EvalXOR}(\cdot, (\veczero_n, \veczero_n))$ back to $\matS_1$, while aligning at most one opposite-parity input wire per gate on an unlayered DAG uses at most $4|C_r| + 1$ lookups, so every execution path makes at most $4S + t$ internal lookups across the $t$ hops. In \SchemeBoot, each fresh input converts once via $\Kin$ and advances across $L_{\mathrm{boot}}(n)$ pass-through levels to $\matS_{L_{\mathrm{boot}}(n)}$ using at most $\mu L_{\mathrm{boot}}(n)$ lookups before entering the multi-hop context, and each gate uses at most $3$ lookups into $\matS_{\mathrm{gate}}$ plus at most $3|C_{\mathrm{Dec}}|$ lookups to bootstrap back to $\matS_{L_{\mathrm{boot}}(n)}$, totaling at most $3(|C_{\mathrm{Dec}}| + 1)S + \mu L_{\mathrm{boot}}(n)$ internal lookups on every execution path. Summing conditional failure bounds over the first step along the realized path that leaves its target validity set completes the proof.
\end{proof}

Because $2^{(d_{\mathsf{op}} n + \kappa)/T_{\mathrm{ev}}}$ pays for the union bound over at most $2^{d_{\mathsf{op}} n}$ valid internal inputs, and because $\log N_{\mathsf{op}} \ge 8n$ for $\mathrm{ref}, \mathrm{xor}$ and $\log N_{\mathrm{nand}} \ge \min(8n, 7 a n)$ absorb $T_{\mathrm{ev}} / (N_{\mathsf{op}} p_{\mathsf{op}}^{s_{\mathsf{op}}}) = o(1)$ whenever $p_{\mathsf{op}}$ is bounded below by a positive constant, two cases arise. Under binary index encoding with $s_{\mathsf{op}} = \Theta(n / \log n) = o(n)$, expanding $\log\bigl(\binom{n}{s_{\mathsf{op}}} / \binom{\floor{\delta_{\mathsf{op}} n}+1}{s_{\mathsf{op}}}\bigr) = s_{\mathsf{op}}\log(1/\delta_{\mathsf{op}}) + O(s_{\mathsf{op}}^2/n + s_{\mathsf{op}}/n)$ shows that $s_{\mathsf{op}} \log(\delta_{\mathsf{op}} / p_{\mathsf{op}}) - (d_{\mathsf{op}} n + \kappa)/T_{\mathrm{ev}} - O(s_{\mathsf{op}}^2/n + s_{\mathsf{op}}/n) = \omega(\log \csp)$ suffices to make $\varepsilon_{\mathrm{univ}}$ negligible. For the binary parameters of Corollary~\ref{cor:fhe-cpa}(b)(i), where $\kappa = \floor{n / \log^2 n}$, $\log(\delta_{\mathsf{op}} / p_{\mathsf{op}}) = \Omega(1)$, and $n / \log n = \omega(\log \csp)$, having $T_{\mathrm{ev}} = \omega(\log n)$ suffices in this regime and holds since $d^* = \Theta(\log n / \log\log n)$. Under two-block index encoding with constant $d^*_{\mathrm{2blk}} = 8$ ($T_{\mathrm{ev}} = 511$), full coordinate independence instead permits a fixed interior fraction $s_{\mathsf{op}} = x n$ with $x \in (0, \delta_{\mathsf{op}})$, where having $H_2(x) - \delta_{\mathsf{op}} H_2(x / \delta_{\mathsf{op}}) + x \log p_{\mathsf{op}} + (d_{\mathsf{op}} + \kappa/n)/T_{\mathrm{ev}}$ bounded below zero by a positive constant suffices and is verified at $x = 3/32$ in Corollary~\ref{cor:fhe-cpa}.

\subsection{Security Reductions and Parameter Regimes}
\label{subsec:ind-cpa}

In this subsection, we reduce \indcpa security to $\DPRMLPN$ and $\DLPN$, relate key-switching keys back to pure $\DPRMLPN$ instances under restriction to zero ciphertext, and instantiate our two asymptotic parameter regimes.

\begin{theorem}[\indcpa Security]
\label{thm:ind-cpa}
\leanvariant{thm\_ind\_cpa}
Let $m_{\max}$ be the largest variable count of a key-switching key of the scheme, and let $D^*_{\mathrm{enc}} = D^*$ under binary index encoding or $D^*_{\mathrm{enc}} = D^*_{\mathrm{2blk}}$ under two-block index encoding. Every quantum adversary running in time $T_{\Adv}$ that breaks \indcpa security of \SchemeLevel, \SchemeLevelTwoB, or \SchemeLHE at depth $L$ with advantage $\eps$ yields a quantum algorithm running in time $T_{\Adv} + \poly(n_0, n, L, L_{\mathrm{sum}}, M(D^*_{\mathrm{enc}}, m_{\max}))$ that either solves $\DPRMLPN$ with $c \le 2$ tables (Definition~\ref{def:prm}) with advantage at least $\eps / (4(2L + 1))$, or solves $\DLPN_{n_0, 2n_0 + n, p_0}$ at $p_0 = 1/(4\sqrt{n_0})$ (Definition~\ref{def:lpn}) with advantage at least $c_{\mathrm{GL}}(n_0)\,\eps / (4(n + 1)) \ge \eps / (16(n + 1))$, where $c_{\mathrm{GL}}(n_0) = \prod_{i=1}^{n_0}(1 - 2^{-i}) > 0.288$. For \SchemeFHE and \SchemeBoot under either binary or two-block index encoding, the same dichotomy holds with Assumption~\ref{def:circ-prm}(1) or Assumption~\ref{def:circ-prm}(2), respectively, in place of $\DPRMLPN$ and advantage at least $\eps / 4$.
\end{theorem}

\begin{proof}[\proofof{Theorem~\ref{thm:ind-cpa}}]
\emph{Evaluation-key hybrids.}
Throughout this proof, $D^*$ and $m_{\mathsf{op}}$ denote the table degree and variable count of the chosen index encoding. For $b \in \{0, 1\}$, define hybrids $H_0^{(b)}, \dots, H_{2L + 3}^{(b)}$, where $H_0^{(b)}$ is the real \indcpa view $(\pk, \evk, \Enc(\pk, b))$ and $\eps = |\Pr[\Adv(H_0^{(1)}) = 1] - \Pr[\Adv(H_0^{(0)}) = 1]|$. Proceeding from $\tau = L$ down to $1$, Hybrid $H_{2(L-\tau)+1}^{(b)}$ replaces $(\matP_{\mathrm{xor},\tau}, \matP_{\mathrm{nand},\tau})$ simultaneously by independent uniform polynomials $\matR_{\mathrm{xor},\tau} \sample \RM(D^*, m_{\mathrm{xor}})^n$ and $\matR_{\mathrm{nand},\tau} \sample \RM(D^*, m_{\mathrm{nand}})^n$: given $c = 2$ $\DPRMLPN$ challenge pairs $(\Coeff(\matU_1),\allowbreak \Coeff(\matY_1))$ and $(\Coeff(\matU_2),\allowbreak \Coeff(\matY_2))$ with unknown secret $\matS_\tau$, the reduction samples $\matS_{\mathrm{init}} \leftarrow \Ber(p_0)^{n_0 \times n}$, $\matS_0, \dots, \matS_{\tau-1} \sample \FF_2^{n \times n}$, and $\matS_{\mathrm{mid},1}, \dots, \matS_{\mathrm{mid},\tau} \sample \FF_2^{n \times n}$ itself, sets $\Coeff(\matP_{\mathrm{xor},\tau}) = \Coeff(\matY_1) + \Coeff(\matF^{\mathrm{xor}}_{\matS_{\tau-1}}) \bmod 2$ and $\Coeff(\matP_{\mathrm{nand},\tau}) = \Coeff(\matY_2) + \Coeff(\matF^{\mathrm{nand}}_{\matS_{\mathrm{mid},\tau}}) \bmod 2$ alongside $(\matU_{\mathrm{xor},\tau}, \matU_{\mathrm{nand},\tau}) = (\matU_1, \matU_2)$, generates $\mathsf{K}_{\mathrm{ref},\tau}$, $\evk_1, \dots, \evk_{\tau-1}$, $\Kin$, $\pk$, and $\ct^*$ honestly, and samples uniform polynomials for $\evk_{\tau+1}, \dots, \evk_L$. Next, Hybrid $H_{2(L-\tau)+2}^{(b)}$ replaces $\matP_{\mathrm{ref},\tau}$ by uniform under $c = 1$ $\DPRMLPN$ on $\matS_{\mathrm{mid},\tau}$, and Hybrid $H_{2L+1}^{(b)}$ replaces $\Kin : \matS_{\mathrm{init}} \to \matS_0$ by uniform under $c = 1$ $\DPRMLPN$ on $\matS_0$. Note that \SchemeLHE omits $\Kref$ and $\Knand$ and uses $c = 1$ throughout.

\emph{Public-key and challenge hybrids.}
In $H_{2L+1}^{(b)}$, all of $\evk$ consists of independent uniform polynomials, so $\matS_{\mathrm{init}} \leftarrow \Ber(p_0)^{n_0 \times n}$ appears only in $\matB_0 = \matA_0 \matS_{\mathrm{init}} + \matE_0 \bmod 2$. Hybrid $H_{2L+2}^{(b)}$ replaces $\matB_0$ column by column with uniform $\matU_B \sample \FF_2^{n_0 \times n}$ via $n$ steps of $n_0$-sample normal-form $\DLPN$, and Hybrid $H_{2L+3}^{(b)}$ replaces $(\tilde{\vecu}, \tilde{\vecv} - b\vecone_n) = [\matA_0 \mid \matU_B]^{\top}\vecxi + (\vece_u, \vece_v) \bmod 2$ with uniform over $\FF_2^{n_0 + n}$ via one $(n_0 + n)$-sample normal-form $\DLPN$ step, where $H_{2L+3}^{(1)} \equiv H_{2L+3}^{(0)}$ is independent of $b$. By Applebaum \etal~\cite{ACPS09}, partitioning $(n_0 + m_{\mathrm{nf}})$ uniform-secret $\DLPN$ samples, for $m_{\mathrm{nf}} \in \{n_0, n_0 + n\}$ of total count at most $2n_0 + n$, into $(\matA_1, \vecb_1) \in \FF_2^{n_0 \times n_0} \times \FF_2^{n_0}$ and $(\matA_2, \vecb_2) \in \FF_2^{m_{\mathrm{nf}} \times n_0} \times \FF_2^{m_{\mathrm{nf}}}$ and outputting a random bit whenever $\matA_1 \notin \mathrm{GL}_{n_0}(\FF_2)$ maps real (resp.\ uniform) challenges identically to $m_{\mathrm{nf}}$-sample normal-form $\DLPN$ (resp.\ uniform) conditioned on $\matA_1 \in \mathrm{GL}_{n_0}(\FF_2)$, preserving exact factor $c_{\mathrm{GL}}(n_0) = \prod_{i=1}^{n_0}(1 - 2^{-i}) > 0.288 > 1/4$. Since $H_0^{(1)} \to H_{2L+3}^{(1)} \equiv H_{2L+3}^{(0)} \to H_0^{(0)}$ crosses at most $2(2L + 1)$ $\DPRMLPN$ transitions and $2(n + 1)$ $\DLPN$ transitions, either some $\DPRMLPN$ transition has gap at least $\eps / (4(2L + 1))$ or some normal-form $\DLPN$ transition has gap at least $\eps / (4(n + 1))$, yielding $\DLPN_{n_0, 2n_0+n, p_0}$ advantage at least $c_{\mathrm{GL}}(n_0)\,\eps / (4(n + 1)) \ge \eps / (16(n + 1))$.

\emph{Unleveled FHE under circular security.}
In \SchemeFHE under Assumption~\ref{def:circ-prm}(1) and \SchemeBoot under Assumption~\ref{def:circ-prm}(2), for both binary and two-block index encoding, the joint key-dependent evaluation-key distribution excludes $\pk$ and $\matS_{\mathrm{init}}$. For each challenge bit $b \in \{0, 1\}$, we replace $(\Kin, \evk_{\mathrm{cyc}})$ or $(\Kin, \evk_1, \dots, \evk_{L_{\mathrm{boot}}+1}, \bk)$ by uniform in one transition by sampling $(\matS_{\mathrm{init}}, \matA_0, \matE_0)$ in the reduction and adding $\Coeff(\matF^{\mathrm{ref}}_{\matS_{\mathrm{init}}})$ to the PRM-LPN entry sample, followed by the $n + 1$ public-key and challenge hybrids $H_{2L+2}^{(b)}$ and $H_{2L+3}^{(b)}$. Either one of the two evaluation-key transitions ($b \in \{0, 1\}$) has gap at least $\eps / 4$, or the $2(n + 1)$ public-key and challenge transitions together account for at least $\eps / 2$ of the gap, in which case the preceding normal-form $\DLPN$ reduction applies. The reduction is straight-line and black-box, so it holds against quantum adversaries.
\end{proof}

Conversely, every key-switching key embeds a pure $\DPRMLPN$ instance under restriction to zero ciphertext, and leaking even a single output column of a refresh key reveals the entire input key.

\begin{proposition}[Restriction to Zero Ciphertext and Input-Key Recovery]
\label{prop:key-cascade}
\lean{prop\_key\_cascade}
Consider any key-switching key $\Kop = (\Coeff(\matU_{\mathsf{op}}), \Coeff(\matP_{\mathsf{op}}))$ of the form~\eqref{eq:table-def} from $\matS_{\mathrm{in}} \in \FF_2^{n_{\mathrm{in}} \times n}$ to $\matS_{\mathrm{out}} \in \FF_2^{n \times n}$ on $m_{\mathsf{op}} = m_{\mathrm{ct}} + r_{\mathsf{op}}$ variables with $m_{\mathrm{ct}} \in \{n_0 + n, 2n, 4n\}$ ciphertext variables and $r_{\mathsf{op}}$ randomness variables.
\begin{enumerate}
  \item \emph{Restriction to zero ciphertext:} Setting $\vecx_{\mathrm{ct}} = \veczero$ yields $F^{\mathsf{op}}_{\matS_{\mathrm{in}}, j}(\veczero, \vecrho) \equiv \mathbf{1}\{\mathsf{op} = \mathrm{nand}\}$, so for $r_{\mathsf{op}} \ge D^*$ and $\matS_{\mathrm{out}} \sample \FF_2^{n \times n}$, restricting the coefficient tables of $(\matU_{\mathsf{op}}, \matP_{\mathsf{op}} + \mathbf{1}\{\mathsf{op}=\mathrm{nand}\}\vecone_n)$ to the $M(D^*, r_{\mathsf{op}})$ monomials supported on the $r_{\mathsf{op}}$ randomness variables produces a single-table real sample of $\DPRMLPN_{n, (r_{\mathsf{op}}), d^*, h_{\mathrm{mask}}, L_{\mathrm{sum}}}$ with secret $\matS_{\mathrm{out}}$, and $n$ single-table $\SPRMLPN$ instances for any fixed $\matS_{\mathrm{out}}$.
  \item \emph{Input-key recovery:} Set $q_{\mathrm{rec}} = \ceil{C \log n}$ for a sufficiently large constant $C > 0$. Given $\Kref : \matS_{\mathrm{in}} \to \matS_{\mathrm{out}}$ and one column $\vecs_{\mathrm{out}, j_0}$ of $\matS_{\mathrm{out}}$ with $\matS_{\mathrm{in}} \in \FF_2^{n \times n}$, $p \in (0, 1/2)$ bounded away from $1/2$, $2^{d^* + 1} - 1 \ge q_{\mathrm{rec}}$, and $r_{\mathrm{maj}} \ge h_{\mathrm{maj}} a + q_{\mathrm{rec}}$, evaluating at $q_{\mathrm{rec}}$ vectors $\vecrho \in \FF_2^{r_{\mathrm{maj}}}$ routing $h_{\mathrm{maj}}$ sampled positions $w_{t, j_0}(\vecrho)$ to $\veci_0 \in [n]$ at $\vecu = \vecone_{\{i\}}, \vecv = \veczero_n$ recovers all of $\matS_{\mathrm{in}}$ with probability $1 - n^{-\Omega(1)}$ in $O(n^{h_{\mathrm{maj}}+3} \log n)$ bit operations under binary index encoding, or $O(n^3 \log n)$ under two-block index encoding when $\ell > h_{\mathrm{maj}}$ and $n \ge q_{\mathrm{rec}}$.
\end{enumerate}
\end{proposition}

\begin{proof}[\proofof{Proposition~\ref{prop:key-cascade}}]
At $\vecx_{\mathrm{ct}} = \veczero$, $Z_{t,j}(\matS_{\mathrm{in}}; \veczero, \veczero, \vecrho) \equiv 0$, which yields $F^{\mathrm{in}}_{\matS_{\mathrm{in}},j}(\veczero, \vecrho) = \allowbreak F^{\mathrm{ref}}_{\matS_{\mathrm{in}},j}(\veczero, \vecrho) = \allowbreak F^{\mathrm{xor}}_{\matS_{\mathrm{in}},j}(\veczero, \vecrho) = 0$ and $F^{\mathrm{nand}}_{\matS_{\mathrm{in}},j}(\veczero, \vecrho) = 1$, proving Item~1. For Item~2, given $\Kref : \matS_{\mathrm{in}} \to \matS_{\mathrm{out}}$ and column $\vecs_{\mathrm{out}, j_0}$ of $\matS_{\mathrm{out}}$ with $\matS_{\mathrm{in}} \in \FF_2^{n \times n}$, for each $i \in [n]$ and $\veci_0 \in [n]$, set $\vecu = \vecone_{\{i\}}$ and $\vecv = \veczero_n$, so $v_{\veci} + \pair{\vecu}{\vecs_{\mathrm{in},\veci}} = S_{\mathrm{in}, i, \veci}$. Construct $q_{\mathrm{rec}} = \ceil{C \log n} \le 2^{d^* + 1} - 1$ distinct vectors $\vecrho \in \FF_2^{r_{\mathrm{maj}}}$ routing $w_{1, j_0}(\vecrho), \dots, w_{h_{\mathrm{maj}}, j_0}(\vecrho)$ to $\veci_0$ as follows. Under binary index encoding, initialize $\alpha^{(t)}_0 = \veci_0$ and $\alpha^{(t)}_{\iota \ge 1} = \veczero$ for $1 \le t \le h_{\mathrm{maj}}$ and $\vecalpha^{(t)} = \veczero$ for $t > h_{\mathrm{maj}}$, flip one bit among the $r_{\mathrm{maj}} - h_{\mathrm{maj}} a \ge q_{\mathrm{rec}}$ coordinates outside $\{\alpha^{(t)}_0\}_{t=1}^{h_{\mathrm{maj}}}$, and whenever that flipped bit lies in $\alpha^{(t)}_\iota$ ($\iota \ge 1$) for some $t \in [h_{\mathrm{maj}}]$, replace $\alpha^{(t)}_0$ by $\veci_0 + \alpha^{(t)}_\iota \theta_{j_0}^\iota \in \FF_{2^a}$ so $w_{t, j_0}(\vecrho) = \veci_0$ remains satisfied across all $t \in [h_{\mathrm{maj}}]$ while keeping $\wt(\vecx) \le h_{\mathrm{maj}} a + 2$ and $(n + 1) 2^{\wt(\vecx)} = O(n^{h_{\mathrm{maj}} + 1})$ coefficient reads per query. Under two-block index encoding with $\ell > h_{\mathrm{maj}}$ and $n \ge q_{\mathrm{rec}}$, choose $\vecrho \in \FF_2^{r_{\mathrm{ref,2blk}}}$ by setting $(\vecr^{(1)}_{t,j}, \vecr^{(2)}_{t,j}) = (\veczero, \veczero)$ for all $j \neq j_0$, fixing the first $h_{\mathrm{maj}}$ selector pairs of coordinate $j_0$ to $\veci_0$, zeroing positions $t > h_{\mathrm{maj}} + 1$ of coordinate $j_0$, and varying the one-hot pair of position $h_{\mathrm{maj}} + 1$ across $q_{\mathrm{rec}}$ coordinates, keeping $\wt(\vecx) \le 2(h_{\mathrm{maj}} + 1) + 1 \le 2\ell + 1 = O(1)$ while preserving dual-distance independence of $\RM(d^*_{\mathrm{2blk}}, m_{\mathrm{ref,2blk}})$ over $\FF_2^{m_{\mathrm{ref,2blk}}}$. At each such point $\vecx$, $P_{\mathrm{ref}, j_0}(\vecx) + \pair{\matU_{\mathrm{ref}}(\vecx)}{\vecs_{\mathrm{out}, j_0}} = S_{\mathrm{in}, i, \veci_0} + E_{\mathrm{ref}, j_0}(\vecx) \bmod 2$, where the $q_{\mathrm{rec}}$ noise bits are mutually independent $\Ber(p)$ variables with $p \in (0, 1/2)$ bounded away from $1/2$. Majority vote across the $q_{\mathrm{rec}}$ queries errs with probability $n^{-\Omega(C)}$, and evaluating all $O(n^2 \log n)$ points costs $O(n^{h_{\mathrm{maj}}+3} \log n)$ bit operations under binary index encoding or $O(n^3 \log n)$ bit operations under two-block index encoding.
\end{proof}

\begin{corollary}[Asymptotic Parameter Regimes]
\label{cor:fhe-cpa}
\leanvariant{cor\_fhe\_cpa}
Fix $(h_{\mathrm{maj}}, h', \delta_{\mathrm{mid}}, \delta_{\mathrm{inv}}) = (8, 4, 3/16, 15/64)$, $L_{\mathrm{sum}} = \ceil{a^3/4}$, $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$, and $d^*$ from~\eqref{eq:dstar}, or $d^*_{\mathrm{2blk}}$ from Proposition~\ref{prop:two-block}. Assume Assumptions~\ref{asm:lpn} and~\ref{asm:prm}.
\begin{enumerate}[label=(\alph*)]
  \item \textbf{Polynomial dimension (relaxed efficiency):} Let $a = \max(8, \ceil{\log(\csp \log \csp)})$ and $n_0 = \Theta(\csp^2)$ with $n_0 > n$. Then \SchemeLevel and \SchemeLevelTwoB satisfy the relaxed-efficiency variant of Definition~\ref{def:lhe} for fixed layered Boolean circuits (Section~\ref{subsec:prelim-defs}): $|\pk|$, $\Enc$, and $\Dec$ are $\poly(\csp)$, evaluated ciphertexts have $\Theta(\csp \log \csp)$ bits, decryption errs with probability $(5|C| + 1)\,2^{-\Omega(\csp)} = \negl(\csp)$ for every polynomial circuit-size bound $|C| \le S(\csp)$, and $|\evk_\tau|$ and per-gate $\Eval$ are $2^{\Theta(\log^2 \csp)}$ for \SchemeLevel and $2^{\Theta(\log \csp \log\log \csp)}$ for \SchemeLevelTwoB.
  \item \textbf{Sub-polynomial dimension via complexity leveraging:} Set $n_0 = n^2$.
  \begin{enumerate}[label=(\roman*)]
    \item Under binary index encoding with $a = \max(8, \ceil{c_1 \sqrt{\log \csp}})$ and $\kappa = \floor{n / \log^2 n}$ for any constant $c_1 > 0$, \SchemeLevel satisfies Definition~\ref{def:lhe} for all polynomial-size Boolean circuits, and \SchemeLHE does so for depth-$L$ $\FF_2$-linear circuits, with evaluated ciphertexts of $2n = 2^{\Theta(\sqrt{\log\csp})} = \csp^{o(1)}$ bits; if Assumption~\ref{def:circ-prm}(1) or~(2) also holds, \SchemeFHE or \SchemeBoot, respectively, is a multi-hop FHE scheme.
    \item Under two-block index encoding with $a = \max(9, \ceil{c_2 \log \csp / \log\log \csp})$, $d^*_{\mathrm{2blk}} = 8$, and $\kappa = \floor{0.002 n} \ge 1$ for any constant $c_2 > 0$, \SchemeLevelTwoB satisfies Definition~\ref{def:lhe}, and two-block \SchemeLHE does so for depth-$L$ $\FF_2$-linear circuits, with $|\ct_{\mathrm{eval}}| = 2n = 2^{\Theta(\log\csp / \log\log\csp)} = \csp^{o(1)}$; if Assumption~\ref{def:circ-prm}(1) or~(2) also holds, the two-block variant of \SchemeFHE or \SchemeBoot, respectively, is a multi-hop FHE scheme.
  \end{enumerate}
\end{enumerate}
\end{corollary}

\begin{proof}[\proofof{Corollary~\ref{cor:fhe-cpa}}]
\emph{Part~(a): Polynomial dimension.}
With $(h_{\mathrm{maj}}, h') = (8, 4)$, $(\delta_{\mathrm{mid}}, \delta_{\mathrm{inv}}) = (3/16, 15/64)$, $L_{\mathrm{sum}} = \ceil{a^3 / 4} = \Theta(a^3)$, and $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3 = 3 \log a + O(1)$, choose $a = \max(8, \ceil{\log(\csp \log \csp)})$, so $n = \Theta(\csp \log \csp)$, and choose $n_0 = \Theta(\csp^2)$ with $n_0 > n$. Selecting an even power of two such as $n_0 = 4^{\max(5, \ceil{\log \csp})}$ makes $p_0 = 1/(4\sqrt{n_0})$ dyadic so each $\Ber(p_0)$ bit uses $O(\log \csp)$ fair random bits in the worst case. This gives $|\pk| = n_0(n_0 + n) = \poly(\csp)$, $|\ct_{\mathrm{eval}}| = 2n = \Theta(\csp \log \csp)$, and evaluated $\Dec$ time $O(n^2) = O(\csp^2 \log^2 \csp)$. Setting $s_{\mathsf{op}} = \Theta(n / \log n) = \Theta(\csp)$ bounds each fresh-encryption and per-lookup failure term in Theorem~\ref{thm:correctness} by $2^{-\Omega(\csp)}$. Because a fixed fan-in-two layered circuit $C$ reads at most $\mu' \le 2|C| + 1$ distinct input wires, including the depth-zero single-wire projection case, and marginalizing unused input encryptions together with their independent $\Kin$ conversion coins leaves the output ciphertext distribution unchanged, applying Theorem~\ref{thm:correctness} to the restricted $\mu'$-input circuit bounds $\Pr[\Dec(\sk, \ct_C) \neq C(\vecb)] \le (5|C| + 1)\,2^{-\Omega(\csp)} = \negl(\csp)$ whenever $|C| \le S(\csp)$, independent of unused declared inputs $\mu$, whereas the joint validity event $\mathcal{B}_C$ across all $\mu$ declared inputs retains the $\mu$-dependent bound of Theorem~\ref{thm:correctness}. The maximum table size $M = \max_{\mathsf{op}} M(D^*, m_{\mathsf{op}})$ or $\max_{\mathsf{op}} M(D^*_{\mathrm{2blk}}, m_{\mathsf{op},\mathrm{2blk}})$ satisfies $\log M = \Theta(\log^2 \csp)$ for \SchemeLevel and $\Theta(\log \csp \log\log \csp)$ for \SchemeLevelTwoB. For security, binary index encoding has $d^* = \Theta(a / \log a)$ and $\Lambda(n, d^*) = L_{\mathrm{sum}} d^* = \Theta(\log^4 \csp / \log\log \csp)$, and two-block index encoding has $d^*_{\mathrm{2blk}} \in \{4, 8\}$ and $\Lambda(n, d^*_{\mathrm{2blk}}) = \Theta(\log^3 \csp)$, while $n / \log n = \Theta(\csp)$. Every quantum adversary running in time $\poly(\csp, |\evk|) = 2^{O(\log^2 \csp)}$ therefore has advantage at most $2^{O(\log^2 \csp) - \eta \Lambda} = \negl(\csp)$ against $\DPRMLPN$ by Assumption~\ref{asm:prm}, and at most $2^{O(\log^2 \csp) - \eta_0 \Theta(\csp^{2\epsilon_0})} = \negl(\csp)$ against $\DLPN$ by Assumption~\ref{asm:lpn}, so Theorem~\ref{thm:ind-cpa} gives \indcpa security.

\emph{Part~(b): Runtime under complexity leveraging.}
With $n_0 = n^2$, in~(i) binary index encoding with $a = \max(8, \ceil{c_1 \sqrt{\log \csp}})$ gives even $d^* = \Theta(a / \log a)$, $D^* = h_{\mathrm{mask}} d^* = \Theta(a)$, and $\log m_{\mathrm{in}} = \Theta(a)$, so for every $\mathsf{op}$, $\log M(D^*, m_{\mathsf{op}}) \le D^* \log(e m_{\mathrm{in}}) = \Theta(a^2) = O(\log \csp)$ and $M = \poly(\csp)$. In~(ii) two-block index encoding with $a = \max(9, \ceil{c_2 \log \csp / \log\log \csp})$ and $d^*_{\mathrm{2blk}} = 8$ gives $D^*_{\mathrm{2blk}} = \Theta(\log a)$ and $\log M(D^*_{\mathrm{2blk}}, m_{\mathsf{op},\mathrm{2blk}}) \le \log M(D^*_{\mathrm{2blk}}, m_{\mathrm{in,2blk}}) = \Theta(a \log a) = O(\log \csp)$, so again $M = \poly(\csp)$. Thus $\KeyGen$ runs in $\poly(\csp, L)$, or $\poly(\csp)$ for FHE, $\Enc$ and $\Dec$ run in $\poly(\csp)$, and circuit evaluation $\Eval$ runs in $\poly(\csp, L, \mu, |C|)$, or $\poly(\csp, \mu, |C|)$ for FHE.

\emph{Part~(b): Universal correctness and security.}
In Theorem~\ref{thm:univ-closure}, for~(i) $T_{\mathrm{ev}} = 2^{d^* + 1} - 1 = 2^{\Theta(a / \log a)} = \omega(a)$, so $\kappa = \floor{n / \log^2 n}$ gives $(d_{\mathsf{op}} n + \kappa)/T_{\mathrm{ev}} = o(n / \log n)$ while $s_{\mathsf{op}} = \Theta(n / \log n)$ yields $\varepsilon_{\mathrm{univ}} = 2^{-\Omega(n / \log n)} = \negl(\csp)$ and $\varepsilon_{\mathrm{in}} = 2^\kappa \cdot 2^{-\Omega(n / \log n)} = \negl(\csp)$. For~(ii), at every $a \ge 8$ ($L_{\mathrm{sum}} \ge 128$), $2^{1 - h_{\mathrm{mask}}} L_{\mathrm{sum}} \le 1/4$ gives $p < 0.1108$, $p_{\mathrm{ref}} < 0.1225$, $p_{\mathrm{xor}} < 0.1341$, and $p_{\mathrm{nand}} < 0.1642$. Under full coordinate independence at $s_{\mathsf{op}} = 3n/32 = x n$, where $x = 3/32$ and $x n$ is an integer for all $a \ge 5$, because $t \mapsto \log\frac{1 - t}{\delta_{\mathsf{op}} - t}$ is increasing on $[0, \delta_{\mathsf{op}})$, the left-endpoint sum $\frac{1}{n}\log\bigl(\binom{n}{x n} / \binom{\floor{\delta_{\mathsf{op}} n}+1}{x n}\bigr) = \frac{1}{n}\sum_{u=0}^{x n - 1}\log\frac{1 - u/n}{(\floor{\delta_{\mathsf{op}} n}+1-u)/n}$ is bounded above by $\int_0^x \log\frac{1 - t}{\delta_{\mathsf{op}} - t}\,\mathrm{d}t = H_2(x) - \delta_{\mathsf{op}} H_2(x / \delta_{\mathsf{op}})$, where $H_2(z) = -z\log z - (1-z)\log(1-z)$. Adding $x \log p_{\mathsf{op}}$ bounds $\binom{n}{s_{\mathrm{nand}}} p_{\mathrm{nand}}^{s_{\mathrm{nand}}} / \binom{\floor{\delta_{\mathrm{inv}} n}+1}{s_{\mathrm{nand}}} \le 2^{-0.0230 n}$, $\binom{n}{s_{\mathrm{ref}}} p_{\mathrm{ref}}^{s_{\mathrm{ref}}} / \binom{\floor{\delta_{\mathrm{mid}} n}+1}{s_{\mathrm{ref}}} \le 2^{-0.0226 n}$, and $\binom{n}{s_{\mathrm{xor}}} p_{\mathrm{xor}}^{s_{\mathrm{xor}}} / \binom{\floor{\delta_{\mathrm{inv}} n}+1}{s_{\mathrm{xor}}} \le 2^{-0.0504 n}$, while fresh encryption violates $\wt(\vece_{\mathrm{fresh}}) \le \delta_{\mathrm{mid}} n$ with probability at most $2^{-0.0208 n} + 2^{-0.0044 n}$ by the binary relative-entropy Chernoff bounds on $W$ and $\wt(\vece_{\mathrm{fresh}}) \mid (W = w)$ for $n_0 = n^2 \ge 2^{16}$. For every $a \ge 9$ ($n \ge 512$), setting $d^*_{\mathrm{2blk}} = 8$ ($T_{\mathrm{ev}} = 511$) and $\kappa = \floor{0.002 n} \ge 1$ bounds $(4n + \kappa)/511 < 0.0083 n$, giving $\varepsilon_{\mathrm{univ}} \le 2^{-0.014 n} = \negl(\csp)$ and $\varepsilon_{\mathrm{in}} = O(2^{-0.002 n}) = \negl(\csp)$. Restricting any fixed or key-dependent one-hop circuit $C$ to its at most $2|C| + 1$ active input wires likewise bounds conditional reused-key output failure on fresh encryptions by $(2|C| + 1)\varepsilon_{\mathrm{in}} + 3|C|\max_{\mathsf{op}}\varepsilon_{\mathrm{univ}}(\mathsf{op})$, while adaptive multi-hop evaluations retain the pre-declared budgets $(\mu, t, S)$ of Theorem~\ref{thm:univ-closure}. Finally, $\Lambda_{\mathrm{bin}} = \Theta(\log^2 \csp / \log\log \csp)$, $\Lambda_{\mathrm{2blk}} = \Theta(\log^3 \csp / (\log\log \csp)^3)$, and $n_0^{\epsilon_0} = 2^{2 \epsilon_0 a}$ are all $\omega(\log \csp)$, with $4 \le d^*, d^*_{\mathrm{2blk}} \le a$, $n + D^* \le m_{\mathsf{op}} \le n^{O(1)}$, and $n + D^*_{\mathrm{2blk}} \le m_{\mathsf{op},\mathrm{2blk}} \le n^{O(1)}$ for large $\csp$, so Assumptions~\ref{asm:lpn}, \ref{asm:prm}, and~\ref{def:circ-prm} together with Theorem~\ref{thm:ind-cpa} establish \indcpa security against $\poly(\csp)$-time quantum adversaries.
\end{proof}

\section{Concrete Parameters and Implementation}
\label{sec:eval}

In this section, we instantiate concrete parameter sets to quantify explicit evaluation-key sizes and homomorphic gate costs, benchmark the client-side algorithms, verify our full-ANF evaluator and algebraic attack predictions on small instances, and provide concrete targets for cryptanalysis of $\SPRMLPN$ and $\DPRMLPN$. Every attack figure below is an analytical cost estimate of the concrete attacks analyzed in Section~\ref{sec:cryptanalysis}, not a deduction from Assumption~\ref{asm:prm}, whose asymptotic constant $\eta$ is unspecified. As in Gupte \etal~\cite{GRV26}, the crossover parameters are galactic.

\subsection{Setup and Cost Estimators}
\label{subsec:eval-setup}

In this subsection, we describe our implementation and analytical attack estimators. We implement public-key generation, encryption, decryption, the full-ANF gate evaluator, and all parameter and attack-cost calculators in Python~\ResBenchPython{} and NumPy~\ResBenchNumpy{} using bit-packed 64-bit words and SHAKE-256 expansion of $\matA_0$ from $32$-byte seeds. Single-threaded timings (\texttt{OMP\_NUM\_THREADS=1}) were collected on an \ResBenchCpu{} with \ResBenchRamGib\,GiB of RAM under \ResBenchOs{}. We discard warm-up runs, execute $3$ to $5$ measured trials for key generation and $31$ to $101$ trials for $\Enc$, $\Dec$, and small-scale $\Eval$, checking each measured encryption, decryption, and evaluation using the last generated key set, and report medians and interquartile ranges (IQR).

For $n = 2^a$, we follow Section~\ref{sec:construction} directly without ad-hoc tuning: $h_{\mathrm{maj}} = 8$ ($\ell = 15$), $h' = 4$ ($\ell' = 7$), $\delta_{\mathrm{mid}} = 3/16$, $\delta_{\mathrm{inv}} = 15/64$, $L_{\mathrm{sum}} = \ceil{a^3/4}$, $h_{\mathrm{mask}} = \ceil{\log L_{\mathrm{sum}}} + 3$, $d^*$ from~\eqref{eq:dstar}, $d^*_{\mathrm{2blk}} \in \{4, 8\}$ from Proposition~\ref{prop:two-block}, $k_{\mathrm{maj}} = \ceil{8n / (15a)}$, and $k_{\mathrm{nand}} = \ceil{8n / (7a)}$. All reported key storage sizes use seeded $\matA_0$ and $\matU$ ($n M(D^*, m_{\mathsf{op}})/8 + 32$ bytes per table) under the random-oracle seed compression noted in Section~\ref{subsec:ct-crs}. Table~\ref{tab:concrete-128} evaluates key sizes and gate costs directly from the closed-form formulas of Section~\ref{sec:construction}, recorded as current derived records alongside our archived timing summaries, counting one binary multiply-accumulate (MAC) per coefficient term in $(\Coeff(\matU_{\mathsf{op}}), \Coeff(\matP_{\mathsf{op}}))$ and excluding monomial construction and seed expansion: $2n M(D^*, m_{\mathrm{xor}})$ coefficient MACs for one addition and $2n(2 M(D^*, m_{\mathrm{ref}}) + M(D^*, m_{\mathrm{nand}}))$ coefficient MACs for one multiplication across two refreshes and one raw NAND. For BKW on zero-ciphertext evaluations we evaluate $\min_{b \ge 2} n \max(b \, 2^{n/b}, a(1 - 2p)^{-2^b})$ classically and its square root quantumly~\cite{BKW03}, conservatively granting unlimited independent samples and taking a full quantum square root of table work. For public-key and evaluation-key decoding we evaluate multi-target Stern and quantum Grover--Stern information-set decoding for Bernoulli noise~\cite{Stern89,KT17} across $2^{m_t} \le n$ targets, dividing quantum iterations by $\sqrt{n}$ and underestimating sparse-secret decoding on $\pk$.

\subsection{Key Sizes, Attack Costs, and Client Timings}
\label{subsec:eval-128}

Because $\pk$ contains no Reed--Muller polynomial and $\matS_{\mathrm{init}}$ is sparse, public-key generation, encryption, and decryption depend only on $(n, n_0)$ and remain fast on a single CPU core. Table~\ref{tab:client-bench} reports public-key sizes, fresh and evaluated ciphertext sizes, measured Python median timings, and classical and quantum decoding costs $T_{\pk}$ against $\pk$: here client $\pk$ gen.\ times sampling $(\pk, \matS_{\mathrm{init}})$ together with the $n \times n$ final decryption key $\matS_L$ ($\ResClTierSkKib$\,KiB or $\ResPqTierSkMib$\,MiB) without $\evk$, $\Enc$ times fresh $(n_0 + n)$-bit encryption under the last generated key set while checking fresh decryption outside the timer, and $\Dec$ (eval.\ $\ct$) times majority decryption under $\matS_L$ on synthetic $2n$-bit evaluated ciphertexts injected with $\floor{0.10 n}$ errors. The corresponding timing IQRs are $\ResClTierKgIqrSec$\,s, $\ResClTierEncIqrMs$\,ms, and $\ResClTierDecIqrMs$\,ms at $n = 2^{11}$ and $\ResPqTierKgIqrSec$\,s, $\ResPqTierEncIqrMs$\,ms, and $\ResPqTierDecIqrMs$\,ms at $n = 2^{12}$.

\begin{table}[!ht]
\centering
\caption{Client key sizes, ciphertext sizes, single-threaded timings, and public-key attack costs.}
\label{tab:client-bench}
\footnotesize
\setlength{\tabcolsep}{0pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llrrrrrrrr@{}}
\toprule
 & & & & & \multicolumn{3}{c}{Median time} & \multicolumn{2}{c}{$\log_2 T_{\pk}$} \\
\cmidrule(lr){6-8}\cmidrule(l){9-10}
$n$ & $n_0$ & $|\pk|$ & $|\ct_0|$ & $|\ct_{\mathrm{eval}}|$ & $\pk$ gen.\ (s) & $\Enc$ (ms) & $\Dec$ (eval.\ $\ct$, ms) & Classical & Quantum \\
\midrule
$2^{11}$ & $2^{17}$ & \ResClTierPkMib\,MiB & \ResClTierFreshCtKib\,KiB & \ResClTierCtBytes\,B & \ResClTierKgSec & \ResClTierEncMs & \ResClTierDecMs & \ResTElevenLZeroCl & \ResTElevenLZeroPq \\
$2^{12}$ & $2^{19}$ & \ResPqTierPkMib\,MiB & \ResPqTierFreshCtKib\,KiB & \ResPqTierCtKib\,KiB & \ResPqTierKgSec & \ResPqTierEncMs & \ResPqTierDecMs & \ResTTwelveLZeroCl & \ResTTwelveLZeroPq \\
\bottomrule
\end{tabular*}
\end{table}

Table~\ref{tab:concrete-128} compares per-level evaluation-key sizes, homomorphic multiplication coefficient-MAC counts, and the minimum quantum attack costs $T_{\pk}$ against $\pk$ and $T_{\evk}$ against $\evk_\tau$ across five dimensions spanning two regimes, with addition coefficient-MAC counts matching multiplication within $1.0$ bit:
\begin{itemize}
  \item \emph{Client parameters} ($n \in \{2^{11}, 2^{12}\}$): on $\evk_\tau$, quantum Stern decoding and quantum BKW cost $2^{\ResTElevenPqIsd}$ and $2^{\ResTElevenPqBkw}$ at $a = 11$, and $2^{\ResTTwelvePqIsd}$ and $2^{\ResTTwelvePqBkw}$ at $a = 12$, while divided-power linearization requires at least $\binom{n}{L_{\mathrm{sum}} + 1} \approx 2^{\ResTElevenDpBits}$ and $2^{\ResTTwelveDpBits}$ linearized variables. Because $|\evk_\tau| > 2^{837}$ bytes ($\log_2 |\evk_\tau| \approx \ResTElevenEvkTwoBAcyc$ at $a = 11$) exceeds these attack costs, $a \in \{11, 12\}$ benchmark only the public-key encryption layer in Table~\ref{tab:client-bench}. Conditioned on a good key-generation event in Theorem~\ref{thm:univ-closure} with $\kappa = 128$ at $a = 12$, the universal failure bound for one composite $\mathsf{EvalNAND}$ gate is below $2^{-\ResTTwelveUMulBin}$ in \SchemeLevel and below $2^{-\ResTTwelveUMulTwoB}$ in \SchemeLevelTwoB at $d^*_{\mathrm{2blk}} = 8$, excluding entry conversion $\Kin$ and circuit-wide union bounds.
  \item \emph{Crossover parameters} ($n \in \{2^{15}, 2^{16}, 2^{17}\}$ with $n_0 = 2^{2a - 4}$): the minimum quantum cost $\min(T_{\pk}, T_{\evk})$ first exceeds both $|\evk_\tau|$ and $|\Kin|$ (approximately $2^{\ResTFifteenKinTwoBAcyc}$ bytes) for \SchemeLevelTwoB at $d^*_{\mathrm{2blk}} = 4$ when $a = 15$, exceeds $|\evk_\tau|$ across all three columns when $a = 16$, and exceeds every key including $|\Kin|$ of size approximately $2^{\ResTSeventeenKinBin}$ bytes, where $|\pk| = \ResTSeventeenPkTib$\,TiB and $|\ct_{\mathrm{eval}}| = \ResTSeventeenCtKib$\,KiB, when $a = 17$. Two-block index encoding at $d^*_{\mathrm{2blk}} = 8$ becomes smaller than binary index encoding only at larger dimensions where $\Theta(\log n \log\log n)$ drops below $\Theta(\log^2 n)$. Because $\log_2 T_{\evk} / \log_2 |\evk_\tau| \approx 2.1$ for \SchemeLevel at $a = 17$ rather than a super-polynomial ratio, $a = 17$ marks the heuristic crossover scale rather than an instantiation of Definition~\ref{def:lhe}.
\end{itemize}

\begin{table}[!ht]
\centering
\caption{Per-level evaluation-key sizes, multiplication coefficient MACs, and minimum quantum attack costs.}
\label{tab:concrete-128}
\footnotesize
\setlength{\tabcolsep}{0pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrrrrrrrrrr@{}}
\toprule
 & & & & \multicolumn{3}{c}{$\log_2 |\evk_\tau|$ (bytes)} & \multicolumn{3}{c}{$\log_2$ mult.\ MACs} & \multicolumn{2}{c}{$\log_2$ quantum cost} \\
\cmidrule(lr){5-7}\cmidrule(lr){8-10}\cmidrule(l){11-12}
$n$ & $L_{\mathrm{sum}}$ & $h_{\mathrm{mask}}$ & $d^*$ & Binary & 2-blk ($4$) & 2-blk ($8$) & Binary & 2-blk ($4$) & 2-blk ($8$) & $T_{\pk}$ & $T_{\evk}$ \\
\midrule
$2^{11}$ & \ResTElevenLSum & \ResTElevenHMask & \ResTElevenDStar & \ResTElevenEvkBin & \ResTElevenEvkTwoBAcyc & \ResTElevenEvkTwoBUniv & \ResTElevenMulBin & \ResTElevenMulTwoBAcyc & \ResTElevenMulTwoBUniv & \ResTElevenLZeroPq & \ResTElevenPqIsd \\
$2^{12}$ & \ResTTwelveLSum & \ResTTwelveHMask & \ResTTwelveDStar & \ResTTwelveEvkBin & \ResTTwelveEvkTwoBAcyc & \ResTTwelveEvkTwoBUniv & \ResTTwelveMulBin & \ResTTwelveMulTwoBAcyc & \ResTTwelveMulTwoBUniv & \ResTTwelveLZeroPq & \ResTTwelvePqBkw \\
\midrule
$2^{15}$ & \ResTFifteenLSum & \ResTFifteenHMask & \ResTFifteenDStar & \ResTFifteenEvkBin & \ResTFifteenEvkTwoBAcyc & \ResTFifteenEvkTwoBUniv & \ResTFifteenMulBin & \ResTFifteenMulTwoBAcyc & \ResTFifteenMulTwoBUniv & \ResTFifteenLZeroPq & \ResTFifteenPqBkw \\
$2^{16}$ & \ResTSixteenLSum & \ResTSixteenHMask & \ResTSixteenDStar & \ResTSixteenEvkBin & \ResTSixteenEvkTwoBAcyc & \ResTSixteenEvkTwoBUniv & \ResTSixteenMulBin & \ResTSixteenMulTwoBAcyc & \ResTSixteenMulTwoBUniv & \ResTSixteenLZeroPq & \ResTSixteenPqBkw \\
$2^{17}$ & \ResTSeventeenLSum & \ResTSeventeenHMask & \ResTSeventeenDStar & \ResTSeventeenEvkBin & \ResTSeventeenEvkTwoBAcyc & \ResTSeventeenEvkTwoBUniv & \ResTSeventeenMulBin & \ResTSeventeenMulTwoBAcyc & \ResTSeventeenMulTwoBUniv & \ResTSeventeenLZeroPq & \ResTSeventeenPqBkw \\
\bottomrule
\end{tabular*}
\vspace{2pt}
\raggedright\scriptsize\emph{Note:} 2-blk ($4$), ($8$): \SchemeLevelTwoB at $d^*_{\mathrm{2blk}} \in \{4, 8\}$; $n_0 = 2^{17}, 2^{19}$ ($a = 11, 12$) and $2^{2a-4}$ ($a \ge 15$).
\end{table}

Gupte \etal~\cite{GRV26} likewise obtain galactic complexity-leveraged parameters: their provable theorem conditions first hold near $\log\log \csp \approx 400$ outside finite exceptional intervals above it for their classical DCR and LPN scheme, and for all $\csp \ge 2^{2^{2.4 \cdot 10^{30}}}$, starting near $2^{2^{2.9 \cdot 10^{29}}}$, for their quantum-evaluated group-action scheme. Because those thresholds mark where asymptotic reduction proofs take effect whereas our $a = 17$ crossover compares explicit table sizes against known attack estimates, the two thresholds are not directly comparable, and practical homomorphic encryption remains the domain of lattice constructions~\cite{BGV12,GSW13,CGGI16}.

\subsection{Small-Scale Full-ANF and Cryptanalysis Verification}
\label{subsec:toy-proto}

Because cryptographic evaluation keys exceed $2^{837}$ bytes, we verify materialized toy gate-table integration and our algebraic degree predictions on tiny, insecure dimensions. Table~\ref{tab:proto-n4} reports single-threaded timings and trial counts at $n = 4$ with $a = 2$, $h_{\mathrm{maj}} = 2$, $h' = 1$, $h_{\mathrm{mask}} = 6$, $L_{\mathrm{sum}} = 1$, and $D^* = 6$ (seed $20260601$). To isolate gate-table evaluation on $8$-bit toy ciphertexts, this harness samples a uniform $4 \times 4$ secret key $\matS_0$ and a $64 \times 4$ matrix $\matA_0$ ($|\pk| = \ResProtoPkBytes$\,B) at noise rate $p_0 = 0.015$ without adding $(\vece_u, \vece_v)$ or applying $\Kin$, uses tie-breaking $\wt(\vecy) \ge 2$ in $\Dec$ on fresh toy ciphertexts, and broadcasts one sampled gate bit across the $4$ output columns before adding independent column masks. In Table~\ref{tab:proto-n4}, $\KeyGen$ ($1$ lvl) times generating the toy public key, secret matrices, and three level~$1$ tables, whose three level~$1$ tables serialize to $\ResProtoEvkKib$\,KiB compressed, while level~$2$ $\Kref$ and $\Knand$ are built outside the timer on the last generated key set for the depth-$2$ circuit $(b_0 \xor b_1) \wedge (b_2 \xor b_3)$, totaling $\ResProtoEvkTwoLvlKib$\,KiB compressed across all five tables. Using that last generated key set, $\mathsf{EvalAdd}$ evaluates $\ResProtoMXor$ monomials and $\mathsf{EvalMul}$ evaluates $\ResProtoMMulTot$ monomials across two refresh lookups and one NAND lookup. These toy parameters are intentionally degenerate: $L_{\mathrm{sum}} = 1$ is broken by $\gamma_2$, and $h' = 1$ omits NAND noise reduction. Across $\ResProtoTrials$ trials on the fixed toy key set and seed, $\ResProtoAddCorrect/\ResProtoTrials$ additions, $\ResProtoMulCorrect/\ResProtoTrials$ multiplications, and $\ResProtoCktCorrect/\ResProtoTrials$ depth-$2$ evaluations decrypted correctly, and none of the $303$ evaluated outputs produced a majority tie $\wt(\vecy) = 2$.

\begin{table}[!ht]
\centering
\caption{Single-threaded timings and accuracy of materialized toy gate tables at $n = 4$.}
\label{tab:proto-n4}
\footnotesize
\setlength{\tabcolsep}{0pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Metric & $\KeyGen$ ($1$ lvl) & $\Enc$ & $\Dec$ (fresh toy $\ct$) & $\mathsf{EvalAdd}$ & $\mathsf{EvalMul}$ & Depth-$2$ circuit \\
\midrule
Median (ms) & \ResProtoKgMs & \ResProtoEncMs & \ResProtoDecMs & \ResProtoAddMs & \ResProtoMulMs & \ResProtoCktMs \\
IQR (ms) & \ResProtoKgIqrMs & \ResProtoEncIqrMs & \ResProtoDecIqrMs & \ResProtoAddIqrMs & \ResProtoMulIqrMs & \ResProtoCktIqrMs \\
Correct / trials & \text{--} & \ResProtoEncCorrect/\ResProtoTrials & \ResProtoDecCorrect/\ResProtoTrials & \ResProtoAddCorrect/\ResProtoTrials & \ResProtoMulCorrect/\ResProtoTrials & \ResProtoCktCorrect/\ResProtoTrials \\
\bottomrule
\end{tabular*}
\end{table}

Exact $2^m$-point Boolean M\"obius transforms confirm the degree collapse $\deg(F^{\mathrm{xor}}) = h_{\mathrm{maj}} a + 1 \in \{5, 7, 9\}$ of Proposition~\ref{prop:xor-deg} for $(a, h_{\mathrm{maj}}) \in \{(2, 2), (3, 2), (2, 4)\}$ and the divided-power annihilation $\gamma_{L_{\mathrm{sum}}+1}(\pi_{D^*}(E)) = 0$ of Theorem~\ref{thm:pfaffian-lpn} for $L_{\mathrm{sum}} \in \{1, 2, 3\}$, while $\gamma_2$ is non-zero on roughly half of tested top-degree coefficients at $L_{\mathrm{sum}} = 2$. Under our arrival-time carry-save scheduler for Proposition~\ref{prop:wallace-boot}, the estimated Boolean decryption depths are $L_{\mathrm{boot}} = \ResBootDepthSixtyFour, \ResBootDepthTwoFiftySix, \ResBootDepthTen, \ResBootDepthEleven$ at $n = 64, 256, 1{,}024, 2{,}048$. These arrival-time estimates refer to a separate schedule from the formal Lean circuit, which uses a fixed, padded grid schedule with depths $59, 73, 87,$ and $91$ at these four dimensions, while an independent gate-level carry-save comparator tested directly on unencrypted $n$-bit phase vectors matched strict majority across $200/200$ trials at each $n \in \{64, 256, 1{,}024, 2{,}048\}$. At $n = 1{,}024$ under $(L_{\mathrm{sum}}, h_{\mathrm{mask}}) = (\ResFheDeepLSum, \ResFheDeepHMask)$ (seed $20261290$), simulating a $\ResFheDeepLayers$-gate chain of $\ResFheDeepNandGates$ NAND and $\ResFheDeepXorGates$ XOR gates starting from a boundary-weight ciphertext, injecting $2{,}457$ additional boundary-weight ciphertexts as second operands, and reusing the running ciphertext as both operands at the remaining $1{,}639$ gates used $\ResFheDeepTotalCalls$ table calls including $\ResFheDeepRefCalls$ refreshes. Across the $\ResFheDeepLayers$ gate outputs, error weights had mean $\ResFheDeepMeanErr$ and maximum $\ResFheDeepMaxErr \le \delta_{\mathrm{inv}} n = \ResGtRadius$ with $\ResFheDeepWrong$ decryption failures, compared to mean $76.77$ and maximum $112$ under a legacy $(20, 8)$ configuration. This simulation draws fresh marginal mask noise on each call and therefore does not test cross-query correlations of a fixed materialized table. Small-scale annihilator and syzygy tests at $d^* \in \{2, 4\}$ likewise confirm that non-trivial noise annihilators and $\ker(\Phi_{\mathrm{syz}})$ rank separation first appear precisely at the predicted degree $D_{\mathrm{ann}} = L_{\mathrm{sum}} d^*$ (Proposition~\ref{prop:zero-slice}(3)).

\section{Conclusion and Limitations}
\label{sec:conclusion}

We introduced Product Reed--Muller LPN ($\SPRMLPN$ and $\DPRMLPN$), established a worst-case search to average-case decision reduction, multi-column and restricted-model LPN reductions, an unconditional exponential bias bound against top-degree linear tests, and tight divided-power and partial-derivative attacks that calibrate its parameters, and used it for key switching alongside low-noise binary LPN for fresh encryption to construct public-key leveled homomorphic encryption over $\FF_2$ with a classical evaluator. Under quasi-polynomial hardness of $\DPRMLPN$ and sub-exponential hardness of low-noise binary LPN, omitting complexity leveraging yields relaxed efficiency with polynomial-time client operations and quasi-polynomial key generation and per-gate evaluation, complexity leveraging yields strict polynomial-time algorithms and sub-polynomial ciphertexts without circular security, and circular (KDM) security on the respective joint evaluation-key distribution yields multi-hop fully homomorphic encryption.

Our results carry substantive limitations. Every homomorphic construction relies on Assumption~\ref{asm:prm}, which is newly introduced here, and its hardness exponent $\Lambda(n, d^*) = \min(L_{\mathrm{sum}} d^*, n / \log n)$ matches the best attacks we know up to polylogarithmic factors in $d^*$, leaving a narrow complexity-leveraging margin in Corollary~\ref{cor:fhe-cpa}(b). In our constructions, achieving polynomial-time evaluation requires complexity leveraging with galactic concrete parameters, and unbounded-depth evaluation requires a circular (KDM) security assumption close to assuming security of the resulting FHE scheme.

Natural open problems include proving reductions between single-table and two-table $\DPRMLPN$, establishing unconditional lower bounds against low-degree polynomial distinguishers over all ANF coefficients, deriving rigorous Gr\"obner-basis degree-of-regularity bounds for the annihilator syzygy system, compressing evaluation keys to polynomial size without complexity leveraging, and subjecting $\SPRMLPN$ and $\DPRMLPN$ to independent cryptanalysis.

\paragraph{Formalization in Lean~4.}
All 25 theorems, lemmas, propositions, and corollaries, including the four informal theorems, have machine-checked counterparts. Under the \leanconventions, 14 match directly, five use a modified definition, assumption, or interface (\emph{variant}), and six cover a specified part (\emph{partial}). We formalized the definitions and both algorithms, taking the cryptographic assumptions as hypotheses.

Lean verifies joint correctness under \leanproof{ithm\_lhe\_joint}{adaptive key reuse} and \leanproof{observedBranches}{multi-hop evaluation} (Informal Theorems~\ref{ithm:lhe} and~\ref{ithm:fhe}) and the dyadic sampling laws for \leanproof{dyadic\_pk\_law}{public keys} and \leanproof{dyadic\_enc\_law}{fresh ciphertexts} (Corollary~\ref{cor:fhe-cpa}(a)). The proofs use only Lean's standard axioms. The security reductions use an abstract model. Quantum circuit semantics and machine-level running times remain unverified.

\section*{Statement on AI Use}

\paragraph{Research and models.}
This work originated from the authors' observation that the algebraic structure of binary Reed--Muller codes could play a role analogous to LWE in homomorphic encryption.
Guided by this observation, the authors initiated sustained exploration with GPT-6.2 Astra and continued once GPT-6.3 Astra became available. The core Product Reed--Muller LPN formulation, algebraic cryptanalysis, and leveled and fully homomorphic encryption constructions took shape on December 17--18, 2026 during runs on GPT-6.3 Astra, shortly before a subsequent update tightened refusals on cryptanalysis prompts and blocked further autonomous runs on that part of the work. Writing, revisions,  verification scripts, and the Lean~4 formalization were carried out with Gemini Carbon under the authors' direction, while independent blind reviews and Lean specification audits of frozen drafts used GPT-6.3 Astra within its non-cryptanalysis review scope.

\ifsubmission
\bibliographystyle{splncs04}
\else
\bibliographystyle{alpha}
\fi
\bibliography{refs}

\end{document}